\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathpazo}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,needspace}
\usepackage[shortlabels]{enumitem}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\usepackage[textsize=tiny]{todonotes}
\hypersetup{pdftitle={The non-archimedean Hitchin map and integrality of rigid local systems}}
\newtheorem{mainthm}{Theorem}

\newtheorem{proposition}[subsubsection]{Proposition}
\newtheorem{lemma}[subsubsection]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[subsubsection]{Definition}

\newtheorem{example}[subsubsection]{Example}
\newtheorem{construction}[subsubsection]{Construction}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\OO}{\mathcal O}
\newcommand{\cL}{\mathscr L}
\newcommand{\cF}{\mathscr F}
\newcommand{\cH}{\mathscr H}
\newcommand{\MB}{M_{\mathrm B}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\Dol}{\mathrm{Dol}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\sslash}{\mathbin{/\mkern-6mu/}}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hol}{Hol}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\pr}{pr}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[The non-archimedean Hitchin map and integrality]{The non-archimedean Hitchin map\\ and integrality of rigid local systems}
\date{}
\begin{document}

\begin{abstract}
Let $X$ be a compact connected K\"ahler manifold, and $K$ a complete non-archimedean valued field. The theory of harmonic maps of Gromov--Schoen and Korevaar--Schoen gives rise to a ``non-archimedean Hitchin map," which is a continuous map from the Berkovich analytification of the character variety of $X$ over $K$ to the Hitchin base of $X$. We describe its fibers in terms of microlocal sheaves on the spectral variety. We deduce that every irreducible component of the character variety over $\overline{\Q}$ contains an integral point. In particular, rigid local systems with determinant of finite order are integral.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\begingroup
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}

\subsection{Integral local systems}
Let $X$ be a compact connected K\"ahler manifold and fix $r\geq 1$. Write
\begin{equation*}
             \MB(X,r)=\Hom(\pi_1(X),\GL_r)\sslash\GL_r
\end{equation*}
for the character variety of $X$, viewed as an affine scheme over $\Z$. Its geometric points classify semisimple local systems of rank $r$ up to isomorphism. The determinant gives a map
\[
                   \det\colon\MB(X,r)\longrightarrow\MB(X,1).
\]
For $n\ge1$ write $\MB(X,1)[n]$ for the locus over $\overline{\Q}$ of characters of exact order $n$ and put $\MB(X,r)_n=\det^{-1}(\MB(X,1)[n])$.

Let $\overline{\Z}$ be the ring of algebraic integers. By a $\overline{\Z}$-point on a component of $\MB(X,r)_{\overline{\Q}}$ we mean a point of that component extending to a morphism $\Spec\overline{\Z}\to\MB(X,r)$. We use the same convention for the determinant loci above.

\begin{mainthm}\label{thm:integral}
Every irreducible component of $\MB(X,r)_{\overline{\Q}}$ contains a $\overline{\Z}$-point, represented by a semisimple local system defined over the ring of integers of a number field. The same is true for $\MB(X,r)_n$.
\end{mainthm}

In particular, rigid local systems are integral in the following sense.

\begin{mainthm}\label{thm:rigid}
Let $\mathbb{V}$ be a semisimple complex local system on $X$ with determinant of order $n$. Suppose $[\mathbb{V}]$ is isolated in $\MB(X,r)_n$. Then $\mathbb{V}$ is defined over the ring of integers of a number field.
\end{mainthm}

\subsection{The Hitchin maps}
Put
\begin{equation*}
 \A(X,r)=\bigoplus_{j=1}^r H^0(X,\Sym^j\Omega_X^1),\qquad
 D_s(b_1,\ldots,b_r)=(s b_1,\ldots,s^r b_r).
\end{equation*}
Fix a K\"ahler form on $X$ to define slope stability. A Higgs field on a holomorphic vector bundle $E$ is a holomorphic map $\phi\colon E\to E\otimes\Omega_X^1$ with $\phi\wedge\phi=0$. The Hitchin map $h_{\Dol}$ assigns to a polystable Higgs bundle $(E,\phi)$ of rank $r$ with vanishing rational Chern classes the coefficients of $\det(T-\phi)$ in $\A(X,r)$. Multiplication of the Higgs field by $s\in\C^\times$ induces $D_s$. For projective $X$ the Hitchin morphism is proper~\cite[Theorem~6.11]{Sim}. For general $X$ we will use only the closedness of its image, which follows from~\cite[Lemma~2.8]{Sim92}.

Let $K$ be a complete non-archimedean field with real valuation $v=-\log|\cdot|$, possibly trivial. There is an analogous map
\begin{equation*}
                 h_K\colon\MB(X,r)(K)\longrightarrow\A(X,r)
\end{equation*}
defined using the theory of harmonic maps to buildings, due to Gromov and Schoen~\cite{GS} (see Lemma~\ref{lem:independence} and Definition~\ref{def:hitchin}).

\begin{mainthm}\label{thm:hitchin}
The map $h_K$ extends naturally to a continuous proper map of topological spaces
\[
              h_K^{\an}\colon\MB(X,r)_K^{\an}\longrightarrow\A(X,r),
\]
where the source is the Berkovich analytification and the target has the analytic topology. For every geometric irreducible component $Z$ the image of $Z^{\an}$ is stable under $D_s$ for $s\in\R_{>0}$. This holds also with determinant of finite order fixed. If $\operatorname{char} K=0$, then
\[
                       \operatorname{im} h_K^{\an}=\operatorname{im} h_{\Dol}.
\]
\end{mainthm}

An analytic point of an affine $K$-scheme is a multiplicative seminorm on its coordinate ring extending the absolute value on $K$. In the theorem $Z^{\an}$ is taken over any complete extension of $K$ over which $Z$ is defined and geometrically irreducible. The equality of images in characteristic zero concerns the full character variety.

\subsection{Rank one}\label{sec:rankone}
\begin{example}\label{ex:rankone}
Let $\rho\colon\pi_1(X)\to K^\times$ be a character. Then $h_K(\rho)=-\lambda$, where $\lambda$ is the unique holomorphic one-form satisfying
\begin{equation}\label{eq:line}
 v(\rho(\gamma))=\re\int_\gamma\lambda\qquad(\gamma\in H_1(X,\Z)).
\end{equation}
Indeed, taking real parts identifies $H^0(X,\Omega_X^1)$ with $H^1(X,\R)$ over $\R$. On the universal cover $\widetilde X$, the real part of a primitive of $\lambda$ gives the additive norm $-\log\|e\|$ of a parallel generator $e$ as in~\S\ref{sec:metrics}, up to an additive constant. The characteristic polynomial is $T-\lambda$.

For a $\Q_p$-valued character, with $|p|=p^{-1}$, the real parts of the periods in~\eqref{eq:line} belong to $\Z\log p$. Over any $K$, every $\lambda$ occurs at an analytic point. In fact, put $H=H_1(X,\Z)/\mathrm{torsion}$ and endow $K[H]$ with the norm
\begin{equation*}
 \left|\sum_{\gamma\in H}a_\gamma[\gamma]\right|_\lambda
   =\max_\gamma |a_\gamma|\exp\left(-\re\int_\gamma\lambda\right).
\end{equation*}
Choose a translation-invariant total order on $H$. In each of two nonzero factors choose the least index at which the maximum is attained. In the coefficient indexed by their sum, the product of the chosen terms strictly dominates every other contribution. Thus the norm is multiplicative. Its pullback to $K[H_1(X,\Z)]$ defines the desired analytic point.

\end{example}

\subsection{The spectral correspondence}

Consider a monic polynomial with coefficient vector in $\A(X,r)$ whose roots at each $x$ are covectors in $T_x^*X$. Both Hitchin maps give such polynomials. Here a root $\xi$ means a linear factor $T-\xi$ in the polynomial ring over $\Sym T_x^*X$. The roots, counted with multiplicity, define a spectral cover
\begin{equation*}
                 Y=\sum_\alpha m_\alpha[S_\alpha]\quad\text{in }T^*X,
\end{equation*}
finite of degree $r$ over $X$ (Definition~\ref{def:spectral} and Lemma~\ref{lem:spectral}). Write $[Y]$ for the coefficient vector of the polynomial, $S$ for the support of $Y$, and $\lambda$ for the Liouville form restricted to $S$. Let $S^\circ$ be the part of $S$ over the locus where the number of distinct roots is maximal.

In rank one,~\eqref{eq:line} prescribes the valuation of the monodromy. The generalization to $Y$ involves microlocal sheaves on the conification of $S$ (Construction~\ref{con:lift} and Definition~\ref{def:micro}). Locally choose a primitive $H$ of $\lambda$. Over an open set on which the sheets are distinct, each sheet gives a graph $t=\re H$ in $X\times\R$. The conification records the positive conormals to these graphs, with positive $dt$-coefficient. The microstalk measures the change of a sheaf across one such graph. For the sheaves in Theorem~\ref{thm:fiber} these microstalks form a local system on $S^\circ$ (Lemma~\ref{lem:microstalks}).

Write $\Hol$ for monodromy and put $\ell_\theta=e^{i\theta}\R_{>0}$. Semisimplicity is understood in the abelian category $\mathcal P(S;K)$ of Definition~\ref{def:micro} and Lemma~\ref{lem:subobjects}.

\begin{mainthm}\label{thm:fiber}
Let $X$ be a compact connected K\"ahler manifold, $Y$ a spectral cover as above and $K$ a complete algebraically closed non-archimedean field. Let $\mathcal P_Y(K)$ be the full subcategory of $\mathcal P(S;K)$ consisting of microlocal sheaves $M$ satisfying the following conditions.
\begin{enumerate}[(1)]
\item For $y\in S^\circ\cap S_\alpha$ the microstalk $M_y$ is concentrated in degree zero and has dimension $m_\alpha$.
\item After a valued extension $F/K$ there exists a rank one $F$-local system $P$ on $S$ with
\[
                 v(\Hol_P(\gamma))=\re\int_\gamma\lambda
                   \qquad(\gamma\in H_1(S,\Z))
\]
such that $M_F\otimes P^{-1}$ admits an integral form.
\end{enumerate}
Let $\Theta_Y$ be the set of $\theta\in(-\pi/2,\pi/2)$ such that
\begin{equation}\label{eq:noalignment}
 e^{i\theta}\R\ \cap\
 \left\{\int_\gamma\lambda:\gamma\in H_1(S,\Z)\right\}=\{0\}\,.
\end{equation}
For every $\theta\in\Theta_Y$ there is a bijection
\[
    \mathrm{NA}_\theta\colon
    \{[M]:M\in\mathcal P_Y(K),\ M\text{ semisimple}\}
             \xrightarrow{\ \sim\ } h_K^{-1}([Y]).
\]
\end{mainthm}

In (2), $M_F$ denotes extension of scalars to $F$. We tensor locally on $S$, using the transition functions of $P^{-1}$ to glue. An integral form is an object of $\mathcal P(S;\OO_F)$ whose extension of scalars to $F$ is isomorphic to $M_F\otimes P^{-1}$, where $\OO_F$ is the valuation ring of $F$. Neither $P$ nor the integral form is part of the data.

The complement of $\Theta_Y$ in $(-\pi/2,\pi/2)$ is countable, since $S$ is compact and triangulable. If $Y'$ is a nonzero effective subcycle of $Y$, then $\Theta_Y\subseteq\Theta_{Y'}$, since every period on the support of $Y'$ is a period on $S$. We call $\mathrm{NA}_\theta$ \emph{non-abelianization} and its inverse $\mathrm{Ab}_\theta$ \emph{abelianization}.

For the proof of Theorem~\ref{thm:integral}, write $[\mathbb{V}]=\mathrm{NA}_\theta([M])$. For $s>0$ transport $M$ to $sS$ by $(x,\xi)\mapsto(x,s\xi)$ and tensor it, after extending scalars, by a line whose monodromy around $\gamma$ has valuation $(s-1)\re\int_\gamma\lambda$. Denote the resulting sheaf by $M_s$. Proposition~\ref{prop:dilation} bounds the monodromy of $\mathbb{V}_s$ as $s\to0$, where $[\mathbb{V}_s]=\mathrm{NA}_\theta([M_s])$. This is an analogue of the scaling action on the moduli space of Higgs bundles.

\begin{example}\label{ex:simple}
Suppose $X$ is a curve and $Y$ is smooth and connected with exactly one ramification point, of index two, over each branch value. Let $R\subset Y$ be the ramification locus. In Theorem~\ref{thm:fiber} the fiber is then parametrized by rank one $K$-local systems $\cL$ on $Y\setminus R$ with
\begin{equation*}
 \Hol_{\cL}(m_y)=-1\quad(y\in R),\qquad
 v(\Hol_{\cL}(\gamma))=\re\int_\gamma\lambda
 \quad(\gamma\in H_1(Y\setminus R,\Z)).
\end{equation*}
Here $m_y$ is a small positively oriented loop about $y$ in $Y$. See Example~\ref{ex:sign} for the sign.
\end{example}

\subsection{Classical points on a curve}
We now ask which spectral covers arise from representations over a given finite extension $k$ of $\Q_p$. We normalize $v$ by $v(p)=\log p$. For a representation over $k$, its spectral cover is the one associated to the image of its character under $h_k$.
\begin{mainthm}\label{thm:classical}
Let $C$ be a compact connected Riemann surface and $k/\Q_p$ a finite extension. Let $Y=\sum_\alpha m_\alpha[S_\alpha]$ be a spectral curve of degree $r$ on $C$. Write $\widetilde S_\alpha$ for the normalization of $S_\alpha$ and $\lambda_\alpha$ for the pullback of the Liouville form to $\widetilde S_\alpha$.

There is a semisimple rank $r$ local system over $k$ on $C$ with spectral curve $Y$ if and only if
\begin{equation}\label{eq:classical}
               m_\alpha\re\int_\gamma\lambda_\alpha\in v(k^\times)
          \qquad\text{for every }\alpha\text{ and every }
                    \gamma\in H_1(\widetilde S_\alpha,\Z).
\end{equation}
\end{mainthm}

\begin{example}\label{ex:denominators}
Suppose all the real periods on the normalizations belong to $\Q v(p)$. Let $N$ be the least common denominator of the numbers $m_\alpha\re\int_\gamma\lambda_\alpha/v(p)$. Since $v(k^\times)$ is generated by $v(p)/e(k/\Q_p)$, condition~\eqref{eq:classical} holds precisely when $N$ divides the absolute ramification index of $k$. One can take $k=\Q_p(p^{1/N})$.
\end{example}

\subsection{Linear K\"ahler groups}
Write $\OO_k$ for the valuation ring of a non-archimedean field $k$. A group is \emph{virtually residually $p$} if it has a finite index subgroup in which every nonidentity element survives in some finite $p$-group quotient.

\begin{mainthm}\label{thm:linear}
Let $X$ be a compact connected K\"ahler manifold. Suppose $\pi_1(X)$ admits a faithful representation in $\GL_r(\C)$. Then for every prime $p$ there is a finite extension $k/\Q_p$ and an embedding
\[
                        \pi_1(X)\hookrightarrow\GL_r(\OO_k).
\]
In particular $\pi_1(X)$ is virtually residually $p$ for every prime $p$.
\end{mainthm}

\subsection{Previous work}

\emph{Integral points.} Simpson conjectured that an irreducible rigid local system on a smooth projective complex variety with determinant of finite order is of geometric origin~\cite[p.~9]{Sim92}. In particular, it should be integral~\cite[Conjecture~1.2]{LS}. For such a local system $\mathbb{V}$, the tangent space to the moduli space with fixed determinant at $[\mathbb{V}]$ is
\[
                 H^1(X,\operatorname{End}^0(\mathbb{V})),
\]
where $\operatorname{End}^0$ denotes the trace zero endomorphisms. The vanishing of this group is called \emph{cohomological rigidity}. Esnault and Groechenig proved integrality under this hypothesis~\cite[Theorem~1.1]{EG}. Their theorem applies more generally to smooth quasi-projective varieties, with quasi-unipotent local monodromies at infinity and the corresponding condition on intersection cohomology. Klevdal and Patrikis proved an analogue for split connected reductive groups~\cite[Theorem~1.2]{KP}.

The distinction between the two notions of rigidity occurs even on smooth projective varieties. In every even rank de Jong, Esnault and Groechenig constructed an irreducible rigid local system for which the above tangent space is nonzero~\cite{dJEG}. Esnault and Groechenig also proved integrality for privileged local systems~\cite[Definition~2.2 and Theorem~2.7]{EGpriv}. In the projective case with fixed determinant, the defining condition is that the dimension of the tangent space distinguish the given irreducible local system from every other irreducible local system with the same data. A privileged point need not be isolated~\cite[Remarks~2.3(3)]{EGpriv}. Theorem~\ref{thm:rigid} applies to every isolated point of the character variety with fixed determinant of finite order, with no hypothesis on the tangent space.

One can ask for integral points even in the absence of rigidity. Suppose a smooth complex quasi-projective variety admits an irreducible complex local system of rank $r$ with a given determinant of finite order. For each prime $p$, de Jong and Esnault construct an absolutely irreducible $\overline{\Q}_p$-local system of the same rank and determinant admitting an integral lattice~\cite[Theorems~1.1 and~1.3]{dJE}. They ask to what extent one can prescribe the locus containing this point~\cite[Question~7.2]{dJE}. In Theorem~\ref{thm:integral} we prescribe an irreducible component and obtain a single point integral at all finite places. The point may represent a reducible local system.

Coccia and Litt conjectured potential Zariski density of integral points in relative character varieties and proved it for $\mathrm{SL}_2$ with integral traces of local monodromy at infinity~\cite[Conjecture~1.1.1 and Theorem~1.1.2]{CL}. For $\mathrm{SL}_r$ on curves with quasi-unipotent boundary conditions, see also~\cite[Theorem~1.1]{OAI}. Potential density here means that the integral points over the ring of integers of a single number field are Zariski dense after a finite extension of the field of definition.

For a finitely generated linear group in characteristic zero, Platonov proved virtual residual $p$-finiteness for all but finitely many primes~\cite{Pla}. For linear K\"ahler groups Theorem~\ref{thm:linear} removes the exceptional primes. Here we use integral points on the representation scheme, since a faithful representation need not have faithful semisimplification.

\emph{Harmonic maps.} The construction of the non-archimedean Hitchin map uses the theory of harmonic maps to buildings of Gromov and Schoen~\cite{GS} and Korevaar and Schoen~\cite{KS}. On an open set mapping to a Euclidean apartment the coordinate functions are pluriharmonic. Twice the $(1,0)$-parts of their differentials give a multivalued holomorphic one-form on $X$. For Zariski dense representations over a non-archimedean local field, Deng and Mese construct the corresponding logarithmic form on a smooth quasi-projective variety and prove its independence of the choice of pluriharmonic map of logarithmic energy growth~\cite[Theorems~B and~C]{DM}. We use the regularity theorem of Breiner, Dees and Mese~\cite{BDM} for buildings which need not be locally finite.

For a closed Riemann surface of genus at least two and a discretely valued field $F$ of characteristic zero, Chen and He prove continuity of the Hitchin map for $\mathrm{SL}_2(F)$ in the non-archimedean topology. They show that the resulting Hopf differentials are Jenkins--Strebel~\cite[Theorems~1.1 and~1.2]{CH}. The distinction between points over a fixed field and arbitrary analytic points is important here. Already in rank one points over a discretely valued field satisfy a restriction on periods which disappears on passing to the analytification (Example~\ref{ex:rankone}). Theorem~\ref{thm:classical} describes the restriction for curves. Theorem~\ref{thm:hitchin} determines the full analytic image in characteristic zero. For the comparison with the complex Hitchin image we use a local estimate for harmonic bundles on a disk~\cite[Proposition~2.1]{Moc}. See also Sagman and Smillie~\cite[Proposition~3.8]{SS}.

\emph{Spectral covers.} For a smooth connected spectral curve the correspondence of Beauville, Narasimhan and Ramanan~\cite[Proposition~3.6 and Remark~3.8]{BNR} recovers a Higgs bundle by pushing forward a line bundle and letting the tautological one-form act by multiplication. In Example~\ref{ex:simple} the direct image of $\cL$ is a local system away from the branch values. 

Theorem \autoref{thm:fiber} is an analogue of this construction. It is inspired by the work of Gaiotto, Moore and Neitzke on spectral networks~\cite{GMN}. Ionita and Morrissey developed this construction for reductive groups using cameral covers~\cite{IM}. Katzarkov, Noll, Pandit and Simpson proposed a relation between spectral networks and singularities of the universal building associated to a spectral cover~\cite{KNPS}. The non-abelianization construction of Theoorem~\ref{thm:fiber} seems closely related to the constructions of ~\cite{Kuw}, who works over the Novikov ring.

In Theorem~\ref{thm:fiber} the spectral cover may be singular or have components of multiplicity greater than one. We use microlocal sheaves in the sense of Kashiwara and Schapira~\cite{Kash} and Nadler and Shende~\cite{NS} to describe the data at the discriminant. 

\subsection{Note from DL}
I originally began this project about $3$ months ago as (1) an attempt to experiment with using AI systems for ``theory-building" and (2) because I wanted to prove the equality of Hitchin images in Theorem \autoref{thm:hitchin}, which had arisen previously as a question in my work with Lam (see~\cite[Question~1.3.3]{LL}). This seemed to me to be a relatively innocuous technical question with which to experiment with AI systems.

The progression of the project went as follows:
\begin{enumerate}
	\item GPT-6 proved that if the spectral variety $Y$ of a $p$-adic local system $\mathbb{V}$ on $X$ is smooth, and $p\geq 3$, then it is also the spectral variety associated to a complex local system (equivalently, a polystable Higgs bundle with vanishing Chern classes). The point is to find a line bundle on the spectral variety whose pushforward has vanishing Chern classes, which amounts to finding a numerical square root of the canonical bundle $\omega_{Y/X}$, by Grothendieck-Riemann-Roch. The key idea was to produce a \emph{mod $p$} local system on $Y-R$ (where $R$ is the ramification divisor) with specified local monodromy about the components of $R$. Choosing a complex character of $\mathbb{F}_p^\times$ then yields a flat line bundle on $Y-R$ whose Deligne canonical extension exhibited a square root of $\omega_{Y/X}$.
	\item GPT-6 proved the same theorem when $p=2$. This argument was substantially more complicated and relied on Lagrangian Floer homology(!). I still do not really understand it, but it convinced me that the local monodromy condition of (1) above should be interpreted in terms of microlocal sheaves, which led me to start looking for a statement along the lines of Theorem \autoref{thm:fiber}. And  GPT-6 explained to me that the mod $p$ local system appearing in (1) above could be interpreted in terms of microlocal sheaves. Indeed it was a descent of the microlocalization of the sheaf on $X\times \mathbb{R}$ whose stalk at $(x, a)$ consists of sections of $\mathbb{V}$ whose norm is bounded above by $a$ (with respect to the harmonic norm provided by Gromov-Schoen).
	\item I wanted to understand the situation for Riemann surfaces a bit better. GPT-6 discovered a prototype of Theorem \autoref{thm:fiber} for rank $2$ local systems on Riemann surfaces, with smooth spectral variety, exploiting the theory of spectral networks. At this point I closed my laptop for a few weeks and tried to learn something about microlocal sheaves, Lagrangian Floer homology, and spectral networks, with mixed success.
	\item GPT-6.2 was able to generalize the rank $2$ construction above to higher rank local systems on Riemann surfaces, with smooth spectral variety. The construction was very unsatisfying and I do not really understand it; it doesn't appear in this writeup.
	\item GPT-6.2 reduced the equality of Hitchin images in Theorem \autoref{thm:hitchin} to the scaling invariance of the $K$-Hitchin image. At this point it seemed natural to search for some non-archimedean analogue of the $\mathbb{C}^\times$-action on the moduli of Higgs bundles. It was relatively clear what this should be for smooth spectral varieties. (See the paragraphs after the statement of Theorem \autoref{thm:fiber}.) I was not particularly optimistic because I realized this would imply integrality of rigid local systems, which felt to me out of reach.
	\item I spent a lot of frustrating conversations with the computer trying to find a good formulation of Theorem \autoref{thm:fiber} that was plausible for singular spectral varieties. Eventually GPT 6.2 arrived at some very complicated version of Theorem \autoref{thm:fiber}, which I got it to massage into the statement in this note.
	\item At this point it was clear how to produce an analgoue of the $\mathbb{C}^\times$-action on the moduli of Higgs bundles which gave all the desired statements and more.
\end{enumerate}
To be completely clear, \emph{all the proofs are due to the computer}. In fact I am happy to attribute all of the ideas herein to it. In general I think it is extremely difficult (and largely futile) to measure the human contribution to a project that involves heavy AI usage; each additional prompt to the model scales inference compute, so it is not clear that the content of those prompts was particularly important. Since Theorem \ref{thm:rigid} was a relatively well-known open conjecture and a proof can be elicited from publicly available models, it seems likely to me that it was already known internally at OpenAI or Anthropic or both. I've also been asked to share the prompts/conversations that elicited these results; I'll post those, as well as all the TeX output of those conversations, to GitHub at \href{https://github.com/chocolitt/non-archimedean-hitchin}{https://github.com/chocolitt/non-archimedean-hitchin}.

Nonetheless I think there is some beautiful and fundamental mathematics here that would be well-worth understanding properly and developing in further detail. Some additional connections that I think would be worth understanding better:
\begin{enumerate}
	\item It seems likely to me that the abelianization/non-abelianization recipes of this note have some connection to family Floer homology, about which I know essentially nothing. 
	\item The appearance of the stack of microlocal perverse sheaves in the theory of abelianization developed here seems somewhat analogous to the appearance of the Simpson gerbe in $p$-adic non-abelian Hodge theory. I don't know how to make any formal connection between the two, but this seems worth pursuing further.
	\item There is a choice of phase involved in Theorem \autoref{thm:fiber}, and I don't really understand what it really means. As far as I can tell it doesn't have an analogue in complex non-abelian Hodge theory.
	\item I also find the the abelianization/non-abelianization procedure underlying Theorem \autoref{thm:fiber} somewhat opaque. It would be good to find a better description.
\end{enumerate}
I am hoping to organize a seminar on the theory here, with the goal of understanding the situation a bit better. Please let me know if you are interested in participating. My hope is that the seminar will result in a more human development of this theory, with a write-up that would be the joint work of the seminar participants.

\section{The non-archimedean Hitchin map}\label{sec:harmonic}

We construct the map $h_K^{\an}$ of Theorem~\ref{thm:hitchin}. Its value at a local system is obtained by differentiating a harmonic metric in apartment coordinates. Lemma~\ref{lem:independence} shows that the resulting polynomial is independent of the metric. We may assume $\dim X>0$, the case of a point being immediate.

\subsection{Harmonic metrics}\label{sec:metrics}
Let $F$ be a spherically complete algebraically closed non-archimedean field with $v(F^\times)=\R$. Here spherical completeness means that every nested family of nonempty closed balls has nonempty intersection. Fix a local system $\mathbb{V}$ of $F$-vector spaces of rank $r$ on $X$.

On a finite-dimensional $F$-vector space $V$ we write norms additively, so that $\nu(u)=-\log\|u\|$ and $\nu(au)=v(a)+\nu(u)$. A decomposition $V=\bigoplus_i V_i$ is orthogonal for $\nu$ if
\begin{equation*}
                  \nu\Big(\sum_i u_i\Big)=\min_i\nu(u_i)
                  \qquad(u_i\in V_i).
\end{equation*}
We set $\nu(0)=+\infty$. An orthogonal basis $(e_i)$ is orthonormal if $\nu(e_i)=0$ for all $i$. Spherical completeness gives an orthogonal basis for every norm. Since $v(F^\times)=\R$, we can make this basis orthonormal by multiplying each $e_i$ by a scalar of valuation $-\nu(e_i)$. In~\S\ref{sec:projections} we similarly divide a map of norm $d>0$ by a scalar of absolute value $d$ before reduction. The ground field $K$ may have arbitrary value group (see~\S\ref{sec:hitchin-map}).

For a subspace $W\subset V$ the quotient norm is $\nu_{V/W}(\bar u)=\sup_{w\in W}\nu(u+w)$. On $\bigwedge^j V$ we use the norm for which the exterior products of $j$ distinct basis vectors in increasing order are orthogonal, with additive norms the sums of the corresponding $\nu(e_i)$. Operator norms are always written multiplicatively.

The enlarged building of $\GL(V)$ is the space of additive norms on $V$. The apartment of a basis $(e_i)$ consists of the norms for which the lines $Fe_i$ are orthogonal. It has Euclidean coordinates $(\nu(e_i))_i$. Any two norms lie in a common apartment, and the Euclidean metrics give the building a complete $\mathrm{CAT}(0)$ metric. A \emph{flat} is an isometrically embedded Euclidean space. The reduced building is the quotient by addition of constants to $\nu$. The complementary Euclidean factor is given by the induced norm on $\det V$.

\begin{definition}\label{def:harmonic}
A \emph{metric} on $\mathbb{V}$ is a continuous family of additive norms~$\nu_x$ on~$\mathbb{V}_x$, or equivalently a monodromy-equivariant map from~$\widetilde X$ to the enlarged building. For a fixed K\"ahler metric on~$X$, we call~$\nu$ \emph{harmonic} if this map locally minimizes the energy of Korevaar and Schoen~\cite{KS}, normalized as in~\S\ref{sec:energy}. A \emph{regular chart} for~$\nu$ is a simply connected open set on which the map takes values in a single apartment.
\end{definition}

\begin{lemma}\label{lem:harmonic}
Every semisimple~$\mathbb{V}$ admits a metric of minimum energy among equivariant maps. Any harmonic metric is locally Lipschitz and admits regular charts off a closed set of real Hausdorff codimension at least two. Its apartment coordinates on a regular chart are pluriharmonic.
\end{lemma}

\begin{proof}
We use the existence and regularity theorems of~\cite{GS,KS} in the generality of~\cite[Theorems~1.1, 1.3 and~7.5]{BDM}. On an irreducible summand the action on the reduced building has no fixed point at infinity, since such a point would give an invariant flag. Thus the existence theorem applies. The projection to the Euclidean factor of the enlarged building is determined by the harmonic metric on the determinant in Example~\ref{ex:rankone}.

Take the orthogonal sum over the irreducible summands. The product of their enlarged buildings is closed and convex in the enlarged building of~$\mathbb{V}$. Nearest point projection is equivariant and does not increase energy, proving minimality. The regularity theorems give the assertions about an arbitrary harmonic metric, with a flat in place of the apartment of a basis.

To pass from a flat to such an apartment, shrink the chart so that its image is bounded and include the flat in a maximal flat $A$. In apartment coordinates on $A$ choose two points far apart in opposite directions along a line whose direction has pairwise distinct coordinates. We can arrange that every difference $x_i-x_j$ on the image lies between its values at these two points. Choose a common orthogonal basis for the corresponding two norms. Its apartment contains the image, since its intersection with $A$ is cut out by inequalities $x_i-x_j\le a$~\cite[Corollary~4.4.6 and Proposition~4.6.1]{KL}.
\end{proof}

\subsection{Independence of the metric}
On a regular chart choose a parallel basis~$(e_i)_{i=1}^r$ defining the apartment. Form the monic polynomial~$P_\nu(T)$ with roots
\begin{equation}\label{eq:apartment}
                    \xi_i=2\partial\nu_x(e_i)\,,\qquad 1\le i\le r\,.
\end{equation}
These are holomorphic one-forms with real parts~$d\nu_x(e_i)$. Their sum is the form of~\eqref{eq:line} for~$\det\mathbb{V}$.

\begin{lemma}\label{lem:independence}
Let~$\nu$ be a harmonic metric on~$\mathbb{V}$. The polynomials~$P_\nu(T)$ on regular charts are the restrictions of a single polynomial with coefficients in~$\A(X,r)$. This polynomial is independent of~$\nu$ and of the K\"ahler metric. It is unchanged by extension of the valued field.
\end{lemma}

\begin{proof}
Let~$\nu,\nu'$ be two harmonic metrics, possibly for different K\"ahler metrics. For $1\le j\le r$ consider the function
\begin{equation}\label{eq:exterior}
 d_j(\nu_x,\nu'_x)=\log\left\|\id\colon
        {\textstyle\bigwedge^j}(\mathbb{V}_x,\nu'_x)\longrightarrow
        {\textstyle\bigwedge^j}(\mathbb{V}_x,\nu_x)\right\|.
\end{equation}
If either norm varies by distance $\delta$ in the building, then $d_j$ varies by at most $\sqrt j\,\delta$. Indeed, by submultiplicativity it suffices to compare the two norms in a common apartment. On each exterior basis vector the difference of the additive norms is a sum of $j$ coordinate differences. Thus $d_j$ is locally Lipschitz by Lemma~\ref{lem:harmonic}.

On a common regular chart let~$B$ be the change of basis matrix from a parallel basis~$(e'_i)$ for~$\nu'$ to one~$(e_i)$ for~$\nu$. Then~$d_j$ is the maximum, over the nonzero minors of size~$j$, of the pluriharmonic functions
\begin{equation*}
       \log|\det B_{I,J}|+\sum_{k\in J}\nu'_x(e'_k)-\sum_{i\in I}\nu_x(e_i)\,.
\end{equation*}
In particular~$d_j$ is subharmonic there.

Write~$n=\dim_\R X$. Cover a compact part of the locus where one of the metrics admits no regular chart by finitely many balls of radii~$r_i$ with~$\sum_i r_i^{n-1}$ arbitrarily small. Choose a cutoff equal to zero on these balls and one outside the concentric balls of twice the radii, with $L^1$ norm of the gradient bounded by a constant times $\sum_i r_i^{n-1}$. Since~$d_j$ has locally bounded gradient, the subharmonicity inequality holds distributionally on~$X$. Compactness implies that~$d_j$ is constant.

At a fixed point of the chart we can choose minors attaining the maxima for $1\le j\le r$ so that both the row sets and the column sets are nested. Rescale the two bases to be orthonormal at the point. Use an entry of largest absolute value as pivot and eliminate the other entries in its row and column. These operations and their inverses are integral, so they preserve the maximum absolute value of the minors of each size. Repeat on the remaining matrix. The pivots have nonincreasing absolute values, and the product of the first~$j$ pivots is, up to sign, the original minor on the rows and columns chosen so far.

For each of these minors the corresponding pluriharmonic function attains its upper bound $d_j$ at the chosen point and is therefore constant. Subtracting consecutive identities and applying $2\partial$ identifies the two multisets of one-forms. Taking~$\nu'=\nu$ also proves agreement on overlaps of regular charts.

The coefficients are locally bounded by Lemma~\ref{lem:harmonic}. The same cutoff argument gives the~$\bar\partial$ equation distributionally across the exceptional set. Thus the coefficients extend to holomorphic symmetric differentials on $X$.

After extension of the valued field the original building embeds isometrically as a closed convex subspace of the new building. Nearest point projection shows that a locally minimizing map remains locally minimizing, and its apartment coordinates are unchanged.
\end{proof}

\subsection{The Hitchin map}\label{sec:hitchin-map}
Let $K$ be a complete non-archimedean field. Since~$\pi_1(X)$ is finitely presented, the representation scheme is of finite type over~$\Z$, as is its affine quotient by~$\GL_r$~\cite[Theorems~6.3.3 and~9.1.4]{Alp}. Over an algebraically closed field two representations have the same image in the quotient if and only if their orbit closures meet~\cite[Theorem~5.3.1]{Alp}. The unique closed orbit in each orbit closure is that of the semisimplification.

Let $z\in\MB(X,r)_K^{\an}$. Write $\cH(z)$ for the completion of the fraction field of the coordinate ring modulo the kernel of the seminorm $z$, with the induced absolute value. Over an algebraically closed valued extension $F$ of $\cH(z)$, the point $z$ is represented by a semisimple local system $\mathbb{V}$. Even a $K$-rational point need not have a representative over $K$.

To obtain $F$ as in~\S\ref{sec:metrics} one may adjoin elements of the requisite values, take an algebraic closure and then a maximal immediate extension.

\begin{definition}\label{def:hitchin}
The \emph{spectral polynomial} of a local system with harmonic metric $\nu$ is $P_\nu(T)$. The \emph{non-archimedean Hitchin map}
\[
 h_K^{\an}\colon\MB(X,r)_K^{\an}\longrightarrow\A(X,r)
\]
sends $z$ to the coefficient vector of the spectral polynomial of its semisimple representative $\mathbb{V}$. We denote its restriction to $\MB(X,r)(K)$ by $h_K$.
\end{definition}

Any two valued extensions of~$\cH(z)$ admit a common one~\cite[Lemma~5.2]{Gub}. The two semisimple representatives become isomorphic after passing to an algebraic closure there. Lemma~\ref{lem:independence} thus shows that~$h_K^{\an}$ is well defined and commutes with valued extension.

\subsection{Semisimplification}

\begin{lemma}\label{lem:ss}
Suppose a local system admits a harmonic metric. Its semisimplification has the same spectral polynomial.
\end{lemma}

\begin{proof}
Let~$W\subset\mathbb{V}$ be a local subsystem. We show that the restriction and quotient metrics are harmonic and that their spectral polynomials have product~$P_\nu$.

On~$\widetilde X$ take a parallel generator of~$\det W$. In a regular chart its additive norm is the minimum of harmonic functions, one for each nonzero Pl\"ucker coordinate. Subtract the real part of a primitive of the form~\eqref{eq:line} for~$\det W$. The difference descends to~$X$ and is superharmonic by the cutoff argument of Lemma~\ref{lem:independence}. It is therefore constant.

A Pl\"ucker coordinate attaining the minimum at one point of a regular chart thus attains it throughout the chart. Projection of~$W$ onto the corresponding sum of lines is an isometry. Indeed, write~$W$ as the graph of a map to the complementary sum. Its entries are signed ratios of minors to the chosen minor. The minimality inequalities give operator norm at most one. The complementary sum maps isometrically to the quotient.

The restriction and quotient metrics are locally Lipschitz, since inequalities between norms pass to subspaces and quotients. On regular charts both metrics are harmonic, and the product of their spectral polynomials is $P_\nu$. On a ball take the harmonic replacement of either metric with the same boundary values. The distance to the replacement is subharmonic off the exceptional set, hence everywhere by the same cutoff argument. It vanishes on the boundary, so the maps agree. Now apply the assertion to a composition series.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The spectral variety}\label{sec:spectral}

\begin{definition}\label{def:spectral}
Let $b\in\A(X,r)$. Suppose that for every $x\in X$ we have a factorization in $(\Sym T_x^*X)[T]$
\begin{equation}\label{eq:cycle}
       T^r+b_1(x)T^{r-1}+\cdots+b_r(x)
                   =\prod_{\xi\in S_x}(T-\xi)^{m_\xi}
\end{equation}
with $S_x\subset T_x^*X$ finite and $m_\xi>0$. Let $S\subset T^*X$ be the reduced complex analytic subspace with fibers $S_x$, with projection $\pi\colon S\to X$. The \emph{spectral cover} of $b$ is
\begin{equation*}
          Y=\sum_\alpha m_\alpha[S_\alpha],\qquad [Y]=b\,,
\end{equation*}
where $[S_\alpha]$ denotes the cycle of multiplicity one on the irreducible component $S_\alpha$ and $m_\alpha$ is its generic multiplicity in~\eqref{eq:cycle}. We also call $Y$ the \emph{spectral cycle}, or the \emph{spectral curve} if $X$ is a curve.

Write $U$ for the \emph{ordinary locus}, where $\#S_x$ is maximal, and $S^\circ=\pi^{-1}(U)$. We call $X\setminus U$ the \emph{discriminant}. We identify $y\in S_x$ with $(x,\xi_y)$ and write $m_y=m_{\xi_y}$. Over $U$ we use the word \emph{sheet} for a local section of $\pi$ and often denote it by its value $y$ at $x$. The Liouville form $\lambda$ on $S$ is the restriction of the tautological form on $T^*X$. On the sheet through $y$ its value at $x$ is $\xi_y$.
\end{definition}

\begin{lemma}\label{lem:spectral}
For either Hitchin map, every polynomial in the image admits the factorization~\eqref{eq:cycle}. For any $b$ admitting such a factorization the multiset of roots varies continuously with $x$. In the notation of Definition~\ref{def:spectral}, the projection~$\pi\colon S\to X$ is finite, each component of~$S$ dominates~$X$, and~$S^\circ\to U$ is \'etale.
\end{lemma}

\begin{proof}
For the complex Hitchin map the factorization follows by simultaneous triangularization of commuting endomorphisms. For the non-archimedean map it holds on regular charts by~\eqref{eq:apartment}. Evaluation on a local frame of~$T_X$ gives a monic equation for each coordinate of each root. Thus the roots remain locally bounded. The factorization persists in the limit, and uniqueness of the multiset in~\eqref{eq:cycle} implies continuity.

The equations obtained by substituting $T=\xi$ in~\eqref{eq:cycle} are holomorphic in $(x,\xi)$ and cut out $S$ set-theoretically. The monic equations for the coordinates imply that $\pi$ is finite. The image of each component is therefore analytic. Outside the union of the images of the components which do not dominate $X$, every root lies on a component dominating $X$. By continuity this holds everywhere.

Put $m=\max_x\#S_x$. A point $x$ lies in the discriminant if and only if for every $v\in T_xX$ the polynomial obtained by evaluation at $v$ has fewer than $m$ distinct roots. This condition on a scalar polynomial is algebraic, since the map from roots to coefficients is finite. Equating to zero the coefficients in $v$ of the resulting polynomials gives local holomorphic equations for the discriminant.

At~$x\in U$ choose a tangent vector separating the covectors in~$S_x$ and extend it to a local holomorphic vector field. Take disjoint small disks about the resulting values. The average of the roots in each disk, counted with multiplicity, varies holomorphically and equals their common value by maximality of~$|S_x|$. Repeating this with nearby vector fields recovers the sheets as disjoint holomorphic graphs.
\end{proof}

By a primitive of $\lambda$ on an open subset of $S$ we mean a continuous function whose pullback to a resolution has differential equal to the pullback of $\lambda$.

\begin{lemma}\label{lem:primitives}
Near each~$q\in S$ the Liouville form~$\lambda$ has a continuous primitive~$H$ vanishing at~$q$, holomorphic on the normalization and with locally subanalytic graph. Any two primitives differ by a locally constant function.
\end{lemma}

\begin{proof}
Take a resolution $\mu\colon\widetilde S\to S$ and put $f=\pi\circ\mu$ and $\alpha=\mu^*\lambda$. We claim that $d\alpha=0$. This is automatic for curves. If $n=\dim_\C X\ge2$, let $\omega$ be a K\"ahler form on $X$. The finiteness of $\pi$ and properness of $\mu$ imply that $\widetilde S$ is compact. By Stokes' theorem,
\begin{equation*}
 \int_{\widetilde S}d\alpha\wedge\overline{d\alpha}\wedge f^*\omega^{n-2}=0\,.
\end{equation*}
Since $d\alpha$ has type $(2,0)$, the integrand is nonnegative. On the dense open set where $f$ is \'etale it is a positive multiple of $|d\alpha|_{f^*\omega}^2$ times the volume form. Thus $d\alpha=0$.

The restriction of $\alpha$ to the fiber over $q$ vanishes. A sufficiently small neighborhood retracts onto this fiber, so $\alpha$ has a primitive there vanishing on the fiber.

To descend the primitive, choose a stratification of $\widetilde S\times_S\widetilde S$. Here and below a \emph{stratification} is a locally finite partition into connected smooth real subanalytic submanifolds, called strata, such that the closure of each stratum is a union of strata.

The difference of the two pullbacks of the primitive is constant on each stratum and vanishes over~$q$. By local finiteness and properness we may discard the strata whose closures miss the fiber. The difference is then zero. Hence the primitive descends to a continuous function near~$q$ with locally subanalytic graph, by properness. Its pullback to the normalization is holomorphic by normality. The difference of any two primitives is locally constant, as one sees after pullback to the resolution.
\end{proof}

We integrate~$\lambda$ on a path in~$S$ by adding the increments of local primitives, even when the path changes branches at a singular point. This gives the period homomorphism
\begin{equation}\label{eq:period}
 I_Y\colon H_1(S,\Z)\longrightarrow\R,\qquad
 \gamma\longmapsto\re\int_\gamma\lambda\,.
\end{equation}

\section{Microlocal sheaves on the spectral variety}\label{sec:micro}

Fix a spectral cover $Y$ with support $S$ as in Definition~\ref{def:spectral} and a field or valuation ring $R$. In Proposition~\ref{prop:flags} we describe the microlocal sheaves of Theorem~\ref{thm:fiber} in terms of a local system on $S^\circ$ and filtrations at the points of $S\setminus S^\circ$.

\subsection{Microlocal sheaves and microstalks}\label{sec:microstalks}

\begin{construction}\label{con:lift}
Choose a primitive $H$ of $\lambda$ on an open subset $V\subset S$ and write $t$ for the coordinate on $\R$. The \emph{conification} of $S$ over $V$ is the cone
\begin{equation*}
       \Lambda_H=\big\{(x,\re H(y);\tau(dt-\re\xi_y)):
                       y=(x,\xi_y)\in V,\ \tau>0\big\}
                    \subset T^*(X\times\R)
\end{equation*}
in the real cotangent bundle. A cotangent direction is a nonzero real covector up to positive scaling. The map
\[
 \iota_H\colon V\longrightarrow (T^*(X\times\R)\setminus 0)/\R_{>0},\qquad
 y\longmapsto \big(\pi(y),\re H(y);[dt-\re\xi_y]\big)
\]
identifies $V$ with the directions of $\Lambda_H$, since a complex linear form is determined by its real part. Replacing $H$ by $H'$ translates $t$ by the locally constant function $\re(H'-H)$.
\end{construction}

\begin{definition}\label{def:micro}
Let $\Omega$ be an open set of cotangent directions on $X\times\R$. The microsupport of a complex of sheaves $G$ misses $\Omega$ if and only if
\[
             (\mathrm R\Gamma_{\{f\ge f(a)\}}G)_a=0
              \qquad\text{whenever }(a,[df_a])\in\Omega
\]
for every real $C^1$ function $f$ defined near $a$~\cite[Ch.~V]{Kash}. Here $\mathrm R\Gamma_Z$ denotes the derived functor of sections with support in $Z$, with values in sheaves.

To $\Omega$ assign the Verdier quotient of the derived $\infty$-category of sheaves of $R$-modules on $X\times\R$ by the complexes whose microsupport misses $\Omega$. Sheafify this presheaf of $\infty$-categories~\cite[\S6]{NS}. Pull back by $\iota_H$ the full substack of objects microsupported in the directions of $\Lambda_H$, working locally where these directions form a closed set.

The translations of Construction~\ref{con:lift} identify these stacks on overlaps and satisfy the cocycle condition. Write $\mu\mathrm{Sh}(S;R)$ for the stable $\infty$-category of global sections of the resulting stack on $S$. Its objects are \emph{microlocal sheaves} on the conification of $S$.

For $y\in S^\circ$ write $h$ for $\re H$ on the sheet through $y$, viewed as a function near $\pi(y)$. The \emph{microstalk} of $M\in\mu\mathrm{Sh}(S;R)$ at $y$ is computed from a representative $G$ of its germ at $\iota_H(y)$ by
\[
              M_y=\big(\mathrm R\Gamma_{\{t\ge h(x)\}}G\big)_{(\pi(y),h(\pi(y)))}.
\]
Taking $f(x,t)=t-h(x)$ above shows that this functor factors through the quotient.

Write $\mathcal P(S;R)$ for the full subcategory of the homotopy category of $\mu\mathrm{Sh}(S;R)$ consisting of those $M$ for which, at every $y\in S^\circ$,
\[
 H^i(M_y)=0\quad(i\ne0),\qquad H^0(M_y)\ \text{is a finite free $R$-module}.
\]
The rank may vary between components and may be zero. We impose no further condition over the discriminant. The morphisms are given by
\[
 \Hom_{\mathcal P(S;R)}(M,N)
    =H^0\mathrm R\Hom_{\mu\mathrm{Sh}(S;R)}(M,N).
\]
\end{definition}

For example, the constant sheaf on $\{t\ge h(x)\}$ extended by zero has microstalk $R$ in degree zero.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:microstalks}
For $M\in\mathcal P(S;R)$ the modules $L(M)_y=H^0(M_y)$ are the fibers of a natural local system $L(M)$ on $S^\circ$.
\end{lemma}

\begin{proof}
Fix $y\in S^\circ$ and use the notation of Definition~\ref{def:micro}. By~\cite[Proposition~7.9]{NS} the germ at $\iota_H(y)$ is represented, modulo locally constant complexes, by a complex $G$ whose microsupport off the zero section lies in the positive conormal bundle of the graph of $h$. This applies even when other graphs pass through the same point, since their conormal directions are distinct.

Put $s=t-h(x)$ and write $\operatorname{fib}$ for the mapping cone shifted by $[-1]$. The local cohomology triangle gives, for $\eps>0$ sufficiently small,
\[
 (\mathrm R\Gamma_{\{s\ge0\}}G)|_{s=0}
   \simeq\operatorname{fib}\big(G|_{s=0}\longrightarrow G|_{s=-\eps}\big),
\]
where the arrow is specialization to the negative side. The restrictions to $s=\pm\eps$ are locally constant. Applying the same triangle with $-s$ in place of $s$ gives $G|_{s=0}\simeq G|_{s=\eps}$, since the negative conormal is absent. Thus the complex on the left is locally constant. This construction vanishes on locally constant complexes and commutes with the translations of Construction~\ref{con:lift}. Hence the degree zero cohomology sheaves glue to give $L(M)$.
\end{proof}

\subsection{Flags at a branch point}\label{sec:flags}
Fix $p\in X$ and a ball $D$ about $p$. For each $q\in S_p$ we will describe the germ of a microlocal sheaf at $q$ by a family of filtrations of a single module $W_q$. The sheets which come together at $q$ index the graded summands of the filtration.

Choose disjoint neighborhoods of the points of $S_p$ as in Lemma~\ref{lem:primitives} and shrink $D$ so that they cover $\pi^{-1}(D)$. Let $H$ be the primitive of $\lambda$ on $\pi^{-1}(D)$ vanishing on $S_p$. For $x\in D$ write $S_{x,q}$ for the points of $S_x$ in the neighborhood of $q$. These points \emph{specialize to} $q$ as $x$ tends to $p$. Put $h_y=\re H(y)$.

\begin{definition}\label{def:filtration}
Let $W$ be a finite free $R$-module. For each $x\in D\cap U$ let $(F_x^{>t})_{t\in\R}$ be a decreasing filtration of $W$ by submodules. We say that $F$ is \emph{locally split with weights $h_y$} if each $x$ has a neighborhood on which one can label the sheets in $S_{x,q}$ and choose a single decomposition $W=\bigoplus_y W_y$ into free summands such that
\begin{equation}\label{eq:filtration}
 F_{x'}^{>t}=\bigoplus_{h_y(x')>t} W_y\qquad(t\in\R)
\end{equation}
for every $x'$ in the neighborhood. Here $h_y(x')$ is the weight of the continuation of $y$ to $x'$. We use the same definition for any finite family of real-valued functions on a parameter space, requiring a local splitting in all the parameters at once.
\end{definition}

We index the flag by the weights, retaining repeated steps if a summand is zero. Write
\[
 F_x^{\ge a}=\bigcap_{t<a} F_x^{>t},\qquad
 \operatorname{gr}^a_F W=F_x^{\ge a}/F_x^{>a}.
\]
The step indexed by $y$ is $F_x^{\ge h_y}$. When $h_y=a$, the image of $W_y$ in this quotient is intrinsic, even if several sheets have weight $a$. Indeed, choose $v\in T_xX$ such that the numbers $\re\xi_y(v)$ for these sheets are pairwise distinct. They are the derivatives of the weights in the direction $v$. Moving a small distance from $x$ in the directions $v$ and $-v$ therefore induces two flags on the quotient in opposite orders. Intersecting their steps indexed by $y$ recovers the image of $W_y$.

\medskip
\noindent\emph{Chambers and faces.} A stratification in the sense of~\S\ref{sec:spectral} is \emph{adapted} to a set if the set is a union of strata. A stratum is \emph{incident to} a point if its closure contains the point.

A \emph{chamber} is an open stratum. A \emph{face} is a stratum of real codimension one. A face always means the stratum itself, without its boundary. Near any point of a face there are two local chambers, one on either side. A crossing of the face orders these two sides, denoted by $-$ and $+$ in the order in which they are traversed.

Fix $-\pi/2<\theta<\pi/2$ and put
\begin{equation*}
       \ell_\theta=e^{i\theta}\R_{>0},\qquad
       b_\theta(w)=\im(e^{-i\theta}w),\qquad t_y=b_\theta(H(y)).
\end{equation*}
To specify which blocks of a transition matrix may be nonzero, we compare two sheets over the same point. Write
\[
 T=S\times_X S,\qquad T^\circ=(S^\circ\times_U S^\circ)\setminus\Delta_{S^\circ/U},
\]
where $\Delta_{S^\circ/U}$ is the diagonal. Let $\varpi\colon T\to X$ be the projection and $\pr_1,\pr_2\colon T\to S$ the two projections. On $\varpi^{-1}(D)$ put
\[
 f_H(y,z)=H(z)-H(y).
\]
On $T^\circ$ over $D$ we have $df_H=\pr_2^*\lambda-\pr_1^*\lambda$. Since $\varpi$ is \'etale there, we may view $df_H$ at $(y,z)$ as the nonzero covector $\xi_z-\xi_y$.

For $x\in D\cap U$ and distinct $y,z\in S_{x,q}$ consider the condition
\begin{equation}\label{eq:primary}
                         f_H(y,z)\in\ell_\theta.
\end{equation}
Equivalently, $t_z=t_y$ and $h_z>h_y$. Near a pair satisfying~\eqref{eq:primary}, $\varpi$ maps this locus isomorphically onto a smooth real analytic hypersurface in $D\cap U$. Several pairs may give the same hypersurface.

\begin{lemma}\label{lem:pair-strata}
Let $V\subset D\cap U$ be subanalytic in $D$, and let $C_1,\ldots,C_m$ be relatively closed subsets of $T^\circ|_V$ subanalytic in $\varpi^{-1}(D)$. There is a stratification of $D$ adapted to $V$ and the discriminant such that along each stratum in $V$ the pairs belonging to each $C_i$ are locally constant under continuation.
\end{lemma}

\begin{proof}
The locus where $\#(C_i\cap\varpi^{-1}(x))\ge k$ is the image of the set of $k$ distinct points of $C_i$ over the same $x$. It is subanalytic by properness of $T\times_X\cdots\times_X T\to X$. Choose a stratification adapted to these loci, $V$ and the discriminant. Along a stratum in $V$ the number of pairs in $C_i$ is constant. Since $C_i$ is relatively closed in a finite covering of $V$, the pairs themselves are locally constant.
\end{proof}

Apply the lemma with $V=D\cap U$ to $f_H^{-1}(0)$ and $f_H^{-1}(\overline{\ell}_\theta)$ on the pairs specializing to the same $q$. Thus on each face the pairs satisfying~\eqref{eq:primary} are locally constant. We allow arbitrary refinements of this stratification.

\Needspace{10\baselineskip}
Proposition~\ref{prop:flags} will identify $\mathcal P(S;R)$ with the following category.

\begin{definition}\label{def:splittings}
\emph{Filtered microlocal data} over $R$ for the ray $\ell_\theta$ consist of the following.
\begin{enumerate}[(1)]
\item A local system $L$ of finite free $R$-modules on $S^\circ$.
\item For each $p\in X$ and $q\in S_p$, a finite free $R$-module $W_q$ and, on each chamber in $D$, a parallel isomorphism
\[
            \varphi_x\colon W_q\xrightarrow{\sim}
                     \bigoplus_{y\in S_{x,q}}L_y .
\]
We take these data as germs at $p$, so that we may always shrink $D$. At a crossing of a face at $x$, continue the two isomorphisms to $x$ by parallel transport in $L$ and form the transition matrix
\[
                J=\varphi_x^+(\varphi_x^-)^{-1}.
\]
The diagonal blocks of $J$ are identities. For $z\ne y$ the block $J_{zy}\colon L_y\to L_z$ vanishes unless~\eqref{eq:primary} holds for $(y,z)$ on the face.
\item For $p'\in D$ group the sheets near $p'$ according to the point $q'\in S_{p',q}$ to which they specialize. On a common refinement near $p'$, the block of $J$ from each group to itself must equal the transition matrix prescribed in~(2) at $q'$, using the primitive $H-H(q')$ there. A nonzero block from the group of $q'$ to that of $q''\ne q'$ requires $\re H(q'')>\re H(q')$.
\end{enumerate}
A morphism is a map $f\colon L\to L'$ of $R$-local systems on $S^\circ$ such that for each $q\in S_p$ the map
\[
       (\varphi'_x)^{-1}\Big(\bigoplus_{y\in S_{x,q}} f_y\Big)\varphi_x
                    \colon W_q\longrightarrow W'_q
\]
is independent of the chamber on a common refinement near $p$. Composition is that of maps of local systems.
\end{definition}

On refining the stratification we restrict the $\varphi_x$ to the new chambers. Thus the transition across a face inside an old chamber is the identity.

Equivalently, in~(2) one may specify the matrices $J$. Reversing a crossing replaces $J$ by $J^{-1}$. For every closed piecewise smooth path in $D\cap U$ based in a chamber, transverse to the faces and avoiding strata of codimension at least two, the product of these matrices and the intervening parallel transports must be the identity. This includes small loops about the discriminant. Transport from a base point then gives the isomorphisms $\varphi_x$, with $W_q$ the direct sum at the base point.

The filtration on $W_q$ is given by~\eqref{eq:filtration}, using $W_y=\varphi_x^{-1}(L_y)$ in a chamber. To see that it is locally split near $p'\in D\cap U$, apply~(3) there. Each group consists of one sheet, and a nonzero off-diagonal block requires $h_z>h_y$ at $p'$. These strict inequalities persist on a smaller ball. Thus every transition on this ball preserves the filtration for every point of the ball. Any one of the decompositions splits it throughout the ball.

\subsection{Rotation of filtrations}\label{sec:rotate}

To recover the decompositions of Definition~\ref{def:splittings} we rotate the weights $h_y=\re H(y)$ and intersect two opposite flags (Lemma~\ref{lem:opposite}). We retain the notation of~\S\ref{sec:flags} and may restrict to the sheets specializing to any subset of $S_p$. We first give a criterion for a family of filtrations to admit a common splitting.

\begin{lemma}\label{lem:flag-paths}
Let $h_1,\ldots,h_n\colon [a,b]\to\R$ be continuous functions. Suppose that the $h_i(a)$ are pairwise distinct, as are the $h_i(b)$, and that for $i\ne j$ the function $h_i-h_j$ either is nowhere zero or has a unique zero at which it changes sign.

Let $F$ be a locally split filtration of $W$ with weights $h_1,\ldots,h_n$. Then a single decomposition of $W$ splits $F$ throughout $[a,b]$. The indexed flags at $a$ and $b$ determine $F$.
\end{lemma}

\begin{proof}
Order the indices by decreasing weight. Where the weights are pairwise distinct, the flag is locally constant. Suppose that at $s_0$ only $h_i$ and $h_j$ coincide, with $h_i>h_j$ immediately to the left of $s_0$. The flags on either side differ only in the step between two common submodules $V\subset V'$. By local splitting, the corresponding submodules of $V'/V$ are complementary.

Start with a splitting at $a$. At each such $s_0$ the new complement to $W_i$ in $V'/V=W_i\oplus W_j$ is the graph of a map $W_j\to W_i$. Replace $W_j$ by this graph in $W$. This preserves all flags for $s<s_0$, since $h_i(s)>h_j(s)$ there. If several weights coincide at one point, use a local splitting there to reverse the order in each set of equal weights by successive adjacent transpositions. Each pair is transposed at most once. The splitting also gives the flag at $s_0$, where summands of equal weight occur in a single step.

Put $A_i=\bigcap_{t<h_i(a)}F_a^{>t}$ and $B_i=\bigcap_{t<h_i(b)}F_b^{>t}$. For $a\le s\le b$ we have
\begin{equation*}
                  F_s^{>t}=\sum_{h_i(s)>t}(A_i\cap B_i).
\end{equation*}
Indeed, in a common splitting $A_i\cap B_i$ is the sum of $W_i$ and the $W_j$ for which $h_j>h_i$ at both endpoints. The latter inequality then holds throughout $[a,b]$. This proves the formula and hence uniqueness.
\end{proof}

\begin{lemma}\label{lem:flag-family}
Let $I$ be a compact interval and $h_1,\ldots,h_n\colon I\times[0,1]\to\R$ continuous. For each $u$ and $i\ne j$ suppose that $h_i(\cdot,u)-h_j(\cdot,u)$ has finitely many zeros, all in the interior of $I$, and changes sign at each zero. Suppose each such zero has a neighborhood containing exactly one zero of $h_i(\cdot,u')-h_j(\cdot,u')$ for all $u'$ sufficiently close to $u$.

Every locally split filtration with these weights on $I\times\{0\}$ extends uniquely to a locally split filtration on $I\times[0,1]$. The flags at the endpoints of $I$ are independent of $u$.
\end{lemma}

\begin{proof}
Fix $u$. Choose disjoint closed subintervals of $I^\circ$ about the points where two or more weights coincide, one such point in the interior of each subinterval. For $u'$ close to $u$, each difference has the same number of zeros in each subinterval as for $u$, by hypothesis and compactness. On the complement the order is unchanged.

Given a filtration at $u$, choose a common splitting on each subinterval by Lemma~\ref{lem:flag-paths}. Use the same decomposition with the weights at $u'$. The flags at the endpoints of the subinterval are unchanged, so these filtrations agree with the original flags on the complement. This gives a locally split family near $u$. In any such family the flags at the subdivision points are locally constant. The formula in the proof of Lemma~\ref{lem:flag-paths} therefore proves uniqueness. The same subdivision works starting at any nearby $u'$, since on each subinterval each pair of weights coincides at most once. The neighborhoods thus depend only on the weights. Compactness gives the extension over $[0,1]$.
\end{proof}

\begin{lemma}\label{lem:rotation}
Let $F$ be a locally split filtration with weights $h_y$ on the locus in $D\cap U$ where the $H(y)$ are pairwise distinct. As a germ at $p$, $F$ extends uniquely to a locally split filtration with weights
\begin{equation}\label{eq:rotate}
 h_y^\beta=\re(e^{-i\beta}H(y)),\qquad \beta\in J,
\end{equation}
for any compact interval $J\subset\R$ containing $0$. Local splitting is required on the product with $J$. Constant maps preserving the original filtrations preserve the extensions.
\end{lemma}

\begin{proof}
Suppose there are at least two sheets. Consider an oriented circle along which $\arg f_H$ has positive derivative on every local lift to $T^\circ$. For fixed $\beta$ cut the circle where the weights are pairwise distinct and continue the sheets along the interval. Each zero of $h_z^\beta-h_y^\beta$ is simple, hence varies uniquely with $\beta$.

By Lemma~\ref{lem:flag-family} the filtration extends for nearby $\beta$. The endpoint flags remain equal, so the extension descends to the circle. Uniqueness on the arcs between any two cuts gives independence of the cut. A finite subdivision gives the extension over $J$.

For a family of such circles the subintervals used in the proof of Lemma~\ref{lem:flag-family} may be chosen locally independently of the parameters. Thus the extension is locally split in all variables. The formula for $F_s^{>t}$ in the proof of Lemma~\ref{lem:flag-paths} gives the assertion about maps.

To construct the same circles for all pairs, consider the product
\[
             g(x)=\prod_{\tau\in T^\circ_x}f_H(\tau),
\]
restricting $T^\circ$ to the sheets under consideration. Since $df_H$ is nowhere zero there, $g$ is not identically zero. It extends holomorphically to $D$ by local boundedness. Take a log resolution of $E=(D\setminus U)\cup g^{-1}(0)$, isomorphic over $D\setminus E$~\cite{BM}.

In a polydisk centered over $p$ write the inverse image of $E$ as $w_1\cdots w_k=0$. Put $w_j=u_j^N$ for $j\le k$, with $N$ divisible by the orders of the local monodromies of $S^\circ$. Since the coordinate loops generate the fundamental group of the complement, the sheets become single-valued there. Each $H(y)$ extends across the hyperplanes by boundedness. Thus each $f_H(y,z)$ is a monomial in $u_1,\ldots,u_k$ times a unit, since it has no zeros off the hyperplanes. The monomial has positive degree since $H$ vanishes on $S_p$.

Rotate the first $k$ coordinates by $u_j\mapsto e^{is}u_j$. The derivative of the argument of the monomial is its degree, and that of the unit tends uniformly to zero as the polydisk shrinks.

Uniqueness gives descent under the deck transformations of the power maps. At a point over $p$ common to two charts, repeat the construction in a smaller polydisk in their intersection. The extensions agree on the resulting circles by uniqueness. Cover the fiber by finitely many polydisks relatively compact in the original charts. By properness they glue after shrinking $D$.
\end{proof}

Two flags with steps indexed by the same set in reverse orders are \emph{opposite} if the intersections of the corresponding steps form a direct sum decomposition splitting both flags. Here the step indexed by $y$ is $F^{\ge h_y^\beta}$ for the angle in question.

\begin{lemma}\label{lem:opposite}
Take~$J=[\theta-\pi/2,\theta+\pi/2]$ in Lemma~\ref{lem:rotation}. Where the $t_y$ are pairwise distinct, the flags at the endpoints of $J$ are opposite. The intersections of their respective steps indexed by $y$ give a decomposition splitting every flag for $\beta\in J$. Across an open face of the locus where two or more $t_y$ coincide, a nonzero block from~$y$ to~$z\ne y$ in the change of splitting requires~$H(z)-H(y)\in\ell_\theta$.
\end{lemma}

\begin{proof}
The endpoint weights in~\eqref{eq:rotate} are~$-t_y$ and~$t_y$. For $y\ne z$ the difference $h_y^\beta-h_z^\beta$ has exactly one zero in $J$. Thus the formula in the proof of Lemma~\ref{lem:flag-paths} gives the asserted splitting. For fixed $\beta$, both adjacent splittings induce the same filtration at a point of the face. Indeed, one can compute each step at a level different from every weight at that point. A nonzero block therefore requires
\begin{equation*}
        \re(e^{-i\beta}(H(z)-H(y)))\ge 0\qquad(\beta\in J)\,.
\end{equation*}
As the two complex values are distinct, their difference belongs to~$\ell_\theta$.
\end{proof}

\Needspace{8\baselineskip}
\subsection{From flags to microlocal sheaves}\label{sec:what}
\begin{proposition}\label{prop:flags}
For every ray~$\ell_\theta$ in the open right half-plane, $\mathcal P(S;R)$ is equivalent to the category of filtered microlocal data over $R$ for $\ell_\theta$ (Definition~\ref{def:splittings}). The local system $L$ attached to $M$ is $L(M)$ of Lemma~\ref{lem:microstalks}.
\end{proposition}

Fix $p\in X$, $q\in S_p$ and the ball $D$ of~\S\ref{sec:flags}, with $H(q)=0$. We first describe the filtration attached to the germ at $q$ of $M\in\mathcal P(S;R)$. Write $L=L(M)$ and denote by $\underline W$ the constant sheaf with fiber $W$.

\begin{lemma}\label{lem:normalization}
Each such germ has a representative $\cF[1]$, where $\cF$ is a subsheaf of the constant sheaf $\underline W_q$ for a finite free $R$-module $W_q$. For $x\in D\cap U$ the stalks $\cF_{(x,t)}=F_x^{>t}$ form a locally split filtration with graded summands $L_y$. These filtrations determine the germ. Morphisms between two such germs are precisely the maps $W_q\to W'_q$ preserving the filtrations.
\end{lemma}

\begin{proof}
By Nadler and Shende~\cite[\S6 and Proposition~7.9]{NS}, when the allowed directions over a point form a finite set of rays, germs with this microsupport constraint modulo locally constant complexes form the product of the microlocal categories at those rays. Thus our germ has a representative~$G$ near~$(p,0)$ with nonzero microsupport confined to the part of~$\Lambda_H$ near~$q$.

Choose $a<0<b$ and shrink $D$ so that $a<h_y<b$ for every $x\in D$ and $y\in S_{x,q}$. With~$\rho\colon D\times[a,b]\to D$ the projection, set
\begin{equation*}
 \cF=\operatorname{fib}\big(\rho^{-1}\mathrm R\rho_*G\longrightarrow G\big),
 \qquad W_q=\cF_{(p,a)}\,.
\end{equation*}
Here $\cF|_{t=a}$ is locally constant, so we identify it with the constant complex of fiber $W_q$. For example, if $G$ is the constant sheaf on $\{t\ge h(x)\}$ extended by zero, then $\cF$ is the constant sheaf on $\{t<h(x)\}$ extended by zero.

The inclusion of each fiber of $\rho$ is noncharacteristic, since the coefficient of $dt$ on $\Lambda_H$ is positive. On $\{x\}\times[a,b]$, the restriction of $G$ is locally constant away from the $h_y$. At $t=h_y$ its stalk agrees with the stalk immediately to the right, since the negative cotangent direction is absent from the microsupport. Subdivision thus identifies derived sections on any closed subinterval with the stalk at its right endpoint. By proper base change, $\mathrm R\rho_*G=G|_{t=b}$ is locally constant.

Consequently $G\to\cF[1]$ is an isomorphism modulo locally constant complexes. The functor $G\mapsto\cF[1]$ annihilates locally constant complexes and restricts to the identity on those vanishing at $t=b$. It therefore computes morphisms in the quotient. The construction is independent of $a,b$ as long as $a<h_y<b$ for all $y$.

For $a\le s\le t\le b$, evaluation at $s$ gives a map $\cF_{(x,t)}\to\cF_{(x,s)}$ by the description of sections on $[s,t]$. These maps are induced by morphisms of sheaves. For example, taking sections on $[a,t]$ with $(x,t)$ variable and evaluating at $a$ gives $\cF\to\underline W_q$.

Fix $x$ and choose a smaller interval $[s,t]$ containing just one of the distinct values $h_y$ in its interior, with neither endpoint among the weights. After restricting to a neighborhood of $x$, repeating the construction on this interval replaces $\cF$ by the cofiber of the map from the pullback of $\cF|_{D\times\{t\}}$ to $\cF$. By the same theorem of Nadler and Shende this cofiber splits canonically according to the distinct covectors at that value. For a single sheet over $U$, translating its graph to height zero gives a constant complex on the negative half-line extended by zero. Its value there is the microstalk.

For $x\in U$, start with $\cF_{(x,b)}=0$ and decrease the second coordinate. The successive cofibers are finite free modules in degree zero. Thus all maps $\cF_{(x,t)}\to\cF_{(x,s)}$ for $s\le t$ are injections with free cokernel. This holds for arbitrary $x$ as well. Indeed, we may increase $s$ and $t$ slightly to avoid all the weights without changing the stalks or the map. At these levels the stalks and map are locally constant in $x$, so we may compute them at a nearby point of $U$.

It follows that $\cF$ is a subsheaf of $\underline W_q$. At $x\in U$ choose levels separating the distinct values $h_y$ and split the resulting flag. In each successive quotient use the decomposition by covectors just constructed. This gives a single decomposition splitting the filtrations near $x$, with graded summands identified with the $L_y$ by Lemma~\ref{lem:microstalks}. The same argument of increasing $t$ slightly recovers every stalk from the filtrations over $U$. Thus the morphisms of germs are exactly the maps $W_q\to W'_q$ preserving those filtrations.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:flags}]
Start with the filtration of Lemma~\ref{lem:normalization}. Put $J=[\theta-\pi/2,\theta+\pi/2]$ as in Lemma~\ref{lem:opposite}. Where the $t_y$ are pairwise distinct, Lemmas~\ref{lem:rotation} and~\ref{lem:opposite} give summands $W_y(x)$. A nonzero off-diagonal block from $y$ to $z$ requires $h_z>h_y$. Projection to the graded piece of weight $h_y$ identifies $W_y(x)$ with its summand $L_y$. If several $h_y$ coincide, use the decomposition of this graded piece obtained by varying $x$ in opposite directions as in~\S\ref{sec:flags}. The diagonal blocks thus agree with parallel transport in $L$.

These splittings are uniquely determined by the filtration with weights $h_y$ and condition~(2) of Definition~\ref{def:splittings}. Indeed, a change with~$H(z)-H(y)=a e^{i\theta}$, $a>0$, raises the weight~$h_y^\beta$ by~$a\cos(\theta-\beta)>0$ for~$\beta$ in the interior of~$J$. This inequality persists nearby. Either adjacent splitting therefore gives the same flags near the crossing for these angles. By uniqueness in Lemma~\ref{lem:rotation}, we recover the summands by intersecting the steps of the flags for angles sufficiently close to the two endpoints of $J$.

To verify~(3) at a point $p'\in D$, choose real numbers separating the distinct values of $\re H(q')$ for $q'\in S_{p',q}$. In each successive quotient the germ splits according to the distinct covectors $q'$ of the given weight. If an off-diagonal block from $y$ to $z$ induces a nonzero map on this quotient, the limits of $H(y)$ and $H(z)$ at $p'$ are equal. Indeed, their difference belongs to $\overline\ell_\theta$ and has real part zero. Thus~\eqref{eq:primary} still holds after subtracting $H(q')$ on the sheets specializing to $q'$.

The induced decomposition of the quotient and the direct sum of the decompositions constructed at the individual $q'$ give the same filtration by real parts. By uniqueness applied to the whole quotient with these new primitives, the two decompositions agree. In particular no nonzero block joins distinct $q'$ with equal real parts of $H(q')$.

If $p'\in U$, each group consists of one sheet. Away from the other faces the decomposition extends by local constancy across $\varpi(f_H^{-1}(0)\cap T^\circ)$, since removing a proper complex analytic subset does not disconnect a small ball.

Conversely, suppose we are given filtered microlocal data. For $(p',t)$ take the sum in $W_q$ of the groups indexed by $q'$ with $\re H(q')>t$, using any nearby decomposition over $U$. By~(3) this submodule is independent of the decomposition. If a vector belongs to it, it still does after increasing $t$ slightly, and hence throughout a neighborhood of $(p',t)$. These submodules are therefore the stalks of a subsheaf $\cF\subset\underline W_q$. Take $\cF[1]$ as representative, or equivalently $\underline W_q/\cF$ modulo locally constant complexes.

We check the microsupport at $q=(p,\xi)$. Subtract from the functions $h_y$ a smooth function vanishing at $p$ with differential $\re\xi$ there. Given $\eps>0$, on a sufficiently small ball the differentials of the resulting functions over $U$ have norm at most $\eps$. Along a segment with $\dot t<-\eps|\dot x|$ the stalks of $\cF$ increase by inclusion. For segments transverse to the faces and avoiding strata of higher codimension, this follows from the derivative bound and agreement across faces. For an arbitrary segment, first increase the two endpoint levels slightly to avoid the weights and then approximate by such segments.

Let $C$ be the cone consisting of the origin and the vectors $(v,s)$ with $s<-\eps|v|$ in these coordinates. Each section on a small ball $B$ extends to $(B+C)$ intersected with the chart. This identifies the sheaf locally with the inverse image of a sheaf for the topology of open sets stable under addition of $C$.

Forgetting to abelian groups commutes with local cohomology and detects vanishing. The cone criterion~\cite[Lemma~2.6]{Sch} therefore bounds all possible covectors~$\eta+\tau\,dt$ by~$|\eta|\le\eps\tau$, $\tau\ge0$. Let~$\eps$ tend to zero and restore the subtracted function to obtain the ray of Construction~\ref{con:lift}.

It remains to check descent. At $p'$ the graded piece of weight $a$ is canonically the sum of the $W_{q'}$ with $\re H(q')=a$, by~(3). Choose any splitting of this flag. Near $p'$ the sheaf is the direct sum of the representatives constructed at the $q'$, translated by $\re H(q')$ in the $t$-coordinate. Indeed, whenever a stalk contains a summand from the group of $q'$, it contains every group of strictly greater weight at $p'$.

Changing the splitting adds only maps to groups of strictly greater weight. These maps vanish in the microlocal germ in question. At equal weights the distinct covectors separate the summands. The identifications on nested neighborhoods agree by passage to successive quotients. After removing the common shift the representatives are ordinary sheaves, so there are no negative degree maps locally and ordinary descent suffices.

The two constructions are inverse by Lemma~\ref{lem:normalization} and uniqueness of the splittings. The assertion on morphisms follows from functoriality of rotation.
\end{proof}

\begin{example}[Simple ramification]\label{ex:sign}
We compute the monodromy $-1$ in Example~\ref{ex:simple}. Let $X$ be a curve and $q$ a smooth point of $S$ of ramification index two over $p$. Take a sufficiently small disk $D$ about $p$ with $D\setminus\{p\}\subset U$. Only the component $B$ of $\pi^{-1}(D)$ containing $q$ enters the calculation. In suitable coordinates the map $B\to D$ is $u\mapsto u^2$. The degree of $S\to X$ may be arbitrary.

Suppose the microstalks on $B\setminus\{q\}$ have rank one. By Lemma~\ref{lem:normalization} they are the summands of the associated graded of a locally split filtration on a free module $W_q$ of rank two. Where the weights differ, each summand is a graded piece. Where they agree, the single graded piece is the direct sum of the two lines. Write $\iota(u)=-u$ and let $H$ be the primitive of $\lambda|_B$ with $H(q)=0$. The two weights at $x=u^2\ne0$ are $\re H(u)$ and $\re H(-u)$.

Writing $\lambda=f(u)\,dx$ on $B$, we have $f'(0)\ne0$ since $u\mapsto(u^2,f(u))$ is an immersion. Hence
\[
 d(H-H\circ\iota)=2u\big(f(u)-f(-u)\big)\,du
\]
vanishes to order two at $q$. Thus $H-H\circ\iota$ has a zero of order three. The locus where its real part vanishes consists of six arcs from $q$, interchanged in pairs by $\iota$. Their images divide $D$ into three sectors.

In each sector the unique proper nonzero step is a constant line in $W_q$. Label these lines $A,B_1,C$ in positive cyclic order. The weight order reverses at each intervening arc, so adjacent lines are complementary by local splitting. Conversely, three pairwise complementary lines give such a filtration. Near each arc use the two adjacent lines to split it. At $p$ give $W_q$ the filtration with a single jump at zero. The subsheaf with stalks $F_x^{>t}$, shifted by $[1]$, then represents the required germ by the microsupport argument in the proof of Proposition~\ref{prop:flags}.

A positive meridian about $q$ projects to two turns about $p$. Start with the sheet of larger weight in the sector of $A$. When this sheet has smaller weight its graded line is the quotient by the line of larger weight. At the next crossing the quotient is identified with the new complementary line. Thus, writing $p_{D'\mid E'}$ for projection onto $D'$ along $E'$, the six crossings give
\[
 A\xrightarrow{p_{C\mid B_1}} C\xrightarrow{p_{B_1\mid A}}B_1
    \xrightarrow{p_{A\mid C}}A.
\]
If $a\in A$ maps to $a+b\in C$ with $b\in B_1$, the next two maps send $a+b$ to $b$ and then to $-a$. This proves the assertion.

In a basis of $A\oplus B_1$ the line $C$ is the graph of an isomorphism $A\to B_1$. Thus all such triples are isomorphic and their automorphisms are the scalars, over a valuation ring as well as over a field. A line on the punctured disk with monodromy $-1$ therefore extends to a microlocal sheaf uniquely up to unique isomorphism fixing the given line.
\end{example}

\begin{lemma}\label{lem:subobjects}
Over a field~$R$ the category~$\mathcal P(S;R)$ is abelian. The subobjects of an object~$M$ are precisely the subsystems~$L'\subset L$ for which the sums of the~$L'_y$ give constant subspaces in the~$W_q$.
\end{lemma}

\begin{proof}
Kernels and cokernels on~$L$ and the~$W_q$ inherit the decompositions and compatibilities of Definition~\ref{def:splittings}. A subsystem defines a subobject exactly when its direct sums are preserved by all changes in~(2).
\end{proof}

Thus~$M$ is \emph{semisimple} if and only if every such subsystem admits a complement with the same property.

\subsection{The condition on valuations}\label{sec:normcondition}
Let $K$ be as in Theorem~\ref{thm:fiber}. Let $M\in\mathcal P(S;K)$ correspond to $L$ and the $W_q$ under Proposition~\ref{prop:flags}. We may extend scalars to a field $F$ as in~\S\ref{sec:harmonic}.

\begin{lemma}\label{lem:integral-form}
The sheaf $M$ satisfies condition~(2) of Theorem~\ref{thm:fiber} if and only if, after valued extension, the fibers of~$L$ admit additive norms~$\nu_y$ with the following properties.
\begin{enumerate}[(i)]
\item For parallel transport~$T_\gamma$ along any path in~$S^\circ$,
\begin{equation}\label{eq:norm}
 \nu_{\gamma(1)}(T_\gamma u)-\nu_{\gamma(0)}(u)
 =\re\int_\gamma\lambda\qquad (u\ne0)\,.
\end{equation}
\item For $p\in X$ and $q\in S_p$, take $H$ as in~\S\ref{sec:flags}. The blocks of every change in Definition~\ref{def:splittings}~(2) have operator norm at most one in the parallel norms~$\nu_y-\re H(y)$.
\end{enumerate}
This condition passes to subobjects and quotients.
\end{lemma}

\begin{proof}
The valuation~$v\colon F^\times\to\R$ admits a homomorphic section since it is surjective with divisible kernel. Composing such a section with~$I_Y$ of~\eqref{eq:period} gives a line local system~$P$ on~$S$ with~$v\circ\Hol_P=I_Y$.

For any such $P$, choose a norm on one fiber in each connected component and extend it by requiring~\eqref{eq:norm} along every path. The period condition gives path independence. In a parallel frame of~$P$ of additive norm zero at~$q$, the induced norms on~$L\otimes P^{-1}$ are~$\nu_y-\re H(y)$. The same frame works on every branch through~$q$.

By~(i) the unit balls of the twisted norms are parallel finite free lattices. By~(ii) their sums in~$W_q\otimes P_q^{-1}$ are independent of the decomposition, since each change and its inverse preserve them. This gives filtered microlocal data over~$\OO_F$, hence an integral form by Proposition~\ref{prop:flags}. The equivalence commutes with extension of scalars since the filtrations and successive quotients are given by direct summands.

Conversely, the lattices of an integral form give parallel norms on~$L\otimes P^{-1}$ preserved by every change. Tensoring back by~$P$ gives~(i) and~(ii). Both properties pass to subobjects and quotients by restriction and passage to the quotient norm.
\end{proof}

By Lemmas~\ref{lem:subobjects} and~\ref{lem:integral-form}, the full subcategory of $\mathcal P(S;K)$ cut out by condition~(2) of Theorem~\ref{thm:fiber} is closed under subobjects and quotients. Semisimplicity of its objects may therefore be tested in this subcategory.

For a smooth simply branched spectral curve as in Example~\ref{ex:simple}, Example~\ref{ex:sign} reduces the criterion to~\eqref{eq:norm}. For a line this means that $v\circ\Hol_L$ is the pullback of $I_Y$ to $H_1(S^\circ,\Z)$. For a singular curve the existence of an integral form locally at every singular point need not imply its existence globally.

\begin{example}
Let $S$ be the union of the graphs of zero and of a holomorphic one-form with distinct simple zeros $b,c$ on a compact Riemann surface. Label the graphs $1,2$ in this order. Work over a field $F$ as in~\S\ref{sec:metrics}. We describe $M\otimes P^{-1}$ for $P$ as in the proof of Lemma~\ref{lem:integral-form}. Take the trivial line on the ordinary part of each graph, with its standard generator. Fix $a,d\in F$. At either crossing the primitive difference has order two, so there are two arcs of~\eqref{eq:primary} for each ordered pair. In the order in which a positively oriented circle meets the two arcs for the ordered pair $(1,2)$ at $b$, take the off-diagonal entries to be $a,-a$. At $c$ take $d,-d$ for the ordered pair $(2,1)$. Set all other off-diagonal entries to zero. The product of the transition matrices around either point is the identity.

At either point separately we can obtain a lattice by rescaling one of the lines. Write $\Lambda_1,\Lambda_2\subset F$ for the lattices in these trivializations. A global lattice must satisfy $a\Lambda_1\subset\Lambda_2$ and $d\Lambda_2\subset\Lambda_1$ in the two fixed fibers. Thus it exists precisely when $|ad|\le1$. If $ad\ne0$ the object is simple, since neither line is preserved by all the changes.
\end{example}

\section{Approximation of the spectral projections}\label{sec:projections}

We begin the construction of~$\mathrm{Ab}_\theta$ in Theorem~\ref{thm:fiber}. Let~$\mathbb{V}$ be a local system over the field~$F$ of~\S\ref{sec:metrics}, with harmonic metric~$\nu$ and spectral cycle~$Y$. For~$\theta\in\Theta_Y$ and almost every ordinary point~$x$, the microstalks over~$x$ will be subspaces of~$\mathbb{V}_x$ (Proposition~\ref{prop:abelianization}). We first characterize these subspaces in terms of the metric.

\subsection{The spectral projections}\label{sec:equation}
Fix~$-\pi/2<\theta<\pi/2$ and put~$c=\cos\theta$. We use the notation of~\S\ref{sec:flags}. Thus on a sufficiently small ball~$B$ about~$p\in X$ we take the primitive~$H$ of~$\lambda$ vanishing on~$S_p$ and put
\begin{equation*}
 h_y=\re H(y),\qquad t_y=\im(e^{-i\theta}H(y)),\qquad
 \Omega_B=\{(x,u)\in(B\cap U)\times\R:u\ne t_y\text{ for }y\in S_x\}\,.
\end{equation*}
Write~$T_{\mathbb{V}}(\gamma)$ for parallel transport along~$\gamma$. On~$B$ we use the resulting identifications of the fibers (\emph{flat coordinates}). A norm constant in these coordinates is called a \emph{flat norm}. Write~$\|\cdot\|_x$ for~$\exp(-\nu_x)$ and for the induced operator norms.

\Needspace{15\baselineskip}
\begin{proposition}\label{prop:spectral-projections}
Up to equality almost everywhere there is a unique decomposition
\begin{equation*}
                 \mathbb{V}_x=\bigoplus_{y\in S_x} E_y(x)\qquad(x\in G)
\end{equation*}
on a set~$G\subset U$ of full measure with the following properties. Denote the projections by~$P_y(x)$.
\begin{enumerate}[(1)]
\item For each~$x\in G$, $y\in S_x$ and~$0\ne v\in E_y(x)$ the local parallel extension~$\widetilde v$ of~$v$ satisfies
\begin{equation*}
                d_x\big(z\mapsto\nu_z(\widetilde v(z))\big)=\re\xi_y\,.
\end{equation*}
\item For each~$p\in X$ and~$\eps>0$ there is a ball~$B$ about~$p$ as above such that for~$(x,u),(x',u')$ in the same connected component of~$\Omega_B$ with~$x,x'\in G$ we have
\begin{equation*}
 \|C(x,u)-C(x',u')\|_p\le\eps,\qquad C(x,u)=\sum_{y\in S_x,\ t_y<u}P_y(x)\,.
\end{equation*}
\end{enumerate}
For every~$x\in G$ the decomposition is orthogonal and~$\dim E_y(x)=m_y$.
\end{proposition}

We write~$P_y^\theta(x)$ for these \emph{spectral projections}. In~(2) the center~$p$ may lie on the discriminant. The connected components are taken before restricting to~$G$.

We shall approximate the~$P_y^\theta$ by projections which are parallel on the chambers of a finite stratification. For a parallel summand, imposing~(1) at every point of a chamber is equivalent to~\eqref{eq:scalarlaw} below.

\begin{definition}\label{def:splitting}
A \emph{finite splitting}~$P$ consists of a finite stratification of~$X$ as in~\S\ref{sec:flags}, adapted to~$U$, and on the inverse image of each chamber a parallel section~$y\mapsto P_y$ of~$\pi^*\operatorname{End}(\mathbb{V})$ satisfying the following conditions.
\begin{enumerate}[(1)]
\item At every point~$x$ of the chamber the~$P_y$, $y\in S_x$, are the projections of an orthogonal decomposition of~$\mathbb{V}_x$ with~$\operatorname{rank} P_y=m_y$.
\item For any path~$\gamma$ in the chamber from~$x$ to~$x'$, its lift~$\gamma_y$ starting at~$y$, and~$v\in\operatorname{im}P_y$, we have
\begin{equation}\label{eq:scalarlaw}
 \|T_{\mathbb{V}}(\gamma)v\|_{x'}=\exp\left(-\re\int_{\gamma_y}\lambda\right)\|v\|_x\,.
\end{equation}
\end{enumerate}
We identify splittings agreeing on the chambers of a common refinement. We use the same definition on an open ball in $X$.
\end{definition}

Chambers and faces lie in~$U$, since the discriminant has real codimension at least two. We subdivide as needed by a compatible triangulation so that~$\mathbb{V}$ is trivial near each closed simplex and the sheets on each open simplex in~$U$ extend continuously to its closure.

Condition~(2) of Proposition~\ref{prop:spectral-projections} allows individual projections to jump where two graphs meet. To measure the error of a splitting, partition~$S_x$ at a point~$x$ of a face~$D$ into the fibers of
\begin{equation}\label{eq:sum}
           S_x\longrightarrow T_x^*D,\qquad y\longmapsto (b_\theta\circ\xi_y)|_{T_xD}\,.
\end{equation}
Thus two sheets belong to the same part precisely when the restrictions of~$t_y,t_z$ to~$D$ have the same differential at~$x$. We subdivide the faces so that the partition is locally constant, applying Lemma~\ref{lem:pair-strata} to the equality of these differentials on~$T^\circ|_D$. Near~$p$ we may take every stratum incident to~$p$. Then~$t_y=t_z$ along the face for sheets in the same part, since both tend to zero at~$p$.

At a crossing of~$D$ denote the two limiting projections by~$P_y^-,P_y^+$ and write~$P_I^\pm=\sum_{y\in I}P_y^\pm$ for~$I\subset S_x$.

\begin{definition}\label{def:spliterror}
The \emph{error} of~$P$ and the distance between two finite splittings~$P,Q$ are
\begin{align}
 e(P)&=\sup_{D,\,x\in D,\,I}\|P_I^+-P_I^-\|_x\,,\label{eq:error}\\
 d(P,Q)&=\sup_x\max_{y\in S_x}\|P_y(x)-Q_y(x)\|_x\,.\notag
\end{align}
Here~$I$ runs over the parts of~\eqref{eq:sum} and the second supremum is taken on the common domain of the splittings. We take~$\sup\varnothing=0$ and write~$e_B,d_B$ for the suprema restricted to an open set~$B$.
\end{definition}

Let~$J$ be the matrix of the identity from the first decomposition to the second at a crossing. For any~$I\subset S_x$ we have
\begin{equation*}
 J_{zy}=P_z^+|_{\operatorname{im}P_y^-},\qquad
 (P_I^+-P_I^-)_{zy}=(\mathbf 1_I(z)-\mathbf 1_I(y))J_{zy}\,.
\end{equation*}
Taking $I$ to be a singleton and using orthogonality, we see that the size of the jump at this crossing is
\[
       \max_y\|P_y^+-P_y^-\|_x=\max_{z\ne y}\|J_{zy}\|_x,
\]
where the empty maximum is zero. The error $e(P)$ is the supremum of~$\|J_{zy}\|_x$ for~$y,z$ in different parts, in either orientation. Refinement leaves both suprema unchanged by continuity on the old faces and equality of the projections across new ones. On a common refinement the ultrametric inequality gives
\begin{equation}\label{eq:transfer}
                       e(P)\le\max\{e(Q),d(P,Q)\}\,.
\end{equation}

\begin{proposition}\label{prop:sharp}
For every~$-\pi/2<\theta<\pi/2$ there exist finite splittings of arbitrarily small error. Let~$(P^{(n)})$ be a sequence of finite splittings with~$e(P^{(n)})\to0$. At every~$x$ lying in a chamber of each stratification the limits
\begin{equation*}
                 P_y^\theta(x)=\lim_n P_y^{(n)}(x)\qquad(y\in S_x)
\end{equation*}
exist and give an orthogonal decomposition with multiplicities~$m_y$. For every finite splitting~$P$ defined at such a point,
\begin{equation}\label{eq:limiting}
                 \max_{y\in S_x}\|P_y^\theta(x)-P_y(x)\|_x\le e(P)\,.
\end{equation}
The limits agree for any two such sequences wherever both are defined.
\end{proposition}

In this section we prove the comparison underlying~\eqref{eq:limiting} and show that every positive error less than one can be decreased. In~\S\ref{sec:transport} we use relative periods (Definition~\ref{def:wall}) to show that the infimum of the errors is zero. The proofs of both propositions are completed in~\S\ref{sec:uniform}.

\subsection{Comparison of finite splittings}\label{sec:estimate}
Near~$p$ work in flat coordinates on a ball~$B$ as above. For the finitely many splittings under consideration take a common refinement, with the sheets extending to the closures of the chambers, and shrink so that every stratum is incident to~$p$. The decomposition on any chamber incident to~$p$ is orthogonal at~$p$ by continuity. For a parallel map~$A$ from the summand of~$y$ to that of~$z$,~\eqref{eq:scalarlaw} gives
\begin{equation}\label{eq:factor}
                     \|A\|_x=\exp(h_y-h_z)\|A\|_p\,.
\end{equation}
This holds also at a face with the two summands taken on opposite sides.

Let~$\kappa$ be the residue field of~$F$. A contraction, i.e., a map of norm at most one, induces a map on the reductions
\begin{equation*}
 \overline{\mathbb{V}}_p=\{v\in\mathbb{V}_p:\|v\|_p\le1\}/\{v\in\mathbb{V}_p:\|v\|_p<1\}\,.
\end{equation*}
In orthonormal bases we see that its reduction vanishes precisely when its norm is less than one.

\begin{lemma}\label{lem:localcomparison}
Let~$P,Q$ be finite splittings on~$B$. If
\begin{equation*}
           \max\{e_B(P),e_B(Q)\}<d\le1,\qquad d_B(P,Q)\le d\,,
\end{equation*}
then~$d_{B'}(P,Q)<d$ on a smaller ball~$B'$ about~$p$.
\end{lemma}

\begin{proof}
First let~$d=1$. We recover the reductions of the projections of~$P$ at~$p$ by rotating a filtration determined by~$\nu$. For~$x\in B\cap U$ this filtration is
\begin{equation}\label{eq:resflag}
 F_x^{>u}=\operatorname{im}\big(\{v:\|v\|_p\le1,\ \|v\|_x<e^{-u}\}\longrightarrow\overline{\mathbb{V}}_p\big)\,.
\end{equation}
On the closure of a chamber the reduced decomposition splits this filtration with weights~$h_y$. Indeed, by~\eqref{eq:scalarlaw} a component of norm one at~$p$ can occur only for~$h_y>u$, and every class supported on those components lifts to a vector with the indicated bounds.

A comparison block~$J_{zy}$ with nonzero reduction at~$p$ has~$t_z=t_y$ on the face since~$e_B(P)<1$, and~$h_z\ge h_y$ by~\eqref{eq:factor}. Where the~$H(y)$ are pairwise distinct this gives, for~$z\ne y$,
\begin{equation*}
 h_z^\beta>h_y^\beta\qquad(\theta-\pi/2<\beta<\theta+\pi/2)
\end{equation*}
in the notation of~\eqref{eq:rotate}. Hence the reduced decompositions give a locally split family for these weights. In fact, at any point and angle the strict inequalities for the incident faces persist nearby. Comparisons in both directions along paths crossing only open faces preserve all the resulting flags, so any one incident decomposition splits the family locally.

The same construction for~$Q$ agrees at~$\beta=0$ by~\eqref{eq:resflag}. Uniqueness on the circles in Lemma~\ref{lem:rotation} gives agreement on the whole open interval, by exhaustion by compact intervals containing zero. Where the~$t_y$ are distinct, angles close to the two endpoints give opposite orders. Intersecting corresponding steps recovers the reduced summands. Such points occur in every common chamber, so the two sets of constant projections there agree modulo maps of norm less than one at~$p$. Finiteness and continuity give the assertion.

For arbitrary~$d$ choose~$a\in F$ with~$|a|=d$. Compare~$P\oplus Q$ on the orthogonal sum~$\mathbb{V}\oplus\mathbb{V}$ with its conjugate by~$(v,w)\mapsto(v,w+v/a)$. The new projections are contractions, since their lower left blocks are~$(P_y-Q_y)/a$. Their images admit the parallel isometries
\begin{equation*}
 \operatorname{im}P_y\oplus\operatorname{im}Q_y\longrightarrow
 \operatorname{im}\begin{pmatrix}P_y&0\\(P_y-Q_y)/a&Q_y\end{pmatrix},
 \quad(v,w)\longmapsto\big(v,w+(1-Q_y)v/a\big)\,.
\end{equation*}
Indeed~$\|(1-Q_y)v/a\|_x\le\|v\|_x$, and~$Q_y$ is an orthogonal projection. Thus~\eqref{eq:scalarlaw} holds. The lower left block of the jump for each part of~\eqref{eq:sum} has norm at most~$\max\{e_B(P),e_B(Q)\}/d<1$. The case already proved applies to these two splittings. Comparing the lower left blocks gives the result.
\end{proof}

By compactness we deduce
\begin{equation}\label{eq:sharp}
                       d(P,Q)\le\max\{e(P),e(Q)\}\,.
\end{equation}
Otherwise apply Lemma~\ref{lem:localcomparison} with~$d=d(P,Q)$ and take a finite subcover.

\subsection{The first approximation}\label{sec:initial}
We first separate the sheets specializing to different points of~$S_p$. This can be done by a single parallel decomposition near~$p$. We then use the filtration~\eqref{eq:resflag} on each summand to separate the remaining sheets modulo the maximal ideal.

\begin{lemma}\label{lem:groups}
Near~$p$ there is a parallel orthogonal decomposition of~$\mathbb{V}$ indexed by~$q\in S_p$. For the restricted metric on the summand of~$q$ the polynomial of~\eqref{eq:apartment}, extended by continuity, is
\begin{equation*}
                     \prod_{y\in S_{x,q}}(T-\xi_y)^{m_y}\,.
\end{equation*}
At an ordinary point this gives a parallel orthogonal decomposition satisfying~\eqref{eq:scalarlaw} on a neighborhood.
\end{lemma}

\begin{proof}
In local coordinates choose an open cone of velocities~$w$ on which the values~$\re\xi_q(w)$ are strictly ordered. Shrinking the cone and the ball, we can assume that the same order separates the groups~$S_{x,q}$ throughout the ball. Along a polygonal path~$\gamma$ with velocities in this cone write~$v_1\le\cdots\le v_r$ for the values of~$\re\xi_y(\dot\gamma)$ counted with multiplicity. For every nonzero parallel section~$s$ of~$\bigwedge^j\mathbb{V}$ the change in additive norm satisfies
\begin{equation*}
       \int_\gamma(v_1+\cdots+v_j)\,dt\le\Delta\nu(s)
       \le\int_\gamma(v_{r-j+1}+\cdots+v_r)\,dt\,.
\end{equation*}
When the first~$j$ entries comprise whole groups, the lower bound is attained.

Indeed, in a regular chart~$\nu(s)$ is the minimum of the additive norms of its exterior coordinates. To attain the lower bound start with the exterior product of the basis vectors in the first groups. On passing to another chart, a coordinate realizing the minimum on an open subinterval of the overlap has derivative~$v_1+\cdots+v_j$. It uses precisely the first groups, so continues to have least derivative and to realize the minimum. This proves the assertions for paths covered by regular charts. Almost every small translate of the path is so covered by the codimension estimate of Lemma~\ref{lem:harmonic}. The bounds pass to the limit, as does the minimum change, which is the negative logarithm of the operator norm of exterior transport. Reversing the path gives attainment of the upper bound in complementary degree.

Fix~$x_0,x_1$ so that the broken line from~$x_0$ through any~$x$ near~$p$ to~$x_1$ has velocities in the cone. Take a parallel basis orthogonal at both endpoints, ordered by increasing~$\nu_{x_1}(e_i)-\nu_{x_0}(e_i)$. When the first~$j$ entries comprise whole groups, the sections
\begin{equation*}
               e_1\wedge\cdots\wedge e_j,\qquad e_{j+1}\wedge\cdots\wedge e_r
\end{equation*}
realize the two complementary extrema between the endpoints, by computing in this basis. They therefore attain the integral bounds on each segment. At~$x$ the product of their norms equals the norm of the full determinant. Hence the two spans are orthogonal. Indeed the addition map from their orthogonal sum is a contraction with determinant of norm one in orthonormal bases, so its inverse is a contraction.

The projections onto the initial spans commute, giving an orthogonal decomposition by groups. For a parallel vector in a group occupying positions~$j+1,\ldots,k$, wedge with the determinant of the preceding groups and subtract its change in additive norm. This bounds the change for the vector from below by~$\int v_{j+1}\,dt$. Using the succeeding groups gives the upper bound~$\int v_k\,dt$. For a group consisting of a single sheet the bounds coincide, giving~\eqref{eq:scalarlaw} by varying~$x$. This applies to every group when~$p$ is ordinary.

For arbitrary~$p$, compare the decomposition just constructed at an ordinary~$x$ near~$p$ with the decomposition obtained by centering at~$x$. Choose~$w$ in the cone separating the sheets at~$x$. For small~$\eps>0$ the polygonal path from~$x_0$ through~$x-\eps w,x+\eps w$ to~$x_1$ still has velocities in the cone. Thus on its middle segment the additive norm of the first determinant above has the least possible derivative. In a basis adapted to the individual sheets and orthonormal at~$x$, its only Pl\"ucker coordinate of maximal absolute value is the one for the first~$j$ entries. Indeed any other such coordinate would have strictly larger derivative of its additive norm, contradicting equality on the backward half of the segment. The complementary determinant gives the analogous assertion for the last~$r-j$ entries.

Thus the two decompositions by groups agree upon reduction at~$x$. The off-diagonal blocks have norm strictly less than one and retain this property nearby. Projection to each corresponding group is therefore a parallel isometry near~$x$. This proves the polynomial identity on the ordinary locus and hence by continuity.
\end{proof}

\begin{lemma}\label{lem:firstsplit}
There exists a finite splitting~$P^0$ with~$e(P^0)<1$.
\end{lemma}

\begin{proof}
Work near~$p$, writing~$\mathbb{V}$ temporarily for one summand of Lemma~\ref{lem:groups} and considering only the sheets of that group. We first find orthogonal splittings satisfying~\eqref{eq:scalarlaw} on chambers incident to~$p$, without imposing any condition across the faces. For one sheet the assertion follows from the lemma.

In the polydisks with coordinates~$u_j$ of Lemma~\ref{lem:rotation} resolve the real analytic divisor defined by the product of~$|u_1\cdots u_k|^2$ and the differences~$h_z-h_y$ for distinct sheets~\cite{BM}. In a real coordinate box of radius~$r$ centered over~$p$, each difference is a monomial of positive degree times a unit. Fix an orthant for the coordinates defining the divisor. Let~$a$ have these coordinates of absolute value~$3r/4$ in the chosen orthant and all other coordinates zero.

For~$x$ in this orthant in the box of radius~$r/4$, each~$|h_z-h_y|$ increases strictly along the segments from~$0$ to~$x$ and from~$x$ to~$a$. Indeed, parametrize each segment by~$[0,1]$. For each coordinate~$u$ defining a component of the divisor, the logarithmic derivative of~$|u|$ is~$1/t$ on the first segment and at least~$1/2$ on the second. The contribution of each unit is~$O(r)$. Thus the derivatives of the~$h_y$ have a fixed strict order. The determinant argument of Lemma~\ref{lem:groups} applies along the two segments, using the ordinary splittings away from~$0$ and continuity at~$0$. A common orthogonal basis at~$0,a$ gives the desired splitting throughout the smaller orthant. The norm identities extend to its closure. Properness and finite subanalytic subdivision now give such splittings on chambers near~$p$.

We claim that~\eqref{eq:resflag} is locally split where the~$H(y)$ are pairwise distinct. Reduce the preceding splittings at~$p$. At a fixed ordinary~$x$ group the sheets by the values~$h_y(x)$. Multiplying vectors of weight~$u$ by a fixed scalar of absolute value~$e^u$ identifies
\begin{equation*}
              \bigoplus_u\operatorname{gr}^u_{F_x}\overline{\mathbb{V}}_p
                      \simeq\overline{\mathbb{V}}_x
\end{equation*}
independently of the incident splitting. Indeed, in a comparison a block of norm one at~$p$ can only increase the weight weakly, and a strict increase makes its norm less than one at~$x$ by~\eqref{eq:factor}. The finitely many blocks of norm less than one at~$p$ still have norm less than one after shrinking the original ball. Thus reduction at~$x$ retains exactly the maps on the graded quotients.

For~$x'$ close to~$x$, use~\eqref{eq:resflag} with center~$x$ and weights~$h_{y'}-h_y$, where~$y'$ continues~$y$. In each incident chamber these filtrations on~$\overline{\mathbb{V}}_x$ are direct sums over the displayed quotients. They also have a common splitting by Lemma~\ref{lem:groups} at~$x$. Each of its summands belongs to the quotient indexed by~$h_y(x)$. Indeed the flags along two opposite general directions from~$x$ have opposite orders. Intersect the corresponding steps for~$y$. Both flags split over the quotients and only the quotient of weight~$h_y(x)$ changes when one adjoins~$y$. Lifting the resulting splittings of the graded quotients to~$\overline{\mathbb{V}}_p$ splits~\eqref{eq:resflag} throughout a neighborhood of~$x$, since distinct weights at~$x$ retain their order there.

Now subdivide along the equalities~$t_z=t_y$ by Lemma~\ref{lem:pair-strata}. Rotate~\eqref{eq:resflag} and intersect the opposite steps as in Lemmas~\ref{lem:rotation} and~\ref{lem:opposite}. On each chamber lift the resulting constant decomposition to an orthogonal one at~$p$ and extend it by parallel transport. Give the lifted summands the norms prescribed by~\eqref{eq:scalarlaw}. In either comparison with the original splitting a block of norm one at~$p$ requires~$h_z\ge h_y$, since both reductions split~\eqref{eq:resflag}. The other blocks remain of norm less than one after shrinking. Thus both comparisons are contractions by~\eqref{eq:factor}, proving agreement with the given metric.

Across a face the reduced comparisons preserve the sums for~\eqref{eq:sum} by Lemma~\ref{lem:opposite}. Take the direct sum over~$q\in S_p$. Finiteness and continuity give error uniformly less than one on a smaller ball. Take a finite cover by balls with closures inside these domains. On the intersections of their closures the local splittings have distance uniformly less than one by Lemma~\ref{lem:localcomparison} and compactness. Choosing one on each chamber of a common subordinate refinement gives the same error bound across the new faces by the ultrametric inequality.
\end{proof}

\begin{lemma}\label{lem:unitgroups}
Suppose~$e(P)<1$. In a comparison at~$p$ between the decompositions of~$P$ on any two incident chambers, a block of norm one at~$p$ joins sheets specializing to the same point of~$S_p$.
\end{lemma}

\begin{proof}
The local splitting in the proof of Lemma~\ref{lem:firstsplit} refines the fixed parallel decomposition of Lemma~\ref{lem:groups}. Its projections and those of~$P$ have the same reductions at~$p$ on each common chamber by Lemma~\ref{lem:localcomparison}.
\end{proof}

\subsection{Improvement of a splitting}\label{sec:better}
At a positive error~$\delta<1$, the change of the comparison matrices modulo maps of norm less than~$\delta$ is linear in a correction of norm~$\delta$. We solve the resulting equations over~$\kappa$ on the circles of Lemma~\ref{lem:rotation}.

\begin{lemma}\label{lem:improve}
Suppose~$0<\delta<1$ and~$e(P)\le\delta$. There is a finite splitting~$P'$ satisfying
\begin{equation*}
                        d(P,P')\le\delta,\qquad e(P')<\delta\,.
\end{equation*}
\end{lemma}

\begin{proof}
Work near~$p$. For one sheet the result is immediate. Subdivide along the loci~$\re f_H=0$ and~$b_\theta f_H=0$ in~$T^\circ$ by Lemma~\ref{lem:pair-strata}, keeping only strata incident to~$p$. On each chamber choose a flat basis adapted to~$P$ and orthonormal at~$p$. Take~$a\in F$ with~$|a|=\delta$. We change the basis by~$1+aB$, lifting the entries of a matrix~$B$ over~$\kappa$ and lifting zero to zero. Allow~$B_{zy}$ only for~$h_z>h_y$. By~\eqref{eq:factor} this gives an isometry at distance at most~$\delta$ from the identity throughout the chamber.

Modulo maps of norm less than~$\delta$ at~$p$, the corrected comparison is
\begin{equation}\label{eq:residue}
 (1+aB^+)^{-1}J(1+aB^-)\equiv J+a(\overline J B^- - B^+\overline J)\,.
\end{equation}
Here a bar denotes reduction at~$p$, and multiplication by~$a$ identifies~$\kappa$ with the quotient of the closed ball of radius~$\delta$ about zero by the open ball. We require the blocks of~\eqref{eq:residue} for~$t_z\ne t_y$ to vanish in this congruence.

\emph{Equations on a circle.} Take a circle in the coordinates~$u_j$ of Lemma~\ref{lem:rotation}, so that all sheets return to themselves. Mark each point where two~$h$-values or two~$t$-values coincide. Choose one point of each complementary arc, a basis from any chamber incident to it, and one unknown~$B$ in this basis. Between successive choices take~$J$ to be the matrix of parallel transport. Impose the equations above at the intervening marked point.

At the marked point we have
\begin{align*}
 \overline J_{zy}\ne0 &\ \Longrightarrow\ t_z=t_y,\quad h_z\ge h_y\,,\\
 t_z\ne t_y &\ \Longrightarrow\ \|J_{zy}\|_p\le\delta,
          \quad\text{with equality only if }h_z\ge h_y\,.
\end{align*}
For a single face these follow from~\eqref{eq:error} and~\eqref{eq:factor}. In general perturb the arc between the chosen points to cross only open faces, with endpoints in the chosen chambers. Every strict inequality at the marked point persists along this arc and a small perturbation of it. A product joining unequal~$t$-values therefore contains a factor of norm at most~$\delta$ at~$p$. Equality requires one factor of norm~$\delta$ and all others of norm one. For each such factor the target weight~$h$ is at least the source weight at the crossing, hence also at the marked point by persistence of strict inequalities. This gives both implications.

Consequently we need equations only for~$t_z\ne t_y$ and~$h_z\ge h_y$, since the correction terms in~\eqref{eq:residue} also weakly increase~$h$ at the marked point. For each unordered pair~$\{y,z\}$ there are~$m_ym_z$ unknowns on each arc. At each marked point the pair contributes the same number of equations, except that it contributes twice as many if~$h_z=h_y$ and none if~$t_z=t_y$. The two exceptions are disjoint and occur equally often. Indeed, if the argument of~$H(z)-H(y)$ increases by~$2\pi n$ on the circle, each occurs~$2n$ times by strict monotonicity. The system is square.

To prove injectivity of its linear part, take a homogeneous solution and act on~$\overline{\mathbb{V}}_p\oplus\overline{\mathbb{V}}_p$ on each arc by~$(v,w)\mapsto(v,w+Bv)$. This preserves the filtration with weights~$h_y$. In the transformed decompositions the lower left block of the comparison at a marked point is~$\overline J B^--B^+\overline J$. By the homogeneous equations every nonzero off-diagonal block requires~$t_z=t_y$ and~$h_z>h_y$. Thus both decompositions give locally split filtrations for the weights~$h_y^\beta$ on~$\theta-\pi/2<\beta<\theta+\pi/2$, as in Lemma~\ref{lem:localcomparison}. They agree at~$\beta=0$, hence everywhere by uniqueness in Lemma~\ref{lem:rotation}. Intersecting steps in opposite orders on each arc shows that the shear preserves every summand. Since~$B$ has zero diagonal blocks, it vanishes. The inhomogeneous system therefore has a unique solution.

\emph{Independence of choices.} Between two choices on the same arc require the corrected comparison to be block diagonal modulo maps of norm less than~$\delta$ at~$p$. This identifies their spaces of unknowns by an affine isomorphism. Indeed~$\overline J$ is invertible and block diagonal, and an off-diagonal block of norm~$\delta$ can occur only for~$h_z>h_y$, by the same perturbation argument. These identifications compose by multiplication of the corrected comparisons. They apply also along short paths on which all the inequalities remain strict.

On a nearby circle choose points near the original ones, adding a point on each remaining complementary arc. Between successive original choices an equality of two~$t$-values can occur only for a pair equal at the old marked point. Hence the product of the new corrected comparisons preserves the sums for equal~$t$-values at that point, modulo maps of norm less than~$\delta$ at~$p$. Identifying the endpoint choices as above gives a solution on the original circle. Uniqueness identifies the solutions even when a multiple coincidence separates into several distinct ones.

It follows that away from all the equalities the corrected projections are locally constant modulo maps of norm less than~$\delta$ at~$p$. In a fixed chamber basis these projections determine~$B$, since the off-diagonal part of the corrected~$y$-projection on~$\operatorname{im}P_y$ is the~$y$-column of~$aB$ modulo such maps. Thus~$B$ is constant on each connected chamber after finite subanalytic subdivision in the relatively compact charts.

The equations hold across each open face. For a face on an equality locus use a circle through the face, transverse to every such equality by strict positivity of the angular derivatives. Elsewhere use the identification along a short path. On overlaps both solutions therefore satisfy the equations on smaller common circles as in~\S\ref{sec:rotate}, perturbing arcs as above when necessary. Uniqueness gives agreement and descent under the deck transformations.

Lift these finitely many corrections. A block between distinct parts of~\eqref{eq:sum} has norm less than~$\delta$ at~$p$, since equality of the~$t$-values along a face implies equality of their tangential derivatives. Shrinking gives a uniform bound strictly less than~$\delta$ throughout the ball. On overlaps the corrected splittings have distance at most~$\delta$ by comparison with~$P$, hence locally strictly less by Lemma~\ref{lem:localcomparison}. A finite refinement as in Lemma~\ref{lem:firstsplit} gives~$P'$.
\end{proof}

\section{Relative periods and convergence}\label{sec:transport}

We prove Propositions~\ref{prop:sharp} and~\ref{prop:spectral-projections}. The difficulty is that strict improvement of a splitting need not, by itself, give splittings of arbitrarily small error. We will show that for any fixed $\eta>0$ the jumps of size $>\eta$ of \emph{all} splittings of error $\le\eta$ occur on a common finite collection of hypersurfaces. Spherical completeness will then allow us to realize the infimum of the errors if it is positive.

The hypersurfaces are defined by relative periods of $\lambda$. Even in a bounded subset of $\C$ there may be infinitely many such periods between two given points. Proposition~\ref{prop:support} bounds each integral coordinate of the period of a jump. Its proof uses the transverse segments of~\S\ref{sec:segments} to distinguish the contributions of different pairs of sheets at a crossing. We will use the same estimate in the inverse construction in~\S\ref{sec:forward}.

\subsection{Coordinates on the period group}\label{sec:relativeperiods}

Recall that $T=S\times_X S$ and that $T^\circ$ parametrizes pairs of distinct sheets over $U$. We continue to allow any $-\pi/2<\theta<\pi/2$ and write $c=\cos\theta$.

\begin{definition}\label{def:wall}
A \emph{relative period} from $y$ to $z$ is the integral $Z$ of $\lambda$ along a path in $S$ from $y$ to $z$. At $(y,z)\in T$ it defines a germ on $T$ by adjoining short paths at the two ends. For $(y,z)\in T^\circ$ we view $Z$ via $\varpi$ as a holomorphic germ at $x=\pi(y)$. A \emph{wall} for such a pair is the germ at $x$ of the locus
\begin{equation}\label{eq:ambient}
                      Z=ae^{i\theta},\qquad a>0\,.
\end{equation}
We retain the ordered pair and the germ $Z$ as part of the data and call $a$ the \emph{parameter} of the wall at the given point.
\end{definition}

Since $dZ=\xi_z-\xi_y\ne0$ on $T^\circ$, each wall is a smooth real hypersurface, cooriented by $d(b_\theta Z)$. Several walls may have the same underlying hypersurface. On a chart we also call the locus~\eqref{eq:ambient} in $T^\circ$ for a fixed determination of $Z$ a wall.

Put
\begin{equation*}
        \Lambda=\left\{\int_\gamma\lambda:\gamma\in H_1(S,\Z)\right\}\subset\C\,.
\end{equation*}
As $S$ is compact and triangulable, $\Lambda$ is free abelian of finite rank. Choose a basis and let $\phi_j\colon\Lambda\to\Z$ be its coordinate homomorphisms. To compare periods with varying endpoints we extend these coordinates to integrals along paths. Fix a Hermitian metric on $X$.

\begin{lemma}\label{lem:periodforms}
For each $j$ there is a closed real one-form $\alpha_j$ on $S$, locally the differential of a smooth function pulled back from $X$, such that for every closed path $\gamma$ in $S$,
\begin{equation*}
                 \int_\gamma\alpha_j=\phi_j\left(\int_\gamma\lambda\right).
\end{equation*}
For any form $\alpha$ locally of this kind, denote by $\alpha_y$ the differential at $x=\pi(y)$ of the local function on $X$. There exists $C_\alpha\ge1$ such that
\begin{equation}\label{eq:formbound}
      \|\alpha_z-\alpha_y\|\le C_\alpha\|\xi_z-\xi_y\|
                         \qquad ((y,z)\in T)\,.
\end{equation}
\end{lemma}

\begin{proof}
On the universal cover of each component of $S$ we seek a function $g_j$ with
\begin{equation*}
    g_j(\gamma u)=g_j(u)+\phi_j\left(\int_\gamma\lambda\right)
\end{equation*}
for each deck transformation $\gamma$. This amounts to a section of the affine line bundle obtained by letting $\gamma$ act on the second factor by the indicated translation. Over the inverse image of a sufficiently small ball in $X$ the bundle has a flat section, since $\lambda$ has a primitive there by Lemma~\ref{lem:primitives}. Average these sections with a smooth partition of unity on $X$. In flat coordinates the resulting section is locally pulled back from $X$. Its differential has the required periods. As for $\lambda$, integrals are sums of increments of local potentials.

The differential $\alpha_y$ is well defined since every neighborhood of $y$ maps onto a neighborhood of $x$. Near the diagonal of $T$ the two differentials agree. On the compact complement of such a neighborhood $\|\xi_z-\xi_y\|$ is bounded below by a positive constant.
\end{proof}

We may include in the list finitely many exact forms $dg$ with $g$ locally pulled back from a smooth function on $X$. Write $C_j=C_{\alpha_j}$. For a relative period $Z=\int_\eta\lambda$ put $I_j(Z)=\int_\eta\alpha_j$, with the endpoints understood. By Lemma~\ref{lem:periodforms} the value depends only on $Z$ and the endpoints.

Given a finite splitting $P$ and an off-diagonal block $J_{zy}$ of norm greater than $e(P)$, Proposition~\ref{prop:support} gives a relative period $Z$ from $y$ to $z$ satisfying
\begin{equation}\label{eq:tests}
       Z=ae^{i\theta},\qquad a>0,\qquad
                  |I_j(Z)|<16 C_j a\quad\text{for every }j\,.
\end{equation}
Concatenating paths preserves~\eqref{eq:tests}, since the parameters and the integrals add. The bounds give the following finiteness assertion.

\begin{lemma}\label{lem:translates}
Fix $p\in X$. Near $S_p$ take primitives $H,A_j$ of $\lambda,\alpha_j$, respectively, vanishing on $S_p$. For $y\in S_{x,q}$ and $z\in S_{x,q'}$ every relative period $Z$ from $y$ to $z$ is of the form
\begin{equation}\label{eq:periodcoordinates}
        Z=d+f_H(y,z),\qquad I_j(Z)=I_j(d)+A_j(z)-A_j(y)
\end{equation}
for a relative period $d$ from $q$ to $q'$. For each $A>0$ only finitely many $d$ occur near $p$ in~\eqref{eq:tests} with $a\le A$.
\end{lemma}

\begin{proof}
Adjoin paths from $q$ to $y$ and from $z$ to $q'$ in the neighborhoods where the primitives are defined. This gives~\eqref{eq:periodcoordinates}. The $I_j(d)$ are bounded since the $A_j$ are locally bounded. For fixed $q,q'$ the difference of two such $d$ lies in $\Lambda$, and each of its integral coordinates is bounded.
\end{proof}

\subsection{Transverse segments}\label{sec:segments}

At a point $p$ we must distinguish maps between the two groups of summands indexed by $S_{x,q}$ and $S_{x,q'}$, where $q\ne q'$ in $S_p$. These maps will occur where $t_y=t_z$ for a pair of sheets in the two groups. We choose a direction in which each such equality occurs just once.

\begin{lemma}\label{lem:flowbox}
There are holomorphic coordinates $(s_1+it_1,x')$ centered at $p$ and arbitrarily small boxes
\begin{equation*}
          |s_1|,|t_1|\le\delta,\qquad x'\in B
\end{equation*}
with $B$ a ball about $0$, having the following properties for $y\in S_{x,q}$ and $z\in S_{x,q'}$.
\begin{enumerate}[(1)]
\item Along each segment with $s_1,x'$ fixed, $t_z-t_y$ increases strictly from a negative to a positive value as $t_1$ runs from $-\delta$ to $\delta$. This holds for continuous choices of the sheets and also for fixed indices in the two lists of values ordered with multiplicities.
\item Near the side $s_1=-\delta$ we have
\begin{equation}\label{eq:side}
  \re(e^{-i\theta}f_H)<-\delta/2,\qquad
                      |A_j(z)-A_j(y)|<5C_j\delta\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Take the first coordinate vector at $p$ to have minimum norm subject to $e^{-i\theta}(\xi_{q'}-\xi_q)(v)=1$. For its extension $v$ as a coordinate vector field we may arrange that
\begin{equation*}
  |e^{-i\theta}(\xi_z-\xi_y)(v)-1|<1/8,\qquad
                  \|\xi_z-\xi_y\|\|v\|<2\,.
\end{equation*}
Thus in the first complex coordinate the derivative of $e^{-i\theta}f_H$ differs from $1$ by less than $1/8$, and the real differential of $A_j(z)-A_j(y)$ has norm at most $2C_j$ by~\eqref{eq:formbound}. Choose $\delta$ small and then shrink $B$ so that at $s_1=t_1=0$ the absolute values of all these differences of primitives are $<\delta/8$. Integration along radial segments gives~\eqref{eq:side} and the signs at $t_1=\pm\delta$.

Indeed, on a general parallel complex line one can integrate off the finitely many points of the discriminant and pass across them by continuity. On a vertical segment the derivative of $t_z-t_y$ is at least $7/8$. The same bound for difference quotients holds after ordering, by subdivision at the changes of order. The bounds extend to all segments by continuity of the multisets of values. A continuous choice on such a segment is a choice among the ordered values, which change order only finitely often by subanalyticity.
\end{proof}

In particular if $Z$ satisfies~\eqref{eq:tests} near the left side and $t_y=t_z$, then $d=Z-f_H$ also satisfies~\eqref{eq:tests}. Indeed $d\in\ell_\theta$, $|d|>a+\delta/2$, and $|I_j(d)-I_j(Z)|<5C_j\delta$.

\begin{lemma}\label{lem:ties}
On a segment as in Lemma~\ref{lem:flowbox} let $W,W'$ be vector spaces over a field with piecewise constant decompositions indexed by the two ordered lists of values in~(1) of that lemma. We allow zero summands and repeated values. Suppose there are only finitely many changes and at each change the sum of the summands with any given limiting value $t_y=u$ is the same on both sides, and likewise for $W'$. Write $W_u(w),W'_u(w)$ for the sums at $w$ with value $u$, using either limit at a change. Then
\begin{equation}\label{eq:ties}
       \Hom(W,W')=\bigoplus_w M_w,\qquad
       M_w=\bigoplus_u\Hom(W_u(w),W'_u(w))\,,
\end{equation}
where maps are extended by zero on the other summands. Only finitely many $M_w$ are nonzero. If the decompositions are orthogonal for fixed norms, the projections onto the $M_w$ are contractions.
\end{lemma}

\begin{proof}
Decompose $\Hom(W,W')$ according to the sign of the target value minus the source value on each block. Each pair of indices in the two ordered lists gives equality at exactly one point. Between these points the positive and negative summands are constant, since a change preserves the sums for equal values. At $w$ the positive summand gains $M_w$ and the negative summand loses it. The positive summand starts at zero and ends at $\Hom(W,W')$, giving~\eqref{eq:ties}. The projection onto $M_w$ at $w$ retains exactly the blocks for which the two values agree. It is therefore a contraction in the orthogonal case.
\end{proof}

A piecewise real analytic path is in \emph{general position} for a stratification if its endpoints and break points lie in chambers, it crosses faces transversely and it misses all strata of higher codimension.

\begin{lemma}\label{lem:vanishing}
On the chambers of a finite stratification of the box suppose $W,W'$ have decompositions as in Lemma~\ref{lem:ties} along segments in general position. At a crossing $w$ form $M_w$ by~\eqref{eq:ties} using the sums on the two sides of the face. Assign to each oriented crossing at $w$ a locally constant map in $M_w$. Suppose the sum of these maps along a path in general position depends only on its endpoints. If all maps vanish near $s_1=-\delta$, they vanish throughout the interior of the box.
\end{lemma}

\begin{proof}
Choose the endpoints of the vertical segments just inside the box, in the two strips where all differences $t_z-t_y$ have strict sign. Compare a segment in general position with one near $s_1=-\delta$, joining corresponding ends by paths in general position in these strips. The joining paths contribute zero. The sum on the first segment is therefore zero, so each term is zero by~\eqref{eq:ties}. After subdivision every open face carrying a nonzero map lies locally in some $t_y=t_z$ between the groups. It is transverse to the segments, so its projection along them contains an open set. Almost every segment over this set is in general position, a contradiction.
\end{proof}

\subsection{The support of a jump}\label{sec:support}

\begin{proposition}\label{prop:support}
Let $P$ be a finite splitting. At an oriented crossing of a face at $x$, suppose that $y\ne z$ and $\|J_{zy}\|_x>e(P)$. There is a relative period $Z$ from $y$ to $z$ satisfying~\eqref{eq:tests} and
\begin{equation}\label{eq:finitebound}
                          \|J_{zy}\|_x\le e^{-ca}\,.
\end{equation}
The germ of the face at $x$ is the wall of $Z$.
\end{proposition}

\begin{proof}
For distinct $q,q'\in S_p$ let $m(q,q')$ be the maximum of $e^{-ca}$ over periods from $q$ to $q'$ satisfying~\eqref{eq:tests}, or zero if there are none. The maximum exists by Lemma~\ref{lem:translates}. Put $m(q,q)=1$. Concatenating paths gives
\begin{equation}\label{eq:concatenate}
                     m(q,q'')\ge m(q,q')m(q',q'')\,.
\end{equation}

Consider the blocks of the transition matrix $J$ of $P$ in both directions across each face, including their limits on its closure. More precisely, subdivide so that the adjacent decompositions are parallel in a single chart and the two sheets extend to the closure. For such a block write $n(p)$ for its norm at a point $p$ of the closure and $q,q'$ for the two limiting sheets there. If $n(p)>e(P)$, the tangential differentials in~\eqref{eq:sum} agree on the face near $p$. Since $H$ vanishes on $S_p$, we have, on each incident piece,
\begin{equation}\label{eq:incident}
         t_y=t_z,\qquad n(x)=n(p)\exp(-\re f_H(y,z))
\end{equation}
by~\eqref{eq:factor}. We will prove $n(p)\le m(q,q')$ whenever $n(p)>e(P)$.

\emph{A maximal counterexample.} Suppose some blocks satisfy
\begin{equation*}
                      n(p)>\max\{e(P),m(q,q')\}
\end{equation*}
and let $\sigma$ be the supremum of their norms. We claim it is attained. Otherwise take a sequence of such norms increasing strictly to $\sigma$. Passing to a subsequence, we may take one block on the closure of a single face and points $p_i$ tending to $p$. Its norm at $p$ is $\sigma$. Write $y_i,z_i$ for the sheets at $p_i$ and $q,q'$ for their limits. By~\eqref{eq:incident},
\begin{equation*}
    b_\theta f_H(y_i,z_i)=0,\qquad
    \re f_H(y_i,z_i)=\log(\sigma/n(p_i))>0\,.
\end{equation*}
If $q\ne q'$, then $m(q,q')\ge\sigma$ since the supremum is not attained. A maximizing period $d$ continues to $d+f_H(y_i,z_i)$, which still satisfies~\eqref{eq:tests} for large $i$ by strictness. If $q=q'$, take $d=0$ instead. All the $I_j$ vanish on the path through $q$ since the two endpoints lie over the same point and the potentials near $q$ come from $X$. In either case~\eqref{eq:incident} gives $n(p_i)\le m(y_i,z_i)$, a contradiction.

\emph{Reduction at a maximum.} Fix a maximizing block at $p$. Since all comparisons are contractions, $q\ne q'$, and Lemma~\ref{lem:unitgroups} gives $\sigma<1$. Shrink about $p$ so that all strata are incident to $p$. In the reduction at $p$ the sums of the summands specializing to each point of $S_p$ are independent of the chamber, again by Lemma~\ref{lem:unitgroups}. Denote the two sums for $q,q'$ by $W,W'$. Changes of the reduced decompositions within either sum preserve the sums for equal $t$-values by~\eqref{eq:incident}.

Expand a product of comparison matrices along a path in general position, taking norms at $p$. In the block from the group of $q$ to that of $q'$, a term with every factor of norm $>\sigma$ has norm at most $m(q,q')<\sigma$, by maximality and~\eqref{eq:concatenate}. Thus modulo maps of norm $<\sigma$ the only terms left have one factor of norm $\sigma$ and all others of norm one. The latter preserve the groups on reduction, so the exceptional factor goes from the group of $q$ to that of $q'$.

Divide this block of the product by a fixed scalar of absolute value $\sigma$ and reduce. In the identifications with $W,W'$ just made, the result is the sum of the individual crossing blocks divided by the same scalar and reduced. It depends only on the endpoints since the comparison matrices express the identity in successive decompositions. At a crossing $w$ the contribution belongs to $M_w$ by~\eqref{eq:incident}. In flat coordinates these maps are constant along each face.

Apply Lemma~\ref{lem:flowbox} at $(q,q')$. Near $s_1=-\delta$ a contributing block would have $n(x)>\sigma$ by~\eqref{eq:side} and~\eqref{eq:incident}. By maximality it has a period $Z$ satisfying~\eqref{eq:tests} and~\eqref{eq:finitebound} there. As observed after Lemma~\ref{lem:flowbox}, $d=Z-f_H$ satisfies~\eqref{eq:tests} at $p$. But then
\begin{equation*}
                 \sigma=n(x)e^{\re f_H}\le e^{-\re d}\le m(q,q')\,.
\end{equation*}
Hence all contributions vanish near that side, and Lemma~\ref{lem:vanishing} forces them to vanish throughout the box. This contradicts the choice of the block, whose reduction after division is nonzero.

Taking $p=x$ proves the bound. The tangential equality implies $b_\theta Z=0$ along the face near $x$. Since $dZ\ne0$, the two hypersurface germs agree.
\end{proof}

\subsection{Existence and uniqueness of the projections}\label{sec:uniform}

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
Suppose $\eta=\inf_P e(P)>0$. By Lemmas~\ref{lem:firstsplit} and~\ref{lem:improve} we may choose finite splittings $P_n$ with $d_n=e(P_n)$ decreasing to $\eta$ and $d_1<1$. We will construct a finite splitting $Q$ with $d(Q,P_n)\le d_n$ for all $n$.

Every off-diagonal block of a transition matrix of $P_n$ of norm $>d_n$ occurs on a wall with $a\le-c^{-1}\log\eta$ by Proposition~\ref{prop:support}. By Lemma~\ref{lem:translates} the list of possible translates of $f_H$ is locally finite for this bound, independently of $n$. Apply Lemma~\ref{lem:pair-strata} to the inverse images of the corresponding closed ray segments and their endpoints. Take a common finite subdivision of $X$ adapted to these loci and to $P_1$, with each closed chamber in a chart with primitives and flat coordinates and with the sheets extending to its boundary.

On one such chamber write $R=P_1$ and, wherever $P_n$ is defined, put
\begin{equation*}
                       G_n=\sum_y P_{n,y}R_y\,.
\end{equation*}
Since $G_1=1$,~\eqref{eq:sharp} gives
\begin{equation*}
           \|G_n-1\|_x\le d_1,\qquad
           \|G_n-G_m\|_x\le\max\{d_n,d_m\}\,.
\end{equation*}
Thus $G_n$ is an isometry and $P_{n,y}=G_nR_yG_n^{-1}$. Inside the chamber all off-diagonal blocks at a crossing for $P_n$ have norm at most $d_n$. The block formula of~\S\ref{sec:equation} applied to singletons shows that every jump of $G_n$ has norm at most $d_n$.

By~\eqref{eq:scalarlaw} and $|F^\times|=\R_{>0}$ we can choose a parallel orthogonal basis for $R$ with basis norms $e^{-h_y}$ on its $y$-summand. Thus the operator norm of a matrix is the maximum of $w|g|$ over its entries $g$, where $w=\exp(h_y-h_z)$ for an entry from $y$ to $z$. Fix one entry. Since $w$ is continuous and subanalytic on the compact closure of the chamber, there is a subanalytic triangulation of the closure compatible with the chamber on which $w$ is affine on each simplex~\cite[Lemma~4]{Shiota}.

Write $g_n$ for the chosen entry of $G_n$. On each open simplex of full dimension take the balls
\begin{equation}\label{eq:balls}
                 \overline B\big(g_n(x),d_n/w(x)\big)\subset F
\end{equation}
for all $n$ and all $x$ in the simplex lying in chambers of every $P_n$. They are nested. Indeed, for $n\le m$ compare $g_n(x)$ with $g_m(x)$, then join $x$ to $x'$ in the simplex where $w>t$, for $0<t<\min\{w(x),w(x')\}$. This open set is connected by the choice of triangulation. A path there in general position for $P_m$ gives $|g_m(x)-g_m(x')|\le d_m/t$ by the jump bound. Letting $t$ tend to the minimum gives
\begin{equation*}
       |g_n(x)-g_m(x')|\le\max\{d_n/w(x),d_m/w(x')\}\,.
\end{equation*}
Thus any two balls in~\eqref{eq:balls} meet and one contains the other.

By spherical completeness choose the entry of $G$ in their intersection. Do this separately for each matrix entry and take a common refinement of the finitely many triangulations. The resulting piecewise parallel $G$ satisfies $\|G-G_n\|_x\le d_n$ on the common domain and hence, by continuity, wherever both are defined. In particular $\|G-1\|_x\le d_1<1$. Conjugating $R_y$ by the isometry $G$ gives a finite splitting $Q$ satisfying $d(Q,P_n)\le d_n$. By~\eqref{eq:transfer}, $e(Q)\le\eta$, contrary to Lemma~\ref{lem:improve}.

For any sequence with errors tending to zero,~\eqref{eq:sharp} now gives a Cauchy sequence of projections at each point of the common domain. The limits are complementary orthogonal projections and satisfy~\eqref{eq:limiting} by the same estimate. Their ranks are unchanged since projections at distance $<1$ restrict to injections of each image into the other.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:spectral-projections}]
Take the limits in Proposition~\ref{prop:sharp} on the common domain $G$ of a sequence of splittings of error tending to zero. This set has full measure. If $Q$ is a member of the sequence with $e(Q)<1$ and $0\ne v\in\operatorname{im}P_y^\theta(x)$, then
\begin{equation*}
                         \|v-Q_yv\|_x<\|v\|_x\,.
\end{equation*}
The strict inequality persists for the parallel extensions near $x$, so $v$ and $Q_yv$ have the same norm there. Thus~\eqref{eq:scalarlaw} implies~(1).

For~(2) choose $Q$ with $2e(Q)<\eps$. Shrink the ball about $p$ so that all strata are incident to $p$ and operator norms differ from the norm at $p$ by a factor of at most two. Join the given points in $\Omega_B$ by a path whose projection is in general position for $Q$. If a local subdivision puts an endpoint on a new face, first move it slightly inside the original chamber, where the sum for $Q$ is parallel. At each crossing the sheets below the moving level $u$ form a union of parts of~\eqref{eq:sum}, by the normalization at $p$. The sum of their projections for $Q$ therefore changes by at most $2e(Q)$ in the norm at $p$. The ultrametric inequality gives this bound for the entire path, and~\eqref{eq:limiting} gives the same bound for $P^\theta$.

Conversely let $P_y$ be the projections of a decomposition satisfying~(1) and~(2) on a set $G$ of full measure. At $x\in G$ write $0\ne v\in E_y(x)$ as $\sum_z v_z$ in the parallel orthogonal decomposition of Lemma~\ref{lem:groups} about $x$. The additive norm of its parallel extension is the minimum of the additive norms of the nonzero components. Since this minimum is differentiable at $x$, every component attaining it has differential $\re\xi_y$ there. By~\eqref{eq:scalarlaw} only $v_y$ does. Projection onto this component is injective on $E_y(x)$, so summing dimensions gives $\dim E_y(x)=m_y$. In a sum of vectors from the $E_y(x)$ a vector of maximal norm strictly dominates all the others in its own component. This proves orthogonality.

We construct a finite splitting approximating $P_y$. For $0<\eps<1/2$ take a finite cover by smaller balls with closures in balls as in~(2), with operator norms again comparable within a factor of two. Take a triangulation subordinate to the cover and adapted in each smaller ball to all the equalities $t_y=t_z$ for distinct sheets, using Lemma~\ref{lem:pair-strata} also on the faces. The $t_y$ in each chamber are strictly ordered, as $d(t_y-t_z)\ne0$ on $T^\circ$. A level halfway between consecutive values defines a section in a single component of $\Omega_B$. Thus~(2) bounds the variation on $G$ in the chamber of each initial sum of projections by $\eps$ in the norm at the center. Taking differences gives the same bound for each $P_y$.

Extend the projections from one point of $G$ in each chamber by parallel transport to obtain $Q_y$. Then $\|P_y(x)-Q_y(x)\|_x\le2\eps$ there on $G$. By continuity the $Q_y$ are contractions throughout the chamber. For a nonzero parallel section $v$ of $\operatorname{im}Q_y$, the parallel extensions of $v(x)$ and $P_y(x)v(x)$ have the same norm near each such $x$, as above. Thus by~(1) the locally Lipschitz function $\nu_x(v(x))-h_y$ has differential zero almost everywhere and is constant. This proves~\eqref{eq:scalarlaw} for $Q$.

At a point $x_0$ of a face use one covering chart and choose levels separating the distinct $t$-values at $x_0$. For each group with a common value,~(2) bounds the variation of the sum of the $P_y$ at nearby points of $G$ on both sides by $2\eps$ in the norm at $x_0$. By continuity of the metric the limsup of $\|P_y(x)-Q_y(x)\|_{x_0}$ as $x\to x_0$ on either side is at most $2\eps$. Thus the corresponding sum of the $Q_y$ has jump of norm at most $2\eps$. Each part of~\eqref{eq:sum} is a union of these groups since equality along the face implies equality of tangential derivatives. Hence $e(Q)\le2\eps$. By~\eqref{eq:limiting}, $\|P_y(x)-P_y^\theta(x)\|_x\le2\eps$ almost everywhere. Taking a sequence $\eps\to0$ proves uniqueness.
\end{proof}

\subsection{Changes of sheet}\label{sec:finite}

Henceforth let $\theta\in\Theta_Y$. By~\eqref{eq:noalignment} two relative periods with the same endpoints and the same imaginary part after multiplication by $e^{-i\theta}$ coincide. In particular at most one relative period between given endpoints belongs to $\ell_\theta$.

\begin{definition}\label{def:general}
Fix a sequence of finite stratifications of $X$ adapted to $U$, each refining the preceding ones. An ordinary point is \emph{general} if it belongs to a chamber of each stratification and $b_\theta Z\ne0$ for every relative period between distinct points of its fiber. A \emph{general crossing} is a transverse crossing of a face of one of the stratifications at a point lying on no stratum of codimension at least two in any of them.
\end{definition}

The general points have full measure. Indeed the additional excluded loci in $U$ form locally a countable union of real hypersurfaces, since $\Lambda$ is countable. For the spectral projections take successive common refinements of the stratifications of a sequence $P_n$ with $e(P_n)\to0$. We may include any countable family of further subdivisions.

\begin{lemma}\label{lem:detection}
In flat coordinates the $P_y^\theta$ are continuous on the set of general points and have one-sided limits $P_y^{\theta,\pm}$ through general points at every general crossing. At such a crossing
\begin{equation*}
   \max_y\|P_y^{\theta,+}-P_y^{\theta,-}\|_x
          =\max_{y\ne z}\|P_z^{\theta,+}P_y^{\theta,-}\|_x\,,
\end{equation*}
where the empty maximum is zero. For any finite splitting $P$ included in the refinements, the off-diagonal blocks of norm $>e(P)$ for $P$ and $P^\theta$ have the same indices and norms.
\end{lemma}

\begin{proof}
At a general point each $P_n$ is locally constant. At a general crossing the germ of the face is unchanged in all subsequent refinements, so each $P_n$ is locally constant on either side. The convergence is locally uniform on the common domain by~\eqref{eq:limiting}, which proves the first assertion. The equality follows from the block formula in~\S\ref{sec:equation} with singleton subsets. Replacing the two factors of $P_z^{\theta,+}P_y^{\theta,-}$ by the corresponding contractions for $P$ changes the product by at most $e(P)$ by~\eqref{eq:limiting}.
\end{proof}

We call a nonzero block $P_z^{\theta,+}|_{\operatorname{im}P_y^{\theta,-}}$ with $y\ne z$ at a general crossing a \emph{change of sheet} from $y$ to $z$.

\begin{lemma}\label{lem:finite}
Each change of sheet from $y$ to $z$ occurs on the wall of a unique relative period $Z=ae^{i\theta}$ satisfying~\eqref{eq:tests}, and
\begin{equation}\label{eq:ambientbound}
                    \|P_z^{\theta,+}P_y^{\theta,-}\|_x\le e^{-ca}\,.
\end{equation}
For each $A>0$ the changes with $a\le A$ are supported locally on finitely many walls depending only on $S,\theta,A$. Near each $p$, for some $\eps>0$, every change with $a<\eps$ has $y,z\in S_{x,q}$ for some $q\in S_p$ and $Z=f_H(y,z)$.
\end{lemma}

\begin{proof}
Choose $P_n$ of error smaller than the norm of the block and apply Lemma~\ref{lem:detection} and Proposition~\ref{prop:support}. Uniqueness implies that the same $Z$ satisfies~\eqref{eq:tests} however we enlarge the finite list of forms. Lemma~\ref{lem:translates} proves finiteness.

Take a function $g$ constant with distinct values near the different points of $S_p$, multiplying these constants by a bump function on the base supported in the chosen ball and equal to one near $p$. Include $dg$ in the list. For sufficiently small $a$,~\eqref{eq:tests} forces the two sheets to specialize to the same point $q$. Then $A_j(z)=A_j(y)$ near $q$, so $I_j(Z)$ for the original forms are the integral coordinates of $Z-f_H$ in $\Lambda$. They vanish for sufficiently small $a$, as desired.
\end{proof}

\section{The spectral correspondence}\label{sec:correspondence}

Fix~$\theta\in\Theta_Y$. We prove Theorem~\ref{thm:fiber} by recovering the data of Definition~\ref{def:splittings} from parallel transport on~$X$. The spectral projections allow us to write this transport as a sum over lifts of a path which may change sheets. The lifts which stay on one sheet give the local system of microstalks. Near a branch point we must also keep the changes of sheet whose relative periods vanish at that point.

Conversely, we will show in~\S\ref{sec:forward} that these local data determine all the changes of sheet. We first work over~$F$ as in~\S\ref{sec:metrics}, without assuming semisimplicity. We descend to~$K$ in~\S\ref{sec:complements}.

\subsection{Expansion of parallel transport}\label{sec:pathexpansion}

Let~$\mathbb{V}$ be an~$F$-local system with harmonic metric and spectral cycle~$Y$. For~$x$ general put
\begin{equation*}
 E_y(x)=\operatorname{im}P_y^\theta(x),\qquad \mathbb{V}_x=\bigoplus_{y\in S_x}E_y(x)\,.
\end{equation*}
At a general crossing let~$E_y^\pm=\operatorname{im}P_y^{\theta,\pm}$ and write the identity in these decompositions as the matrix
\begin{equation*}
                J_{zy}=P_z^{\theta,+}|_{E_y^-}\colon E_y^-\longrightarrow E_z^+\,.
\end{equation*}
For~$z\ne y$ and~$J_{zy}\ne0$ let~$Z_{zy}=ae^{i\theta}$ be the relative period of Lemma~\ref{lem:finite}. We have~$\|J_{zy}\|\le e^{-ca}<1$, where~$c=\cos\theta$. Thus~$J_{yy}$ is an isometry by orthogonality.

For each positive integer~$N$ take a subdivision adapted to the walls in Lemma~\ref{lem:finite} with~$a\le N$. Include these subdivisions in the refinements of Definition~\ref{def:general}. For this or any such countable family, we call a piecewise real analytic path \emph{general} if it is in general position for every subdivision, its endpoints are general and it passes through general points for almost all values of the parameter. Every path with general endpoints is homotopic relative to its endpoints to one of this form. Indeed, approximate it in coordinate charts by a polygonal path. Almost every small perturbation of the interior vertices suffices by transversality and Fubini's theorem.

Using the metric fixed in~\S\ref{sec:relativeperiods}, choose a bound~$C$ on the norms of the spectral covectors. Let~$\gamma\colon[0,1]\to U$ be a general path from~$x$ to~$x'$ of length~$l$. For a lift~$\eta$ of~$\gamma$ to~$S^\circ$ from~$y$ to~$z$, subdivide at times~$0=s_0<\cdots<s_m=1$ with~$\gamma(s_i)$ general. Write~$P_i=P^\theta_{\eta(s_i)}(\gamma(s_i))$ and let~$T_i$ be transport in~$\mathbb{V}$ from~$s_{i-1}$ to~$s_i$. Consider the product
\begin{equation}\label{eq:projectedtransport}
                P_mT_mP_{m-1}\cdots P_1T_1P_0\colon\mathbb{V}_x\longrightarrow\mathbb{V}_{x'}\,.
\end{equation}

By a \emph{lift of $\gamma$ with changes of sheet} we mean a subdivision at finitely many general crossings, possibly none, together with a lift to $S^\circ$ on each closed subinterval. At each interior subdivision point the incoming and outgoing lifts must have distinct endpoints $y,z$ with $J_{zy}\ne0$.

\begin{lemma}\label{lem:expansion}
As the mesh tends to zero, the products~\eqref{eq:projectedtransport} converge. Their restrictions to~$E_y(x)$ give maps
\begin{equation*}
                     D(\eta)\colon E_y(x)\longrightarrow E_z(x')
\end{equation*}
compatible with concatenation and satisfying~\eqref{eq:scalarlaw}. They have one-sided limits at crossings, with map~$J_{yy}$ across a crossing on sheet~$y$.

For~$A>0$ take the crossings of the subdivision for any integer~$N>A$. Between crossings use the direct sum of the transports~$D$, with their one-sided limits. At the crossings insert the matrices~$J$ with all off-diagonal blocks of parameter~$a>A$ set to zero. The resulting finite product~$T_A(\gamma)$ satisfies
\begin{equation}\label{eq:expandbound}
               \|T_A(\gamma)-T_{\mathbb{V}}(\gamma)\|\le e^{Cl-cA}\,.
\end{equation}
In particular, we have an unconditionally convergent expansion
\begin{equation*}
             T_{\mathbb V}(\gamma)=\sum_{\widetilde\gamma} B_{\widetilde\gamma}\,.
\end{equation*}
Here~$\widetilde\gamma$ ranges over the lifts with changes of sheet just defined. The term~$B_{\widetilde\gamma}$ is the composite of the blocks $J_{zy}$ at the changes and the maps~$D$ along the intervening lifts, extended by zero on the other initial summands.
\end{lemma}

\begin{proof}
On a subinterval of length~$l'$ ordinary transport has norm at most~$e^{Cl'}$, by orthogonality and~\eqref{eq:scalarlaw} applied chamber by chamber to any one of our finite splittings. Replace the projections in~\eqref{eq:projectedtransport} by those of a finite splitting~$P$ in the sequence of~\S\ref{sec:finite}. By~\eqref{eq:limiting} and the ultrametric inequality, telescoping changes the product by at most~$e^{Cl}e(P)$.

For a fixed~$P$ the new product is constant once each subinterval contains at most one crossing for~$P$. Indeed, it then uses ordinary transport in each chamber and the diagonal block of the identity at each crossing. Taking~$e(P)\to0$ proves convergence, uniformly for subintervals. It also proves the assertions about one-sided limits, since for fixed~$P$ the chamber projections are parallel and their limits approximate~$P_y^{\theta,\pm}$ by~\eqref{eq:limiting}. Concatenation follows by including the joining point in the subdivision.

If~$e(P)<1$, each off-diagonal block for~$P$ has norm~$<1$ at our crossings. Extended by zero it is a product of two projections, hence differs from the limiting block by at most~$e(P)$. The diagonal blocks are therefore isometries. Applying~\eqref{eq:scalarlaw} to the projection of an initial vector onto the corresponding summand of~$P$ and passing to the limit gives the assertion for~$D$.

By Lemma~\ref{lem:finite}, only finitely many crossings enter~$T_A$. Subdivide also at these crossings and express ordinary transport in the decompositions of~$P$. Keep the diagonal blocks and the off-diagonal positions occurring in~$T_A$. Every discarded block has norm at most~$\max\{e(P),e^{-cA}\}$ by~\eqref{eq:ambientbound}. Telescoping gives an error of at most~$e^{Cl}\max\{e(P),e^{-cA}\}$. The retained product converges to~$T_A$ as~$e(P)\to0$, proving~\eqref{eq:expandbound}. A term with changes of parameters~$a_1,\ldots,a_k$ has norm at most~$\exp(Cl-c\sum_i a_i)$. Only finitely many terms have bounded~$\sum_i a_i$, again by Lemma~\ref{lem:finite}.
\end{proof}

\subsection{Abelianization}\label{sec:coefficient}

At each change of sheet~$y\to z$ in~$\widetilde\gamma$, insert a path in~$S$ from~$y$ to~$z$ with integral~$Z_{zy}$. Write~$Z(\widetilde\gamma)$ for the integral of~$\lambda$ along the resulting path. We show that the sum of the terms of a given integral is homotopy invariant. Locally, this will give the spaces~$W_q$ by taking the appropriate integral for each pair of endpoints.

Fix~$p\in X$. For~$q,q'\in S_p$ write~$q<q'$ if there is a relative period~$d_{q'q}\in\ell_\theta$ from~$q$ to~$q'$, and put~$d_{qq}=0$. By~\eqref{eq:noalignment} the period is unique when it exists, and~$<$ is a strict partial order. Indeed, concatenation gives
\begin{equation*}
            d_{q''q}=d_{q''q'}+d_{q'q}\qquad(q\le q'\le q'')\,.
\end{equation*}

Near~$p$ choose~$H$ vanishing on~$S_p$. For fixed~$A>0$, shrink the ball about~$p$ so that all the finitely many walls supporting changes with~$a\le A$ are incident to~$p$, allowing~$a=0$ in their closures. For every such change we have~$q\le q'$ and
\begin{equation}\label{eq:offset}
             Z_{zy}=d_{q'q}+H(z)-H(y)
               \qquad(y\in S_{x,q},\ z\in S_{x,q'})\,.
\end{equation}
In fact the difference~$Z_{zy}-H(z)+H(y)$ is the limiting period at~$p$. If it vanishes, Lemma~\ref{lem:finite} gives~$q=q'$. We call~$|d_{q'q}|$ the \emph{central parameter} at~$p$, and a change with~$q=q'$ and~$Z_{zy}=H(z)-H(y)$ a change \emph{centered at~$p$}.

\begin{lemma}\label{lem:periodsum}
For~$Z\in\C$ the sum
\begin{equation*}
              \mathsf T_Z(\gamma)=\sum_{Z(\widetilde\gamma)=Z}B_{\widetilde\gamma}
\end{equation*}
depends only on the homotopy class of~$\gamma$ in~$X$ relative to its endpoints.

Fix~$0\le b<A$. In a sufficiently small ball about~$p$, let~$\gamma$ run from~$x$ to~$x'$, and let~$y\in S_{x,q}$, $z\in S_{x',q'}$ with~$q\le q'$ and~$|d_{q'q}|\le b$. Then
\begin{equation}\label{eq:total}
           T_A(\gamma)_{zy}=\mathsf T_Z(\gamma)_{zy},
            \qquad Z=d_{q'q}+H(z)-H(y)\,.
\end{equation}
In particular these blocks depend only on the endpoints.
\end{lemma}

\begin{proof}
First restrict the sum to changes with~$a\le A$. In a ball where~\eqref{eq:offset} holds, every retained lift from~$y$ to~$z$ gives a chain from~$q$ to~$q'$. Its integral is~$d_{q'q}+H(z)-H(y)$, since the differences of primitives telescope. Thus for fixed~$Z$ each block of the restricted sum is either zero or the entire corresponding block of~$T_A$, according only to the endpoints. By flatness of~$\mathbb{V}$ and~\eqref{eq:expandbound}, for two paths of length at most~$l$ in the ball with the same endpoints these sums differ by at most~$e^{Cl-cA}$.

Take a piecewise smooth homotopy relative to the endpoints and subdivide its parameter square into small rectangles mapping into such balls. Take general vertices on the boundary paths and perturb the interior vertices and edges so that all vertices and edges are general, increasing the sum of the edge lengths by less than one. Moving across the rectangles one row at a time gives intermediate paths of length bounded by a constant~$l_0$ independent of~$A$. Indeed each consists of parts of two consecutive rows and at most one joining edge.

The restricted sums compose by convolution in~$Z$ and have norm at most~$e^{Cl'}$ on a path of length~$l'$. Composing on either side of a rectangle with the unchanged parts of the path thus gives error at most~$e^{Cl_0-cA}$, enlarging~$l_0$ to bound the lengths using either side of each rectangle. The same bound holds over the whole homotopy by the ultrametric inequality. Letting~$A\to\infty$ proves the first assertion.

For the second, shrink the ball further until~$2\sup|H|<c(A-b)$. For an arbitrary lift,
\begin{equation*}
      Z(\widetilde\gamma)-H(z)+H(y)
        =\sum_{u\to v}\big(Z_{vu}-H(v)+H(u)\big)\,.
\end{equation*}
Each retained change contributes a number of nonnegative real part by~\eqref{eq:offset}. Every omitted change contributes a number of real part at least~$ca-2\sup|H|>cb$. Thus a lift of the indicated integral can contain no omitted change.
\end{proof}

\begin{proposition}\label{prop:abelianization}
The transports~$D$ define a local system~$L$ on~$S^\circ$ with fibers~$E_y(x)$ at general points. For~$q\in S_p$, inserting just the changes centered at~$p$ identifies the sums~$\bigoplus_{y\in S_{x,q}}L_y$ near~$p$ with a fixed space~$W_q$. These are the filtered microlocal data of an object~$\mathrm{Ab}_\theta(\mathbb{V})\in\mathcal P_Y(F)$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:periodsum} with~$b=0$. A chain from~$q$ to itself is constant. Thus the diagonal block for~$q$ uses just the changes centered at~$p$, all of which have~$a<A$ after shrinking. These blocks compose and depend only on the endpoints, even for paths going around the discriminant. At an ordinary point~$p$ each group consists of one sheet, so this gives path independence of~$D$ over a small ball. Families of vectors at general points compatible under~$D$ give the local sections of~$L$ there. For arbitrary~$p$ use the same construction on the entire diagonal block to obtain~$W_q$ and the isomorphisms~$\varphi_x$ of Definition~\ref{def:splittings} by evaluation.

We check that the matrices~$J$ are locally parallel on faces in the frames of~$L$. Their diagonal blocks are identities by Lemma~\ref{lem:expansion}. Fix~$0<b<A$ and stratify for the finite list of walls of parameter~$\le A$ by Lemmas~\ref{lem:finite} and~\ref{lem:pair-strata}, including the loci~$a=0,b,A$. Center a small ball at a point of a face supporting a change of parameter~$\le b$. Two short paths with the same general endpoints crossing this face once at nearby general crossings meet no other face of this subdivision. By~\eqref{eq:total} their corresponding blocks agree, since the central parameter is at most~$b$. Removing the transports in~$L$ gives local constancy of the blocks, including zero blocks. This extends them over the open face. All the preceding product identities for this finite subdivision hold for paths in general position by perturbing their crossings.

To check Definition~\ref{def:splittings}~(3), fix~$p'$ near~$p$. Every change centered at~$p'$ is centered at~$p$ sufficiently near~$p'$, by the small parameter assertion of Lemma~\ref{lem:finite} at~$p$. Conversely, on the finitely many faces incident to~$p'$ carrying changes centered at~$p$, the changes of limiting parameter zero are centered at~$p'$ by the same lemma. For a positive limit~$a_0$ the two specializations~$q',q''\in S_{p'}$ satisfy~$\re H(q'')-\re H(q')=ca_0>0$.

The ranks are the ranks of the spectral projections. The induced norms on~$L$ extend from general points by~\eqref{eq:scalarlaw} and satisfy~\eqref{eq:norm}. For a change centered at~$p$ we have~$\|J_{zy}\|\le e^{-ca}=\exp(h_y-h_z)$ by~\eqref{eq:ambientbound}. Thus it is a contraction in the parallel norms~$\nu_y-\re H(y)$. Apply Proposition~\ref{prop:flags} and Lemma~\ref{lem:integral-form}.
\end{proof}

\subsection{Non-abelianization}\label{sec:forward}
Let~$M\in\mathcal P_Y(F)$, with filtered microlocal data~$L,W_q$ as in Definition~\ref{def:splittings}. We will recover a local system on~$X$ by inserting changes of sheet in the transport of~$\pi_*L$ on~$U$. The~$W_q$ prescribe the changes of small parameter. The requirement that the transport around small loops be trivial determines all the others.

At a crossing over~$x$ insert in the identity matrix of~$\bigoplus_{w\in S_x}L_w$ a block~$A_{zy}\colon L_y\to L_z$ for each wall~\eqref{eq:ambient} crossed there. For instance, if~$A\colon L_y\to L_z$ and~$B\colon L_z\to L_w$ with~$y,z,w$ distinct, extend both maps by zero on the other summands. The identity
\begin{equation*}
                 (1+B)(1+A)=(1+A)(1+BA)(1+B)
\end{equation*}
shows how interchanging the order of two crossings can require a new change. Its period at the intersection is the sum of the two periods.

In Example~\ref{ex:simple} the prescribed change is, up to sign, transport in~$\cL$ along a lift from~$y$ to~$z$ of a meridian of the branch value. Indeed, in a frame continued around the meridian the three changes of Example~\ref{ex:sign} are alternately upper and lower triangular. Their product is the inverse of the monodromy of~$\pi_*L$ on the two sheets. Choosing the starting sector so that the change in question comes second, we see that its off-diagonal entry is the corresponding entry of this inverse. The two choices of orientation give transports differing by the monodromy~$-1$ about the ramification point.

Choose norms~$\nu_y$ as in Lemma~\ref{lem:integral-form}, restricting to the~$F$-spaces if necessary. Fix~$p\in X$. At nearby points in the chambers use the identifications
\begin{equation*}
            (\pi_*L)_x=\bigoplus_{q\in S_p}\bigoplus_{y\in S_{x,q}}L_y
               \simeq\bigoplus_{q\in S_p}W_q\,.
\end{equation*}
Recall the order on~$S_p$ of~\S\ref{sec:coefficient}. In the algebra of matrices supported on pairs~$q\le q'$, the blocks~$W_q\to W_{q'}$ of central parameter~$|d_{q'q}|>b$ span a two-sided ideal, since central parameters add along chains. We can thus impose an identity modulo these blocks.

\begin{definition}\label{def:circuit}
A \emph{continuation} for~$0<a<A$, where~$0<A\le\infty$, assigns a block~$A_{zy}\colon L_y\to L_z$ to each oriented crossing of a wall of parameter~$a$ in this range. We again call a nonzero block $A_{zy}$ a \emph{change of sheet} from $y$ to $z$. For every~$A'<A$ the blocks with~$a\le A'$ are supported on the faces of a finite subdivision and locally parallel there. We specify them only on open faces and identify assignments which agree on a common refinement. We impose the following conditions.
\begin{enumerate}[(1)]
\item Near each~$p$ the changes of sufficiently small parameter are precisely those prescribed by the~$W_q$ for~$q\in S_p$.
\item We have~$\|A_{zy}\|\le e^{-ca}$ in the norms~$\nu_y,\nu_z$.
\item For each~$p$ and~$0\le b<A'<A$, insert the blocks with~$a\le A'$ into the transport of~$\pi_*L$. In some ball about~$p$ the product around every closed path in general position for this subdivision is the identity modulo blocks of central parameter~$>b$.
\end{enumerate}
\end{definition}

We call~(3) the \emph{circuit identity}. We truncate the two orientations separately. To see that the products in~(3) respect the order, shrink the ball so that all remaining faces are incident to~$p$. On a connected lift of a face carrying a nonzero block the translate~$Z-f_H$ is constant. Indeed, it ranges over a countable set, so~$b_\theta f_H$ is constant by continuity, and~\eqref{eq:noalignment} determines the translate. Thus~\eqref{eq:offset} holds up to the boundary, using~(1) when the parameter tends to zero. In the parallel norms~$\nu_y-\re H(y)$ the bound in~(2) becomes~$e^{-c|d_{q'q}|}$. For two cutoffs~$A'$ greater than~$b$ the products agree in the quotient after shrinking, since every additional block has central parameter~$>b$. In particular the two orientations give inverse matrices in this quotient.

The changes of Proposition~\ref{prop:abelianization}, in parallel frames of~$L$, give a continuation for all~$a>0$ by Lemmas~\ref{lem:finite} and~\ref{lem:periodsum}. For the converse we first need a finite subdivision which works up to the endpoint~$A$.

\begin{lemma}\label{lem:continuation-periods}
In a continuation for~$0<a<A<\infty$ every nonzero block satisfies~\eqref{eq:tests}. Locally a single finite subdivision suffices for the whole interval.
\end{lemma}

\begin{proof}
Include the limits of the periods on the closures of the faces carrying nonzero blocks, retaining the ordered pair of endpoints in~$T$. Suppose~\eqref{eq:tests} fails at a positive parameter~$<A$. Choose a failure of least positive parameter~$b$, say from~$q$ to~$q'$ over~$p$. Indeed, take a cutoff strictly between the parameter of any failure and~$A$. On the resulting finite subdivision the periods and their coordinates extend continuously on each closed lifted face by~\eqref{eq:periodcoordinates}. Near each point, condition~(1) gives~$Z=f_H$ through a single point of the central fiber for sufficiently small~$a$. Thus all the~$I_j$ vanish there. Compactness now gives the minimum since failure of a strict inequality is closed.

We have~$q\ne q'$ by~\eqref{eq:noalignment}. Consider the circuit identity from~$q$ to~$q'$ near~$p$, with~$b<A'<A$. Every chain contributing to this block has total central parameter~$b$. If two or more steps have positive central parameter, each of their limiting periods satisfies~\eqref{eq:tests} by minimality. Their sum would also satisfy~\eqref{eq:tests}. Hence each term has exactly one step of positive central parameter. The other steps give the prescribed transports within the groups of~$q$ and~$q'$. In the identifications with~$W_q,W_{q'}$ the contributions therefore add, and their sum depends only on the endpoints. At a crossing~$w$ they belong to~$M_w$ of~\eqref{eq:ties} by~\eqref{eq:offset}.

Near the side~$s_1=-\delta$ of the box of Lemma~\ref{lem:flowbox} a contributing block would have parameter~$a<b-\delta/2$ by~\eqref{eq:side}. Its period satisfies~\eqref{eq:tests} by minimality. By the observation following Lemma~\ref{lem:flowbox},~\eqref{eq:tests} then holds at~$p$ as well. Thus there are no contributions near this side. Lemma~\ref{lem:vanishing} forces them to vanish throughout the box, contradicting the choice of the face.

Lemma~\ref{lem:translates} now gives a finite list of walls. Subdivide along these walls and~$a=A$ by Lemma~\ref{lem:pair-strata}. On an open face the block is locally parallel, since we may compare two nearby crossings by the circuit identity about a point of the face with a cutoff between its parameter and~$A$.
\end{proof}

\begin{lemma}\label{lem:nextblock}
Suppose we are given a continuation for~$0<a<A<\infty$. Near each~$p$ there is a unique system of blocks of central parameter~$\le A$ agreeing with the given continuation wherever~$a<A$ and satisfying~\eqref{eq:offset}, the bound~$e^{-c|d_{q'q}|}$ in the parallel norms and the circuit identity modulo blocks of central parameter~$>A$.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:continuation-periods} to shrink about~$p$ so that every supporting face is incident to~$p$. The central parameters at~$p$ form a finite set. Thus we already have flat transport modulo blocks of central parameter~$\ge A$. Fix~$q<q'$ with~$|d_{q'q}|=A$. Every chain from~$q$ to~$q'$ lies in the interval~$[q,q']$ of the partial order. On this interval only the block from~$q$ to~$q'$ remains to be determined. Any correction to it enters a product with only diagonal factors on either side, hence additively in~$\Hom(W_q,W_{q'})$.

\smallskip
\noindent\emph{Construction on a segment.} Take the box of Lemma~\ref{lem:flowbox} at~$(q,q')$, small enough that~$|f_H|<A/2$. For~$y,z$ specializing to~$q,q'$ the required wall is~$t_z=t_y$, with period~$d_{q'q}+f_H$. Refine the subdivision for the known blocks along all these equalities by Lemma~\ref{lem:pair-strata}. Near~$s_1=-\delta$ the given transport on~$[q,q']$ is flat. Indeed at any point there, a chain between these two groups has parameter~$<A$ by~\eqref{eq:side}, since the differences of primitives in~\eqref{eq:offset} telescope. For proper subintervals the same strict inequality holds throughout the box after shrinking. At each such point there are only finitely many pairs in the fiber. We can therefore apply the circuit identity with a common cutoff strictly between the largest of the required parameters and~$A$.

Set the unknown blocks temporarily equal to zero. This gives locally flat transport wherever no such equality~$t_z=t_y$ holds. In fact, around any point each factor preserves the sums indexed by the limiting values of~$t$ there, so a term from the first group to the last requires such an equality. In particular we have flat transport on contractible neighborhoods of the sides~$t_1=\pm\delta$.

Take a vertical segment in general position, oriented by increasing~$t_1$, with endpoints just inside these two neighborhoods. Prescribe its transport by joining its ends in the neighborhoods to a parallel segment near~$s_1=-\delta$ and using the given transport on the latter segment. Let~$\Delta\in\Hom(W_q,W_{q'})$ be the difference in the~$(q',q)$-block between this transport and the one with the unknown blocks set to zero. At a crossing $w$ on the segment, write $x$ for the corresponding point of the box. Use the inverses of the incoming and outgoing isomorphisms of Definition~\ref{def:splittings},
\[
 u_w=(\varphi_x^-)^{-1}\colon\bigoplus_{y\in S_{x,q}}L_y\longrightarrow W_q,\qquad
 v_w=(\varphi_x^+)^{-1}\colon\bigoplus_{z\in S_{x,q'}}L_z\longrightarrow W_{q'}.
\]
A correction~$B_w$ contributes~$v_wB_wu_w^{-1}\in M_w$. By Lemma~\ref{lem:ties} the unique solution is
\begin{equation*}
                     B_w=v_w^{-1}\pr_{M_w}(\Delta)u_w\,.
\end{equation*}
Any extension agreeing with the given changes for~$a<A$ has the prescribed transport near the left side. Thus the formula forces uniqueness. Both products defining~$\Delta$ satisfy the bound~$e^{-cA}$ on this block by additivity along chains. The decompositions are orthogonal for the parallel norms by Lemma~\ref{lem:integral-form}, so the projections are contractions. This proves the bound for~$B_w$. For the reverse crossing use the inverse matrix. Indeed, at an ordinary crossing each off-diagonal step strictly increases the order on the fiber there. The inverse is a finite alternating sum of products of the off-diagonal part, with the same wall condition and bounds by additivity.

\smallskip
\noindent\emph{Flatness.} Fix any vertical segment, possibly in the discriminant. Isolate the finitely many points~$w$ where some~$t_z=t_y$ in disjoint short intervals with endpoints away from all these equalities. At any point of the segment the sums in~$W_q,W_{q'}$ for each limiting value of~$t$ are independent of the incident chamber, since the intervening changes preserve these sums. Thus Lemma~\ref{lem:ties} applies on this segment too, using decompositions from incident chambers on a finite stratification of the segment. For a repeated value we can assign its entire sum to one index and zero to the others.

Compare two nearby parallel segments in general position by joining them at the ends of the short intervals in neighborhoods where the transport is flat. On each interval the transports can differ only in the~$(q',q)$-block. The difference lies in~$M_w$, since every factor sufficiently near~$w$ preserves the limiting values of~$t$ there. The differences sum to zero by the prescription for the whole segment. The direct sum in Lemma~\ref{lem:ties} shows that each vanishes.

Consequently a flat frame near the bottom side, continued along vertical segments in general position, gives flat frames off the indicated equalities. Indeed the comparison just made applies up to any height away from them. Across any open face of equality the transition is the prescribed matrix, by transversality. This proves local parallelism on the faces and the circuit identity throughout the box, including about strata of higher codimension.

\smallskip
\noindent\emph{Agreement for~$a<A$.} The two assignments agree near~$s_1=-\delta$ by uniqueness on each segment, and on every proper subinterval of~$[q,q']$ by construction. Suppose they differ at~$(s_0+it_0,x'_0)$ on a block between the two extreme groups. Choose~$b'$ strictly between its parameter and~$A$. In~$T$ take the closure of the locus where such blocks differ and~$a\le b'$, then intersect with~$x'=x'_0$ and~$s_1\le s_0$. The intersection is compact in the box by agreement near the left side and strict separation near the top and bottom. Minimize~$a=|d_{q'q}+f_H|$ there. Write~$(u,v)$ for a minimizing pair over~$r$, and~$b$ for its parameter. Thus~$A/2<b<b'$.

Recenter the box at~$r$ in the same coordinate directions. On the left side of a sufficiently small box in the slice~$x'=x'_0$, every equality between sheets specializing to~$u,v$ has parameter~$<b$, by the derivative estimate of Lemma~\ref{lem:flowbox}. As~$s_1<s_1(r)$ there, none of these pairs belongs to the closed locus above. The same exclusion holds after a small thickening in the transverse directions by compactness, since we took the closure before restricting to the slice.

Compare the two circuit identities from~$u$ to~$v$ at~$r$, taking the original cutoff strictly between~$b$ and~$b'$. The constructed identity on~$[q,q']$ suffices, since all the changes respect the order at~$p$. The central parameters at~$r$ of the factors in each chain are nonnegative and add to~$b$ by~\eqref{eq:offset}. By finiteness, after shrinking every factor is below the cutoff. Changes centered at~$r$ agree since they lie within one of the original groups. A discrepancy of smaller positive central parameter at~$r$ would give a pair of smaller parameter in the closed locus over~$r$. Thus terms with two or more positive central parameters agree as well. The remaining differences add in~$\Hom(W_u,W_v)$ with sum depending only on the endpoints. They belong to~$M_w$ at each crossing and vanish near the new left side. Lemma~\ref{lem:vanishing} gives agreement near~$r$, a contradiction.

The pairs of central parameter~$A$ can be treated independently, since a chain containing such a step and another positive step has central parameter~$>A$.
\end{proof}

\begin{proposition}\label{prop:continue}
There is a unique continuation for all~$a>0$.
\end{proposition}

\begin{proof}
The~$W_q$ give a continuation for~$0<a<A$ for some~$A>0$. Indeed, cover~$X$ by finitely many balls relatively compact in the neighborhoods of Definition~\ref{def:splittings}. At any point of an overlap the changes whose parameters tend to zero agree by~(3) of that definition. The others have parameter bounded away from zero locally. Compactness of the intersections of the closed balls gives a uniform~$A$. The circuit identity follows from constancy of the~$W_q$ by passing to the quotient.

Given a continuation for~$0<a<A<\infty$, apply Lemma~\ref{lem:nextblock} at each~$p$. Shrink about~$p$ and choose~$\eta_p>0$ so that any chain of central parameter~$>A$ at~$p$ still has parameter~$>A+2\eta_p$ at nearby centers. This is possible by finiteness of the central parameters and telescoping in~\eqref{eq:offset}. Hence the constructed changes for~$a<A+\eta_p$ satisfy the circuit identities there. Indeed every term required at a nearby center occurs in the identity at~$p$, as the change in the total period depends only on the two endpoints. For a fixed cutoff we may shrink about the new center so that every required factor lies below it.

On an overlap the extensions agree below~$A$. At each point of the overlap they therefore agree through central parameter~$A$ by uniqueness in Lemma~\ref{lem:nextblock}. By finiteness on a slightly larger interval they agree for~$a<A+\eta$ nearby for some~$\eta>0$. Passing to a finite cover by smaller balls and taking their closed intersections gives a uniform~$\eta$.

Any two continuations agree for small~$a$ by Definition~\ref{def:circuit}~(1) and compactness. Applying the same uniqueness argument at the supremum of the bounds up to which they agree proves agreement on their common domain. Uniqueness uses only the prescribed changes and the circuit identities, so the continuation is independent of the chosen norms. The union of all continuations is a continuation, and by the extension just proved its domain is unbounded.
\end{proof}

Take general points and paths as in~\S\ref{sec:pathexpansion}, using the subdivisions of this continuation for positive integral bounds on~$a$.

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:reconstruct}
For a general path~$\gamma$ let~$T_A(\gamma)$ be the product obtained by inserting the changes with~$a\le A$ into the transport of~$\pi_*L$. We use the subdivision for any integer~$N>A$ and discard the blocks of parameter~$>A$ at each crossing. These products converge to the transport of a local system~$\mathbb V=\mathrm{NA}_\theta(M)$ on~$X$ with general fiber~$\mathbb V_x=\bigoplus_{y\in S_x}L_y$. For~$\gamma$ of length~$l$ and~$A>0$ we have
\begin{equation}\label{eq:truncated}
                   \|T_A(\gamma)-T_{\mathbb V}(\gamma)\|\le e^{Cl-cA}\,.
\end{equation}
The orthogonal sums of the norms~$\nu_y$ extend to a harmonic metric of spectral cycle~$Y$.
\end{proposition}

\begin{proof}
Each inserted matrix differs from the identity by a map of norm~$<1$, so is an isometry. By~\eqref{eq:norm} the product and its inverse have norm at most~$e^{Cl}$. For~$A'>A$ the omitted blocks have norm at most~$e^{-cA}$. Telescoping gives~$\|T_{A'}(\gamma)-T_A(\gamma)\|\le e^{Cl-cA}$, proving convergence and~\eqref{eq:truncated}.

Now let~$A$ tend to infinity through the integers. About each~$p$ take a ball where~$|H|<1/4$ and the circuit identity holds for~$T_{A+2}$ modulo blocks of central parameter~$>A+1$. In the parallel norms every term of larger central parameter has norm at most~$e^{-c(A+1)}$ by additivity. The parallel and original norms are uniformly equivalent on these balls. Subdivide a homotopy into rectangles as in Lemma~\ref{lem:periodsum}. The lengths of the intermediate paths are bounded independently of~$A$. Thus replacing one edge path by another around a rectangle changes the product by~$O(e^{-cA})$, uniformly in the rectangle. The ultrametric inequality gives the same bound over the homotopy. Passing to the limit gives flat transport on~$X$.

In a flat frame the additive norm of a nonzero vector varies by at most~$Cl$ along~$\gamma$, by the bounds for transport and its inverse. This gives a locally Lipschitz extension from general points. Near~$p\in U$ each group is a singleton, so all changes have~$a\ge\eps$ for some~$\eps>0$ by Definition~\ref{def:circuit}~(1). Hence
\begin{equation*}
           \|T_{\mathbb V}(\gamma)-T_{\pi_*L}(\gamma)\|
                    \le e^{Cl-c\eps}<e^{-Cl}
\end{equation*}
for sufficiently short paths there. The right side is at most~$\|T_{\pi_*L}(\gamma)^{-1}\|^{-1}$. Thus on a smaller ball the decomposition at one general point, continued by flat transport in~$\mathbb V$, is orthogonal and satisfies~\eqref{eq:scalarlaw}. The weights are pluriharmonic with the prescribed differentials. The metric is therefore harmonic on~$U$, and across the discriminant by the removability argument in Lemma~\ref{lem:ss}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:fiber}}\label{sec:complements}

We use the characterization of Proposition~\ref{prop:spectral-projections} to identify the spectral projections of the local system just constructed.

\begin{lemma}\label{lem:recoverstalks}
Let~$\mathbb{V}=\mathrm{NA}_\theta(M)$. At general points the spectral projections of~$\mathbb{V}$ are the projections onto the summands~$L_y$ of Proposition~\ref{prop:reconstruct}. The construction of Proposition~\ref{prop:abelianization} recovers~$L$ and the decompositions of the~$W_q$.
\end{lemma}

\begin{proof}
Take common refinements for both constructions. Write~$Q_y(x)$ for projection onto~$L_y$ at a general point. Condition~(1) of Proposition~\ref{prop:spectral-projections} follows from the last paragraph of the proof of Proposition~\ref{prop:reconstruct}, using~$x$ as the initial point.

Fix~$p\in X$ and~$A>0$. In a ball~$B$ about~$p$ put
\begin{equation*}
                      Q(x,u)=\sum_{t_y<u}Q_y(x)\qquad ((x,u)\in\Omega_B,\ x\text{ general})\,.
\end{equation*}
Shrink~$B$ so that every change with~$a\le A$ satisfies~\eqref{eq:offset}. In particular it has~$t_z=t_y$. Join two points of the same component of~$\Omega_B$ over general points by a path in that component with general projection~$\gamma$ to~$B$. The product~$T_A(\gamma)$ intertwines the two sums~$Q(x,u)$, since membership in the sum is constant along each lift and preserved by every retained change.

Subdivide at general points into paths of length at most one. In flat coordinates,~\eqref{eq:truncated} on each piece gives
\begin{equation*}
                 \|Q(x,u)-Q(x',u')\|_p\le 4e^{C-cA}
\end{equation*}
for the endpoints of the piece. Indeed the projections are contractions in the endpoint norms, which we may take within a factor of two of~$\|\cdot\|_p$. The same bound holds for the original endpoints by the ultrametric inequality. Letting~$A$ increase proves~(2).

Thus~$Q_y=P_y^\theta$ almost everywhere. At any general point the~$Q_y$ are continuous on the general locus. Indeed, for each~$A$ we may take a smaller ball meeting no changes with~$a\le A$ and apply the same estimate to individual projections. Lemma~\ref{lem:detection} now gives equality at every general point.

Compute~\eqref{eq:projectedtransport} with these projections. For fixed~$A$ take the mesh small enough that each interval contains at most one crossing for~$T_A$. Replacing~$T_i$ by the corresponding truncated transport costs at most~$e^{Cl-cA}$ in the product by~\eqref{eq:truncated} and telescoping. The resulting map on~$L_y$ is exactly transport in~$L$, since each diagonal block is the identity. Letting~$A\to\infty$ recovers~$L$.

In a parallel frame of~$L$ the one-sided limits now give frames of~$E_y^\pm$ by Lemma~\ref{lem:expansion}. On a shrinking interval about a general crossing, for fixed~$A$ the product~$T_A$ in these frames is just the prescribed matrix truncated at~$A$. By~\eqref{eq:truncated}, letting the interval shrink and then~$A\to\infty$ identifies this matrix in the limit with~$J$. Its changes centered at~$p$ recover the decompositions of~$W_q$ by Definition~\ref{def:circuit}~(1) after shrinking about~$p$.
\end{proof}

\begin{proposition}\label{prop:inverse}
The functors $\mathrm{Ab}_\theta$ and $\mathrm{NA}_\theta$ give mutually inverse equivalences between $\mathcal P_Y(F)$ and the full subcategory of finite-dimensional $F$-local systems on $X$ admitting a harmonic metric with spectral cycle $Y$. Morphisms of local systems are all flat $F$-linear maps. Neither the metric nor the norms on the microstalks are part of the data. Allowing subcycles of~$Y$, these equivalences identify subobjects and complements.
\end{proposition}

\begin{proof}
Starting with~$\mathbb V$, we recover its changes of sheet by uniqueness in Proposition~\ref{prop:continue}, and hence its parallel transport by Lemma~\ref{lem:expansion}. The other composite is the identity by Lemma~\ref{lem:recoverstalks}. We check that the identifications on general fibers are functorial.

Let~$f\colon\mathbb V\to\mathbb V'$ be flat. On the orthogonal sum the automorphism
\begin{equation*}
                     (v,w)\longmapsto (v,w+\alpha f(v))
\end{equation*}
is an isometry for sufficiently small~$\alpha\in F^\times$, by compactness. The direct sum of the spectral decompositions satisfies Proposition~\ref{prop:spectral-projections} for the sum, as does its image under this automorphism. Uniqueness and continuity on the common general locus imply that~$f$ intertwines the projections. It therefore intertwines~$D$ by~\eqref{eq:projectedtransport}, and~$J$ by passage to one-sided limits. This gives a morphism of filtered microlocal data.

Conversely, for a morphism~$f\colon M\to M'$ the induced maps~$f_y\colon L_y\to L'_y$ are uniformly bounded. Indeed, in the parallel norms of Lemma~\ref{lem:integral-form} they are the summands of fixed maps~$W_q\to W'_q$ in orthogonal decompositions. Use a finite cover of~$X$ by such neighborhoods. The same automorphism on~$L\oplus L'$ is therefore an isometry for small~$\alpha\ne0$ and preserves the prescribed changes. Conjugating the direct sum continuation gives a second continuation of the same data. By Proposition~\ref{prop:continue} the two coincide, so the~$f_y$ intertwine every change, hence the reconstructed transports. These operations on maps are inverse on general fibers. Taking~$f$ to be the identity for two choices of metrics or norms proves independence of the choices.

The argument applies to subcycles as well, using zero summands on the missing sheets and common refinements on~$X$. Indeed~\eqref{eq:noalignment} holds on every smaller support, and direct sums introduce no new sheets outside~$S$. Where a point of the smaller support is ordinary over the discriminant of~$S$, its group has just one nonzero summand, so Definition~\ref{def:splittings} gives the extension of that summand across the discriminant. By the proof of Lemma~\ref{lem:ss} a subsystem and its quotient inherit harmonic metrics with spectral cycles adding to~$Y$. On the microlocal side use Lemmas~\ref{lem:subobjects} and~\ref{lem:integral-form}. In either direction exactness is checked on general fibers, where the maps are direct sums of the maps on the individual sheets. This proves the assertion about subobjects and complements.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fiber}]
Choose a valued extension~$F/K$ as in~\S\ref{sec:metrics}. Both constructions commute with isometric embeddings into other such fields. For abelianization, the harmonic metric extends by the proof of Lemma~\ref{lem:independence}, and the estimates~\eqref{eq:limiting} and products~\eqref{eq:projectedtransport} are unchanged by extension of scalars. For non-abelianization, extend the norms and apply uniqueness in Proposition~\ref{prop:continue}, then pass to the limit in~\eqref{eq:truncated}.

There are two isometric embeddings of~$F$ over~$K$ into a common such field with equalizer~$K$. Indeed, by Ben Yaacov~\cite[Theorem~9]{BY} the tensor seminorm
\begin{equation*}
          |z|_\otimes=\inf_{z=\sum_i a_i\otimes b_i}\max_i|a_i|\,|b_i|
                      \qquad(z\in F\otimes_K F)
\end{equation*}
is multiplicative since~$K$ is algebraically closed. It is a norm by~\cite[Lemma~8(ii)]{BY}. In fact, write a nonzero tensor with the~$a_i$ linearly independent. Each~$a_i$ has positive distance from the span of its predecessors, since~$K$ is complete, so that lemma bounds~$|z|_\otimes$ below by a positive multiple of~$\max_i|a_i|\,|b_i|$. Enlarge the fraction field as in~\S\ref{sec:hitchin-map}. The embeddings~$a\mapsto a\otimes1$ and~$a\mapsto1\otimes a$ have the asserted equalizer by linear algebra.

For~$\mathbb V$ defined over~$K$, the two images of each spectral projection agree in the common field by independence of the metric. Hence its entries lie in~$K$. The same holds for~$D$ and~$J$, so evaluation at general points gives the filtered microlocal data over~$K$. Conversely for~$M$ defined over~$K$, the two images of every continuation block agree by independence of the norms. The blocks and hence the reconstructed transports are defined over~$K$. Here we use completeness of~$K$ for the limits in both constructions.

The identifications on maps, subobjects and complements in Proposition~\ref{prop:inverse} therefore hold over~$K$, testing existence of the metrics and norms after extension. Every semisimple~$K$-local system remains semisimple over~$F$ since~$K$ is algebraically closed, and hence admits a harmonic metric there by Lemma~\ref{lem:harmonic}. Restricting to semisimple objects and taking isomorphism classes gives the stated bijection.
\end{proof}

\begin{proof}[Proof of Example~\ref{ex:simple}]
At an unramified point over a branch value the corresponding group has a single sheet, so Definition~\ref{def:splittings} requires the microstalk line to extend across the point. At a ramification point the two sheets give exactly the data of Example~\ref{ex:sign}. Thus the line extends to~$Y\setminus R$, with monodromy~$-1$ about each point of~$R$, and conversely every such line determines the microlocal sheaf. By~\S\ref{sec:normcondition} the remaining condition is~\eqref{eq:norm} on loops. The sheaf is simple by Lemma~\ref{lem:subobjects}, since~$S^\circ$ is connected and the microstalks have rank one.
\end{proof}

\section{Dilation and integrality}\label{sec:dilation}

To prove Theorem~\ref{thm:integral} we use the correspondence of~\S\ref{sec:correspondence} to vary a representation in a single irreducible component while dilating its spectral cover (Proposition~\ref{prop:dilation}).

\subsection{Tensoring on the spectral variety}\label{sec:tensor}
Let $F$ be as in~\S\ref{sec:metrics} and let $\mathbb{V}$ be an $F$-local system with a harmonic metric and spectral cycle $Y$. Choose $\theta\in\Theta_Y$ and set $c=\cos\theta$. Put $M=\mathrm{Ab}_\theta(\mathbb{V})$ and write $L,W_q$ for its filtered microlocal data. By Proposition~\ref{prop:inverse} we may do this even when $\mathbb{V}$ is not semisimple.

Dilation by $s>0$ replaces $\lambda$ by $s\lambda$. To preserve~\eqref{eq:norm} we must add $(s-1)\re\int_\eta\lambda$ to the change in additive norm along each path $\eta$ in $S^\circ$.

\begin{definition}\label{def:dilation}
Fix a homomorphic section $\sigma\colon\R\to F^\times$ of $v$ as in~\S\ref{sec:normcondition}. For $s>0$ put $\chi_s(d)=\sigma((s-1)d)$. Let $P_s$ be the rank one local system on $S$ with fiber $F$ at each point and transport along $\eta$ given by
\begin{equation*}
                    \chi_s\left(\re\int_\eta\lambda\right)\,.
\end{equation*}
Write $D_sY$ for the pushforward of $Y$ under multiplication by $s$ in the cotangent fibers, so $[D_sY]=D_s[Y]$. Use this map to identify $S$ with the support of $D_sY$. On this support put $M_s=M\otimes P_s$. Thus we replace $L$ by $L\otimes P_s|_{S^\circ}$ and $W_q$ by $W_q\otimes(P_s)_q$ in Definition~\ref{def:splittings}.
\end{definition}

\begin{lemma}\label{lem:twist}
The sheaf $M_s$ belongs to $\mathcal P_{D_sY}(F)$. Suppose $A_{zy}$ is a block in the continuation of $M$ with relative period $Z$. Under the identifications of Definition~\ref{def:dilation}, the corresponding block for $M_s$ is $\chi_s(\re Z)A_{zy}$ and has relative period $sZ$.
\end{lemma}

\begin{proof}
Dilation multiplies all periods by $s$, so $\Theta_{D_sY}=\Theta_Y$. It preserves the order of the heights and the loci~\eqref{eq:primary}. For $q\in S_p$ let $H$ be the primitive of $\lambda$ near $q$ with $H(q)=0$. Then $y\mapsto\chi_s(\re H(y))$ is a parallel frame of $P_s$ there.

Choose norms $\nu_y$ for $M$ as in Lemma~\ref{lem:integral-form} and use the identification $(P_s)_y=F$ of Definition~\ref{def:dilation} to give $L_y\otimes(P_s)_y$ the norm $\nu_y$. Then~\eqref{eq:norm} holds with $s\lambda$ in place of $\lambda$. In the parallel frame the norms of Lemma~\ref{lem:integral-form}~(ii) are unchanged, since
\begin{equation*}
        \nu_y(u)+(s-1)\re H(y)-s\re H(y)=\nu_y(u)-\re H(y)\,.
\end{equation*}
Condition~(2) of Theorem~\ref{thm:fiber} follows by Lemma~\ref{lem:integral-form}.

For changes centered at $p$ the formula follows from the expression for the parallel frame near each $q\in S_p$. For every block of the continuation with relative period $Z=ae^{i\theta}$, multiply the block by $\chi_s(\re Z)$. The resulting block has norm at most
\begin{equation*}
                e^{-ca}|\chi_s(ca)|=e^{-sca}\,.
\end{equation*}
In the parallel frames the factor on a block from $W_q$ to $W_{q'}$ is $\chi_s(\re d_{q'q})$ by~\eqref{eq:offset}. The product of these factors along a chain depends only on its endpoints. Thus the circuit identities still hold after multiplying the bounds on the parameters by $s$. Uniqueness in Proposition~\ref{prop:continue} proves the formula.
\end{proof}

\begin{example}
Suppose that at a crossing there is only one nonzero off-diagonal block $A$, of parameter $a$. On the two corresponding summands the transition matrix changes as follows.
\begin{equation*}
        \begin{pmatrix}1&0\\ A&1\end{pmatrix}
        \quad\longmapsto\quad
        \begin{pmatrix}1&0\\ \chi_s(a\cos\theta)A&1\end{pmatrix}\,.
\end{equation*}
\end{example}

\subsection{Irreducible components}\label{sec:components}
Fix a general base point $x\in U$ and set
\begin{equation*}
                 \Pi=\pi_1(X,x),\qquad R_r=\Hom(\Pi,\GL_r).
\end{equation*}
Thus $R_r$ is the representation scheme over $\Z$. Choose a finite set of generators of $\Pi$ represented by general loops as in~\S\ref{sec:pathexpansion}.

Put $\mathbb{V}_s=\mathrm{NA}_\theta(M_s)$ as in Proposition~\ref{prop:reconstruct}. Fix norms $\nu_y$ as in Lemma~\ref{lem:integral-form}. For their orthogonal sum choose an orthonormal basis of $\bigoplus_{y\in S_x}L_y$ adapted to the decomposition. This gives a basis of $(\mathbb{V}_s)_x$ for every $s$, by Definition~\ref{def:dilation}. We may also use the same loops to compute monodromy for every $s$, since the walls with parameter at most $A$ for $M$ are those with parameter at most $sA$ for $M_s$. Write $\rho_s\colon\Pi\to\GL_r(F)$ for the resulting representation.

\begin{proposition}\label{prop:dilation}
The representations $\rho_s$, $s>0$, lie in a single irreducible component of $(R_r)_F$. If $\det\rho_1$ has finite order, the same holds in the fiber with this determinant fixed. We have $\mathbb{V}_1\simeq\mathbb{V}$, and $\mathbb{V}_s$ admits a harmonic metric of spectral cycle $D_sY$. If $\mathbb{V}$ is semisimple, so is $\mathbb{V}_s$. For every general loop $\gamma$ of length $l$,
\begin{equation}\label{eq:generatorbound}
         \|\rho_s(\gamma)^{\pm1}\|\le e^{sCl}\,,
\end{equation}
where $C$ bounds the norms of the spectral covectors of $Y$ and the operator norm is taken in the chosen basis.
\end{proposition}

\begin{proof}
The assertions about the local systems follow from Lemma~\ref{lem:twist} and Propositions~\ref{prop:reconstruct} and~\ref{prop:inverse}, since tensoring by a line preserves subobjects and complements.

For a lift $\widetilde\gamma$ in Lemma~\ref{lem:expansion} put $d=\re\int_{\widetilde\gamma}\lambda$, including the paths inserted at changes of sheets. By Lemma~\ref{lem:twist} and the definition of $P_s$, the corresponding term $B$ in $\rho_1(\gamma)$ becomes $\chi_s(d)B$ in $\rho_s(\gamma)$. If the changes have parameters $a_1,\ldots,a_k$, then
\begin{equation}\label{eq:cost}
       d\ge -Cl+c\sum_j a_j,\qquad
       \|B\|\le e^{-d},\qquad \|\chi_s(d)B\|\le e^{-sd}\,.
\end{equation}
Indeed, parallel transport in $L$ scales norms by~\eqref{eq:norm} and each change contributes $ca_j$ to $d$ and a factor at most $e^{-ca_j}$ to the norm. For every $D\in\R$, only finitely many terms have $d\le D$, by Lemma~\ref{lem:finite}. Applying the ultrametric inequality to the sums for $\gamma$ and $\gamma^{-1}$ gives~\eqref{eq:generatorbound}.

To compute the determinant, first use the finite products of Proposition~\ref{prop:reconstruct}, retaining $a\le A$ for $M$ and $a\le sA$ for $M_s$. At each crossing put an arrow $y\to z$ whenever the corresponding off-diagonal block is nonzero. A directed cycle would give a nonzero period on $\ell_\theta$, contrary to~\eqref{eq:noalignment}. Thus one can order the sheets so that the transition matrix is triangular with identity diagonal blocks.

Between crossings the determinant of the transport is multiplied by $\chi_s$ evaluated on the sum, with multiplicities, of the real parts of the integrals along the lifts. By~\eqref{eq:norm} this sum is the change in the additive norm on the determinant. Multiplying along the loop and passing to the limit gives
\begin{equation}\label{eq:det}
 \det\rho_s(\gamma)=\det\rho_1(\gamma)\,\chi_s\big(v(\det\rho_1(\gamma))\big)\,.
\end{equation}
In particular a determinant of finite order stays fixed.

By~\eqref{eq:cost}, evaluating any polynomial in the entries of the generators and their inverses on $\rho_s$ gives a series
\begin{equation}\label{eq:series}
                    f(s)=\sum_d b_d\chi_s(d),\qquad
                    \sup_d |b_d|e^d<\infty\,,
\end{equation}
with only finitely many $d\le D$ for which $b_d\ne0$, for every $D\in\R$. Indeed, the exponents in each nonzero series have a least element. Thus in a product only finitely many pairs of exponents have sum at most $D$. The ultrametric inequality gives the coefficient bound for the product.

If $d_0$ is the least exponent in~\eqref{eq:series} with $b_{d_0}\ne0$, then
\begin{equation*}
             \lim_{s\to\infty} f(s)/\chi_s(d_0)=b_{d_0}\,.
\end{equation*}
In fact, if $d_1$ is the next exponent, the remaining sum after division has norm $O(e^{-s(d_1-d_0)})$. Some irreducible component contains $\rho_s$ for arbitrarily large $s$, since there are only finitely many components. Every equation of that component therefore vanishes for all $s>0$. This applies also in the fixed determinant fiber by~\eqref{eq:det}.
\end{proof}

\subsection{Integral points}\label{sec:arithmetic}

\begin{lemma}\label{lem:extensionsharmonic}
Every $F$-local system on $X$ admits a harmonic metric in the sense of Definition~\ref{def:harmonic}.
\end{lemma}

\begin{proof}
Choose a basis of the fiber at $x$ adapted to a composition series, and let $\rho$ be the monodromy representation in this basis. For $t\in F^\times$ conjugate $\rho$ by the block diagonal matrix acting by $t^{-i}$ on the $i$th block. For $i<j$ this multiplies the $(i,j)$-block by $t^{j-i}$. As $t\to0$ the conjugate representations therefore converge to the semisimplification.

Choose a harmonic metric on the semisimplification by Lemma~\ref{lem:harmonic} and a finite cover of $X$ by balls whose closures lie in larger simply connected charts and whose nonempty finite intersections are contractible. In flat trivializations the transition matrices are given by fixed words in the generators. Write $g_{ij}(t)$ for these matrices and $g_{ij}(0)$ for their limits.

With respect to the chosen metric each $g_{ij}(0)$ is an isometry. For $|t|$ sufficiently small, $\|g_{ij}(t)-g_{ij}(0)\|<1$ uniformly on the overlaps by compactness. Hence $g_{ij}(t)$ is also an isometry by the ultrametric inequality. The local metrics thus glue to a harmonic metric on the conjugate representation.
\end{proof}

\begin{proposition}\label{prop:representationpoints}
Every irreducible component of $(R_r)_{\overline{\Q}_p}$ contains a representation with values in $\GL_r(\OO_k)$ for some finite extension $k/\Q_p$. Every irreducible component of $(R_r)_{\overline{\Q}}$ contains such a representation over the ring of integers of a number field. Both assertions hold with a determinant of finite order fixed.
\end{proposition}

\begin{proof}
In this proof we work throughout either with $R_r$ or with the fiber of its determinant map over a fixed character of finite order. Let $W$ be an irreducible component over $\overline{\Q}_p$ and choose a $\overline{\Q}_p$-point $\rho$ on $W$ lying on no other component. Enlarge the field to $F$ as in~\S\ref{sec:harmonic}. The components over $\overline{\Q}_p$ are geometrically irreducible, so $\rho$ still lies on $W_F$ alone. Conjugation preserves each component since $\GL_r$ is connected. By Lemma~\ref{lem:extensionsharmonic} we may apply Proposition~\ref{prop:dilation} to $\rho$. Since $\rho_1$ belongs to $W_F$ alone, every $\rho_s$ belongs to $W_F$.

Descend $W$ to a finite extension of $\Q_p$ and embed it as a closed subvariety of affine space using the matrix entries of the images of the chosen generators and their inverses. By~\eqref{eq:generatorbound} the points of $W^{\an}$ given by $\rho_s$ for $0<s\le1$ lie in a fixed compact Berkovich polydisc. Any accumulation point as $s\to0$ lies in the closed unit polydisc. Its intersection with $W^{\an}$ is therefore a nonempty strict affinoid space. The affinoid Nullstellensatz gives the required integral representation over a finite extension.

Now let $W$ be a component over $\overline{\Q}$. Descend it with its reduced structure to a geometrically irreducible affine variety over a number field, using the same matrix coordinates. At every finite place its base change to an algebraic closure of the completion is again a component and thus has an integral point. Rumely's local-global principle~\cite[Theorem~1]{Rum} gives a point on $W$ all of whose coordinates are algebraic integers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:integral}]
Over $\overline{\Q}$ the locus $\MB(X,1)[n]$ is finite and discrete, since $\Pi$ is finitely generated. Each irreducible component of $\MB(X,r)_n$ over $\overline{\Q}$ is therefore a component of the fiber over a single character of finite order.

Let $Z$ be an irreducible component of $\MB(X,r)_{\overline{\Q}}$ or of such a fiber. Choose a point of $Z$ lying on no other component and lift it to a representation. Any irreducible component $W$ of the corresponding representation scheme through this lift maps into $Z$, since the closure of its image is irreducible. Take an integral representation on $W$ as in Proposition~\ref{prop:representationpoints}.

After a finite extension choose a composition series of the representation over the fraction field which remains a composition series over the algebraic closure. Intersect each term of the series with the invariant free lattice. The successive quotients are torsion free, hence projective over the ring of integers. Thus the filtration splits as a filtration of modules and its associated graded is free. This gives an integral lattice in the semisimplification, which represents the same point of $Z$. In particular the corresponding point of the character variety extends over the ring of integers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigid}]
Let $n$ be the order of $\det\mathbb{V}$. The determinant fiber is open and closed in $\MB(X,r)_n$ over $\C$, so $[\mathbb{V}]$ is isolated there as well. It is thus the base change of a zero-dimensional component over $\overline{\Q}$. Apply Theorem~\ref{thm:integral} to this component.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Linear K\"ahler groups}\label{sec:framed}
\begin{lemma}\label{lem:valueddensity}
Let $V$ be an irreducible variety over a nontrivially valued algebraically closed field $F'$ and let $V^\circ\subset V$ be a nonempty Zariski open subset. Then $V^\circ(F')$ is dense in $V(F')$ in the valuation topology.
\end{lemma}

\begin{proof}
Through any $x\in V\setminus V^\circ$ choose an integral curve meeting $V^\circ$. On its normalization choose an \'etale parameter vanishing at a point over $x$. Since $F'$ is henselian, this parameter identifies a neighborhood in the valuation topology with a neighborhood of zero in $F'$. The preimage of the complement on the normalized curve is finite, so the assertion follows from nontriviality of the valuation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:linear}]
Choose a reduced irreducible component $W$ of $(R_r)_{\overline{\Q}}$ whose extension to $\C$ contains a faithful representation. For every $1\ne\gamma\in\Pi$ the closed subset
\begin{equation*}
 W_\gamma=\{\rho\in W:\rho(\gamma)=1\}
\end{equation*}
is proper. Fix an embedding $\overline{\Q}\hookrightarrow\overline{\Q}_p$. The subsets $W_\gamma$ remain proper after extension of scalars. Proposition~\ref{prop:representationpoints} gives an integral point of $W$ over a finite extension of $\Q_p$.

The condition that the matrices of the generators and their inverses have integral entries is open in the valuation topology. By Lemma~\ref{lem:valueddensity} over $\overline{\Q}_p$ we may thus take a smooth integral point. Fix a finite extension $k/\Q_p$ defining $W$ and this point. By the inverse function theorem there is a closed ball in local coordinates in $W(k)$ consisting of integral representations.

Each open subball is Zariski dense in $W$, since its image in \'etale coordinates contains an open ball of dimension $\dim W$. Thus each $W_\gamma$ meets the ball in a closed subset with empty interior. Since $\Pi$ is countable, the Baire category theorem gives a representation in the ball avoiding every $W_\gamma$.

Let $\mathfrak m$ be the maximal ideal of $\OO_k$. For the faithful representation just constructed, the kernel of $\Pi\to\GL_r(\OO_k/\mathfrak m)$ has finite index in $\Pi$. Its images modulo $\mathfrak m^n$ separate its elements and are finite $p$-groups, since the successive congruence quotients embed in the additive groups of matrices over $\mathfrak m^j/\mathfrak m^{j+1}$ for $j\ge1$.
\end{proof}

\section{The classical Hitchin image of a curve}\label{sec:classical}

Let $C$ be a compact connected Riemann surface and $k$ a finite extension of $\Q_p$. Write $\OO_k$ for its valuation ring, $\kappa$ for the residue field and $\Gamma=v(k^\times)$ for the value group. We fix a valued extension $F/k$ as in~\S\ref{sec:metrics}.

We prove Theorem~\ref{thm:classical} one irreducible component at a time. Restriction of scalars will account for the multiplicities. For a spectral curve $Y=\sum_\alpha m_\alpha[S_\alpha]$ write $U\subset C$ for its ordinary locus. For each component $S_\alpha$ let $\lambda_\alpha$ be the pullback of the Liouville form to its normalization $\widetilde S_\alpha$.

\subsection{The period obstruction}
\begin{lemma}\label{lem:period-obstruction}
Let $Y=\sum_\alpha m_\alpha[S_\alpha]$ be the spectral curve of a semisimple $k$-local system on $C$. For each $\alpha$, the form $m_\alpha\re\lambda_\alpha$ on $\widetilde S_\alpha$ has periods in $\Gamma$.
\end{lemma}

\begin{proof}
Let $\nu$ be a harmonic metric on the given local system, with values in the enlarged building over $k$. The existence argument of Lemma~\ref{lem:harmonic} applies over $k$ since the building is complete and a fixed point at infinity in the reduced building of an irreducible summand would give an invariant flag over $k$.

The metric remains minimizing after extension of scalars to $F$, by projection onto the original building. The local system remains semisimple since its monodromy spans a semisimple algebra over the perfect field $k$. Thus the spectral polynomial of this metric is the one defining $Y$.

The apartment coordinates over $k$ are still real. An orthogonal basis need not admit a rescaling over $k$ to an orthonormal basis. For any additive norm $\mu$ on a finite-dimensional $k$-vector space, the multiset of its values on an orthogonal basis, taken modulo $\Gamma$, is intrinsic. Indeed the multiplicity of $t\bmod\Gamma$ is
\begin{equation*}
             \dim_\kappa\frac{\{u:\mu(u)\ge t\}}{\{u:\mu(u)>t\}}\,.
\end{equation*}

Let $V\subset U$ be the union of the regular charts of $\nu$ over $k$ contained in $U$. On such a chart choose a parallel orthogonal basis $(e_i)$ and put $\nu_i(x)=\nu_x(e_i)$. Over $U$ we identify $S_\alpha$ with its normalization. For $y=(x,\xi_y)\in S_\alpha$ above the chart set
\begin{equation*}
        f_\alpha(y)=\sum_{\{i:\,2\partial\nu_i(x)=\xi_y\}}\nu_i(x)
                     \pmod\Gamma\,.
\end{equation*}
By~\eqref{eq:apartment} the sum has $m_\alpha$ terms. Thus $f_\alpha$ takes values in $\R/\Gamma$ and each local lift has differential $m_\alpha\re\lambda_\alpha$.

We claim that the sums agree on overlaps. For two choices of basis the multisets of values $\nu_i\bmod\Gamma$ agree at every point. Since $\Gamma$ is discrete and the functions are real analytic, outside a nowhere dense closed subset any two of these functions which agree modulo $\Gamma$ at a point agree modulo $\Gamma$ on a neighborhood of that point. Thus locally on this dense open set a single permutation identifies the functions modulo $\Gamma$ and hence also their differentials. It follows by continuity that the sums defining $f_\alpha$ agree everywhere.

It remains to represent generators of $H_1(\widetilde S_\alpha,\Z)$ by loops lying over $V$. Choose smooth simple closed curves avoiding the finitely many points over $C\setminus U$. By Lemma~\ref{lem:harmonic} the inverse image of $U\setminus V$ under the \'etale cover has Hausdorff dimension at most zero. Its projection to the transverse interval of a tubular neighborhood of each curve has measure zero. A small displacement in the normal direction therefore gives a loop lying over $V$. The increment of a lift of $f_\alpha$ along the resulting loop belongs to $\Gamma$, as desired.
\end{proof}

\subsection{A single branch}\label{sec:branch}
To prove sufficiency we first construct a microlocal sheaf on each analytic branch of the spectral curve. We will compute the monodromy of its microstalks on the punctured branch. As in Example~\ref{ex:sign}, the construction uses a filtration, now of a free module of rank equal to the degree of the branch.

\begin{lemma}\label{lem:branch}
Let $B$ be a reduced irreducible curve germ in $T^*C$ at a point over $x_0\in C$, finite of degree $n$ over $C$. On the conification of $B$ there is a microlocal sheaf over $\OO_k$ with ordinary microstalks free of rank one. The monodromy of the rank one local system of microstalks around the puncture of the normalization is $(-1)^{n-1}$.
\end{lemma}

\begin{proof}
Take a disk $\Delta$ about $x_0$ small enough that $B$ is \'etale over $\Delta^*=\Delta\setminus\{x_0\}$. Write $B_x$ for the fiber over $x$ and $H$ for the primitive of the Liouville form on the normalization vanishing over $x_0$. We construct a locally split filtration as in Definition~\ref{def:filtration} on $\Delta^*$, with constant underlying module $W=\OO_k^n$ and weights $\re H(y)$ for $y\in B_x$. If $n=1$, identify $B$ with $\Delta$. The constant sheaf on $\{t\ge\re H(x)\}$ extended by zero then has the required properties.

Suppose $n>1$ and choose a coordinate $x$ centered at $x_0$. Let $\widetilde T_B$ be the normalization of the reduced closure in $B\times_\Delta B$ of
\[
                 \{(y,z):y,z\in B_x,\ x\in\Delta^*,\ y\ne z\}.
\]
At each point of $\widetilde T_B$ above $x_0$ take a local parameter $s$ such that $x=s^e$, where $e$ is the ramification index. Write $y,z$ for the two points and $\xi_y=f_y\,dx$, $\xi_z=f_z\,dx$ for their covectors. Then $d(H(z)-H(y))=(f_z-f_y)\,dx$. The covectors agree at the center and are distinct elsewhere. Thus $H(z)-H(y)$ vanishes to a finite order $m>e$.

Parametrize a small circle by $x(u)=r e^{i(u+u_0)}$, $0\le u\le2\pi$, and continue the sheets along it. Since $H(z)-H(y)$ is $s^m$ times a unit, the derivative of a continuous argument of this difference with respect to $u$ tends uniformly to $m/e$ on the branch as $r\to0$. Hence, for sufficiently small radius,
\begin{equation}\label{eq:branchturn}
 \frac{d}{du}\arg\big(H(z)-H(y)\big)>1
 \qquad(y,z\in B_{x(u)},\ y\ne z)\,.
\end{equation}
Choose $u_0$ so that the real parts of the $H(y)$ at $u=0$ are pairwise distinct. The leading terms of the finitely many differences allow the same choice at every sufficiently small radius.

On the square $0\le u,v\le2\pi$ give each sheet $y$ the weight
\begin{equation*}
                 \re\big(e^{i(v-u)}H(y)\big),\qquad y\in B_{x(u)}\,.
\end{equation*}
On the diagonal these are the desired weights $\re H(y)$. We seek a locally split filtration along this diagonal whose flags at $(0,0)$ and $(2\pi,2\pi)$ agree. We construct it first along the path from $(0,0)$ to $(2\pi,2\pi)$ through $(2\pi,0)$.

Fix a basis $(e_y)_{y\in B_{x(0)}}$ of $W$. For $v=0$ use the decomposition into the lines $\OO_k e_y$, giving each line the weight of the continuation of $y$ along $x(u)$. Write $A,A'$ for the flags at $(0,0)$ and $(2\pi,0)$. Choose a full flag $D$ opposite to both, so that, with subscripts denoting ranks,
\begin{equation*}
 D_j\oplus A_{n-j}=D_j\oplus A'_{n-j}=W
 \qquad(0\le j\le n)\,.
\end{equation*}
Indeed, over $\kappa$ choose a vector outside the union of the reductions of $A_{n-1}$ and $A'_{n-1}$ and proceed by induction in the quotient by its span. Lift an adapted basis to $\OO_k$. The direct sum identities follow from their reductions by Nakayama's lemma.

For $u=2\pi$ each difference of weights has exactly one zero in $0<v<\pi$ and one in $\pi<v<2\pi$, both simple. Thus the order of the weights is reversed on each half of this edge.

For $0\le v\le\pi$ use the decomposition into the lines $A'_j\cap D_{n+1-j}$, indexed in decreasing order of weight at $v=0$. This gives the flag $D$ at $v=\pi$. For $\pi\le v\le2\pi$ use the analogous splitting of $D$ and $A$. The resulting flag at $v=2\pi$ is $A$.

Deform the path to the diagonal by moving $(2\pi,0)$ linearly to $(\pi,\pi)$ and joining it by straight segments to the two fixed endpoints. By~\eqref{eq:branchturn},
\begin{equation*}
              v-u+\arg\big(H(z)-H(y)\big)
\end{equation*}
is strictly increasing in each variable. Along each path the difference of the two weights vanishes precisely when this expression belongs to $\pi/2+\pi\Z$. Each such value is attained at most once, and the weights at either endpoint are pairwise distinct. Strict monotonicity gives a change of sign at each zero and ensures that exactly one zero persists nearby under the deformation. Lemma~\ref{lem:flag-family} therefore gives a locally split filtration along the diagonal with flag $A$ at both endpoints.

The weights at the initial angle remain pairwise distinct for all sufficiently small $r$. Applying the same lemma with $r$ varying in compact subintervals of this range gives compatible extensions by uniqueness. Since the endpoint flags agree, the filtration descends to the punctured disk.

At each point of $\widetilde T_B$ over $x_0$ choose a local parameter in which $H(z)-H(y)$ is a power of the parameter. The locus where the real parts agree consists of finitely many rays in this parameter. Their images for all branches divide $\Delta^*$ into sectors on each of which the flag is constant.

Set $F_{x_0}^{>t}=W$ for $t<0$ and $F_{x_0}^{>t}=0$ for $t\ge0$. On $\Delta\times\R$ let $\cF$ be the subsheaf of the constant sheaf with fiber $W$ consisting of locally constant sections taking values in $F_x^{>t}$ at $(x,t)$. Its stalk there is $F_x^{>t}$, by local splitting on $\Delta^*$ and continuity of the weights at $x_0$. Over $\Delta^*$ the sheaf $\cF[1]$ is locally the direct sum of the shifted constant sheaves on $\{t<\re H(y)\}$ extended by zero, one for each sheet. Thus its microstalks are the graded lines of the filtration.

To check the microsupport over $x_0$, subtract from the weights a real linear function with differential $\re\xi_0$, where $(x_0,\xi_0)$ is the point of $B$ over $x_0$. The differentials of the resulting weights tend to zero. For every $\eps>0$ the cone criterion used in the proof of Proposition~\ref{prop:flags} therefore gives $|\eta|\le\eps\tau$ for every covector $\eta+\tau\,dt$ in the microsupport over $x_0$. Restoring the linear function leaves only the prescribed positive ray outside the zero section.

Let $\sigma$ be the permutation of $B_{x(0)}$ induced by our positively oriented circle. Choose a generator of each graded line there and write $a_y\in\OO_k^\times$ for the scalar of parallel transport from $y$ to $\sigma(y)$ in these generators. In order of decreasing weight the tensor product of these lines is canonically $\det W$. When the order changes, a common splitting shows that the two identifications with $\det W$ differ by the sign of the permutation. Since $W$ is constant,
\begin{equation*}
                  1=\operatorname{sgn}(\sigma)\prod_{y\in B_{x(0)}}a_y\,.
\end{equation*}
Since $\sigma$ is an $n$-cycle, the product is the holonomy around the puncture of the normalization and equals $(-1)^{n-1}$.
\end{proof}

\subsection{Gluing on the normalization}
\begin{lemma}\label{lem:one-component}
Let $S\subset T^*C$ be a reduced irreducible spectral curve. If the real periods of $\lambda$ on its normalization belong to $\Gamma$, then $[S]$ is the spectral cycle of an absolutely irreducible $k$-local system on $C$.
\end{lemma}

\begin{proof}
Let $U$ be the ordinary locus for $Y=[S]$, let $\pi\colon\widetilde S\to C$ be the normalized cover and write $R=\widetilde S\setminus\pi^{-1}(U)$. We identify $\widetilde S\setminus R$ with $S^\circ$ and use $\lambda$ also for the pullback of the Liouville form to $\widetilde S$. For each $a\in R$ let $n_a$ be the ramification index of $\pi$ at $a$ and $m_a$ a positive meridian about $a$. There is a rank one $k$-local system $L$ on $\widetilde S\setminus R$ with
\begin{equation*}
 \Hol_L(m_a)=(-1)^{n_a-1},\qquad v(\Hol_L(\gamma))=\re\int_\gamma\lambda
\end{equation*}
for all $a\in R$ and all closed paths $\gamma$ in $\widetilde S\setminus R$. Indeed, by Riemann--Hurwitz the sum of the $n_a-1$ is even. Thus the signs satisfy the relation among the meridians in homology. The period hypothesis lets us prescribe the valuations on lifts of a basis of $H_1(\widetilde S,\Z)$.

Over $U$ each group of sheets in Definition~\ref{def:splittings} is a singleton. Thus $L$ determines an object of $\mathcal P(S^\circ;k)$ by Proposition~\ref{prop:flags}. At each point of $S$ over $C\setminus U$, take the direct sum over its analytic branches of the germs in Lemma~\ref{lem:branch}, extended to $k$. On each punctured branch the local system of microstalks is isomorphic to the restriction of $L$ by the formula for $\Hol_L(m_a)$. Choose these isomorphisms to glue the germs to the sheaf on $S^\circ$ corresponding to $L$. Denote the resulting microlocal sheaf by $M$.

Write $M_F$ for the extension of $M$ to $F$. As in Lemma~\ref{lem:integral-form}, choose a rank one $F$-local system $P$ on $S$ with $v\circ\Hol_P=I_Y$, where $I_Y$ is given by~\eqref{eq:period}. The local system of microstalks of $M_F\otimes P^{-1}$ on $S^\circ$ has monodromy in $\OO_F^\times$, hence admits a parallel lattice. Trivialize $P$ near each point over $C\setminus U$. On each punctured disk in the normalization the chosen lattice differs by a scalar from the lattice of Lemma~\ref{lem:branch}. Rescaling the entire integral germ on that branch by this scalar gives the required gluing. The rescalings are independent because the germ is a direct sum over the branches.

Thus $M_F$ satisfies condition~(2) of Theorem~\ref{thm:fiber}. Choose $\theta\in\Theta_Y$. We claim that $\mathrm{NA}_\theta(M_F)$ descends to $k$. Indeed, its fiber at a general base point is the sum of the given lines after scalar extension. By the construction in Proposition~\ref{prop:continue}, each finite product computing parallel transport uses only compositions, inverses, sums and projections onto direct summands defined over $k$. Their limits are defined over $k$ by completeness.

Finally $M_F$ is simple. Indeed, the rank one local system $L_F$ on the connected curve $\widetilde S\setminus R$ is simple, so the assertion follows from Lemma~\ref{lem:subobjects}. The correspondence on subobjects in Proposition~\ref{prop:inverse} proves irreducibility over $F$, hence absolute irreducibility over $k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classical}]
Necessity is Lemma~\ref{lem:period-obstruction}. Conversely assume~\eqref{eq:classical} and fix a component $S_\alpha$ of multiplicity $m=m_\alpha$. Adjoin to $k$ an $m$th root in $F$ of a uniformizer of $k$ to obtain a totally ramified extension $k'/k$ of degree $m$. As $v(k'^\times)=m^{-1}\Gamma$, Lemma~\ref{lem:one-component} realizes $[S_\alpha]$ over $k'$.

Restrict scalars to $k$. Over $F$ we obtain the sum of the $m$ conjugate local systems, each of spectral cycle $[S_\alpha]$ since every $k$-embedding of $k'$ preserves the valuation. This gives a semisimple local system of spectral cycle $m[S_\alpha]$. Take the direct sum over $\alpha$.
\end{proof}

\section{The image of the Hitchin map}\label{sec:comparison}

We return to the compact K\"ahler manifold $X$ and the field $K$ of Theorem~\ref{thm:hitchin}. Give $\widetilde X$ the pullback of a fixed K\"ahler metric on $X$. We will show that the coefficients of the spectral polynomial commute with passage to an ultralimit of harmonic maps. This will allow us to prove continuity and to compare the images at different places of $\Q$.

\subsection{An energy estimate}\label{sec:energy}

To recover the roots in~\eqref{eq:apartment} we estimate the directional derivatives of each apartment coordinate.
\begin{definition}\label{def:vector-distance}
Let $V$ be an $r$-dimensional vector space over a field $F$ as in~\S\ref{sec:metrics}. For two additive norms~$\nu,\nu'$ on~$V$, let~$(e_i)$ be a common orthogonal basis. The \emph{vector distance} from~$\nu$ to~$\nu'$ is the decreasing rearrangement of~$(\nu'(e_i)-\nu(e_i))_i$.
\end{definition}

In the induced exterior basis we see that the sum of the first $j$ entries is $d_j(\nu,\nu')$ of~\eqref{eq:exterior}. Thus the vector distance is intrinsic. Its Euclidean length is the building distance.

Fix $F$ as in~\S\ref{sec:metrics}. Let $u$ be a Lipschitz map from a Riemannian manifold $B$ to the enlarged building of $\GL_r(F)$. For a unit tangent vector $w\in T_x^1B$ put
\begin{equation*}
 |\mathrm du(w)|=\lim_{t\downarrow0}
 \frac{d(u(x),u(\exp_x(tw)))}{t},\qquad
 E_B(u)=\int_{T^1B}|\mathrm du(w)|^2\,dw,
\end{equation*}
where $dw$ is Riemannian volume on $B$ times the rotation-invariant probability measure on each unit sphere. The metric speed exists almost everywhere. We omit the subscript $B$ when the domain is clear.

Where $u$ locally takes values in an apartment, let $a_u(w)$ be the decreasing rearrangement of the directional derivatives of its apartment coordinates along $w$. Equivalently, replace $d$ in the preceding limit by the vector distance. In particular $|a_u(w)|=|\mathrm du(w)|$ wherever these derivatives exist.

\begin{lemma}\label{lem:energy}
Let $u,u'$ be Lipschitz maps from a ball $B$ to the enlarged building of $\GL_r(F)$ with the same boundary values. Suppose $u$ minimizes energy with those boundary values. If both maps locally take values in apartments almost everywhere on an open subset $V$ of the ball, then
\begin{equation}\label{eq:energy}
                 \int_{T^1V}|a_u-a_{u'}|^2\leq 2\big(E(u')-E(u)\big)\,.
\end{equation}
The same estimate holds for equivariant maps from $\widetilde X$ for the same representation of $\pi_1(X)$ if $u$ minimizes energy among such maps and $V$ is invariant. In this case both the energies and the integral are taken on the quotient.
\end{lemma}

\begin{proof}
Let $\nu_t,\nu'_t$ be two geodesics, $0\le t\le1$. For every $j$ the sum $d_j(\nu_t,\nu'_t)$ of the first $j$ entries of the vector distance is convex in $t$. Indeed, choose an apartment for each geodesic. The formula in terms of minors in the proof of Lemma~\ref{lem:independence} expresses $d_j$ as a maximum of affine functions. For $j=r$ it is affine by the determinant formula.

Thus each initial partial sum of the vector distance at $t=1/2$ is at most the corresponding partial sum of the average of the two endpoint vector distances, with equality for the total sum. The squared Euclidean norm of the vector distance at the midpoint is therefore at most that of this average, by the majorization inequality. Apply this inequality to the geodesics from $u$ to $u'$ at the two ends of a short segment in direction $w$. Dividing by the squared length of the segment and passing to the limit bounds the squared speed of the midpoint map by $|(a_u(w)+a_{u'}(w))/2|^2$ on $V$.

On the complement of $V$ use convexity of distance. We obtain the upper bound
\begin{equation*}
              \tfrac12(E(u)+E(u'))-\tfrac14\int_{T^1V}|a_u-a_{u'}|^2
\end{equation*}
for the energy of the midpoint map. Its energy is at least $E(u)$.
\end{proof}

\subsection{Limits of harmonic metrics}\label{sec:limits}
Fix a nonprincipal ultrafilter $\omega$ on the positive integers. We write $a_i\to_\omega a$ or $\lim_\omega a_i=a$ if $\{i:a_i\in U\}\in\omega$ for every neighborhood $U$ of $a$.

For pointed metric spaces $(Z_i,d_i,o_i)$ and numbers $T_i>0$, we take the pointed ultralimit after dividing distances by $T_i$. Its points are sequences $z_i\in Z_i$ with $d_i(z_i,o_i)/T_i$ bounded, modulo distance zero for the pseudometric
\begin{equation*}
 d_\omega((z_i),(z'_i))=\lim_\omega T_i^{-1}d_i(z_i,z'_i).
\end{equation*}
When $u_i\colon\widetilde X\to Z_i$ have locally uniform Lipschitz bounds in the rescaled metrics and $o_i=u_i(x_0)$, the limit map sends $x$ to $[u_i(x)]$.

In Lemma~\ref{lem:compact} the limiting representation will have coefficients in the following field.

\begin{definition}\label{def:limitfield}
Take non-archimedean fields $(F_i,|\cdot|_i)$, or take $F_i=\C$ with the usual absolute value and $T_i\to\infty$. The \emph{limit field} $F_\omega$ consists of the sequences $a_i\in F_i$ for which
\begin{equation*}
                    |[a_i]|_\omega=\lim_\omega |a_i|_i^{1/T_i}
\end{equation*}
is finite, modulo those for which it is zero. Addition and multiplication are termwise.
\end{definition}

\begin{lemma}\label{lem:limitfield}
For $F_i$ as in~\S\ref{sec:metrics}, or for $F_i=\C$ and $T_i\to\infty$, the field $F_\omega$ is algebraically closed and spherically complete, with value group $\R$.
\end{lemma}

\begin{proof}
The function $|\cdot|_\omega$ is multiplicative and satisfies the ultrametric inequality, since in the complex case $2^{1/T_i}\to1$. If its value is positive, invert $a_i$ on a set in $\omega$ where $|a_i|_i^{1/T_i}$ is bounded below by a positive constant, and put zero elsewhere. This gives the inverse in $F_\omega$.

For $t\in\R$ choose $a_i$ with $|a_i|_i=e^{-T_i t}$. Then $v([a_i])=t$. Lifting the coefficients of a monic polynomial and choosing a root in each $F_i$ gives a root in $F_\omega$, since the root bound keeps the rescaled absolute values bounded.

Every totally ordered family of closed balls contains a countable subfamily with the same intersection, since the radii are real. Write this subfamily as a decreasing sequence of closed balls with centers $b_j=[b_{j,i}]$ and radii $r_j$. For each $m$ the inequalities
\begin{equation*}
         |b_{m,i}-b_{j,i}|_i^{1/T_i}\le r_j+1/m\qquad (j\le m)
\end{equation*}
hold on a set in $\omega$. For each $i$ take the largest $m=m(i)\le i$ for which they hold, using $m=1$ if necessary. Then $m(i)\to_\omega\infty$ and $[b_{m(i),i}]$ belongs to every ball.
\end{proof}

For now assume that the $F_i$ satisfy the hypotheses of~\S\ref{sec:metrics}.

\begin{lemma}\label{lem:compact}
Let $u_i$ be harmonic maps from $\widetilde X$ to the enlarged buildings of $\GL_r(F_i)$, equivariant for representations $\rho_i\colon\pi_1(X)\to\GL_r(F_i)$. Write $b_{i,j}$ for the coefficient of $T^{r-j}$ in the spectral polynomial of $u_i$. Suppose the $u_i$ are locally uniformly Lipschitz after dividing distances in the target by $T_i$. Fix $x_0\in\widetilde X$. The ultralimit with base points $u_i(x_0)$ is isometric to the enlarged building of $\GL_r(F_\omega)$. The limit map is harmonic and equivariant for a representation over $F_\omega$. Its $j$th spectral coefficient is $\lim_\omega T_i^{-j}b_{i,j}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:limitfield}, every norm on $F_\omega^r$ has an orthonormal basis, as does every norm on $F_i^r$ by the hypotheses on $F_i$. Choose such bases for the norms $u_i(x_0)$, thereby identifying them with the standard norms $\nu_i^0((a_j))=\min_j v_i(a_j)$ on $F_i^r$, where $v_i=-\log|\cdot|_i$. Write $\nu_\omega^0$ for the standard norm on $F_\omega^r$. The identification of the pointed limit with the building over $F_\omega$ is given by
\begin{equation*}
 [g_i\nu_i^0]\longmapsto [g_i]\nu_\omega^0,\qquad
 (g\nu)(v)=\nu(g^{-1}v),
\end{equation*}
where $[g_i]$ denotes the matrix of classes of the entries.

Indeed, if $g_i\nu_i^0$ is at bounded rescaled distance from $\nu_i^0$, both $\|g_i\|^{1/T_i}$ and $\|g_i^{-1}\|^{1/T_i}$ are bounded in the operator norms for $\nu_i^0$. The sequences $g_i,g_i^{-1}$ therefore give inverse matrices over $F_\omega$. Conversely, lift the entries of any invertible matrix over $F_\omega$. The determinant formula for the inverse gives the required bounds on a set in $\omega$. Elsewhere we may take $g_i=1$.

By~\eqref{eq:exterior} the partial sums of the vector distance are logarithms of maxima of absolute values of minors of the change of basis matrix. Hence the scaled vector distances converge along $\omega$ to the vector distance over $F_\omega$. This proves that the map is well defined and isometric. For each $\gamma\in\pi_1(X)$ the Lipschitz bound controls the rescaled displacement of the base point by $\rho_i(\gamma)$. Thus $\gamma\mapsto[\rho_i(\gamma)]$ defines a representation over $F_\omega$ for which the limit map $u$ is equivariant.

Harmonicity follows from the compactness theorem of Korevaar and Schoen~\cite[1997, Proposition~3.7 and Theorem~3.11]{KS}. To apply the sequential form of the theorem, fix a countable dense subset of $\widetilde X$. Starting from its image under each $u_i$, successively adjoin the points at rational parameters on the geodesic segments between pairs of points obtained at the preceding stage. Choose a single subsequence along which all the resulting pairwise distances converge to their ultralimits.

Equicontinuity gives locally uniform convergence of the rescaled distances between $u_i(x)$ and $u_i(y)$ to $d_\omega(u(x),u(y))$ on this subsequence. On each relatively compact ball the common Lipschitz bound gives an $O(\eps)$ bound for the energy within distance $\eps$ of the boundary, uniformly in $i$. The theorem gives harmonicity in the closed convex hull of the image, which suffices by projection.

We next prove convergence of the energies on a ball $B$ with closure in a regular chart of $u$. From now on we use the rescaled distances $d_i/T_i$ and the corresponding energies $E_B(u_i)$, with the original energies divided by $T_i^2$. Choose a basis defining the apartment of this chart and lift it to bases of the $F_i^r$. Let $w_i$ have the same coordinates in the rescaled apartments as $u$ does in its apartment. By the preceding identification $[w_i(x)]=u(x)$ for each $x\in\overline B$. Thus by equicontinuity
\begin{equation*}
        \delta_i=\sup_{x\in\overline B}T_i^{-1}d_i(u_i(x),w_i(x))\longrightarrow_\omega 0\,.
\end{equation*}
The nearest point projections of $u_i$ to the lifted apartments therefore converge uniformly along $\omega$ to $u$ in these coordinates. Lower semicontinuity of Euclidean Dirichlet energy gives
\begin{equation*}
                          E_B(u)\leq\lim_\omega E_B(u_i)\,.
\end{equation*}

For the opposite inequality use $w_i$ as a competitor, interpolating geodesically to $u_i$ within distance $\eps$ of $\partial B$. There the Lipschitz constant is $O(1)+O(\delta_i/\eps)$. For fixed $\eps$ the limiting energy of the interpolation is therefore $O(\eps)$. Minimality gives $\lim_\omega E_B(u_i)=E_B(u)$ on letting $\eps\to0$.

Apply~\eqref{eq:energy} to the same competitor. On each ball $B'$ relatively compact in $B$ the competitor agrees with $w_i$ for small $\eps$. Letting $\eps\to0$ gives, with $a_{u_i}$ computed in the rescaled apartments,
\begin{equation*}
          \lim_\omega\int_{T^1B'}|a_{u_i}-a_u|^2=0\,.
\end{equation*}
By the uniform derivative bound, the elementary symmetric functions converge in $L^2$ as well.

To recover the holomorphic coefficients, let $\xi_1,\ldots,\xi_r$ denote the roots in~\eqref{eq:apartment}, divided by $T_i$ for $u_i$. The entries of $a_u(w)$, respectively $a_{u_i}(w)$ in the rescaled metric, are the real parts of the $\xi_k(w)$, in decreasing order. Replace $w$ by $e^{it}w$ in its complex line. The Fourier coefficient of $e^{ijt}$ in the $j$th elementary symmetric function of the numbers $\re(e^{it}\xi_k(w))$ is $2^{-j}$ times the same symmetric function of the $\xi_k(w)$. It follows that $T_i^{-j}b_{i,j}$ evaluated on unit vectors converges in $L^2(T^1B')$ to the corresponding coefficient for $u$. This $L^2$ norm is a norm on $H^0(X,\Sym^j\Omega_X^1)$ by polarization and analytic continuation. The space is finite dimensional, proving the assertion.
\end{proof}

\subsection{Continuity and properness}\label{sec:proper}
Fix norms on the spaces $H^0(X,\Sym^j\Omega_X^1)$. For $b=(b_1,\ldots,b_r)\in\A(X,r)$ put
\begin{equation*}
                 N(b)=\max_{1\leq j\leq r}\|b_j\|^{1/j}\,.
\end{equation*}

\begin{lemma}\label{lem:root-bound}
There is a constant $A$, depending only on $X$, its metric, $r$ and the chosen norms, such that every harmonic metric with characteristic coefficients $b$ has Lipschitz constant at most $A N(b)$ on $\widetilde X$.
\end{lemma}

\begin{proof}
For a unit tangent vector $w$ we have $|b_j(w)|\le C N(b)^j$. The usual bound for the roots of a monic polynomial gives $|\xi_i(w)|\le C' N(b)$ for each root in~\eqref{eq:apartment}. This bounds the derivative on the regular locus. The distance to any fixed point of the building thus has gradient bounded almost everywhere by a constant times $N(b)$, proving the assertion.
\end{proof}

\begin{lemma}\label{lem:unit-spectrum}
Let $F$ be as in~\S\ref{sec:metrics} and suppose $\rho\colon\pi_1(X)\to\GL_r(F)$ admits a harmonic metric. If every eigenvalue of $\rho(\gamma)$ has absolute value one for every $\gamma\in\pi_1(X)$, then the spectral polynomial is $T^r$.
\end{lemma}

\begin{proof}
Let $\tau$ be a simple constituent of $\rho$ of dimension $m$. By Burnside's theorem there are elements $\gamma_j$ such that the $\tau(\gamma_j)$ form a basis of the full matrix algebra. For every $\gamma$, the pairings
\begin{equation*}
               \tr\big(\tau(\gamma)\tau(\gamma_j)\big)
                     =\tr\big(\tau(\gamma\gamma_j)\big)
\end{equation*}
belong to $\OO_F$, since the eigenvalues of $\tau(\gamma\gamma_j)$ have absolute value one. The trace pairing on the matrix algebra is nondegenerate in every characteristic. Expressing $\tau(\gamma)$ in the dual basis gives a uniform bound for its entries.

Thus the semisimplification has a bounded orbit and fixes a point in the complete $\mathrm{CAT}(0)$ building. The constant map has energy zero. Apply Lemma~\ref{lem:ss}.
\end{proof}

\begin{proposition}\label{prop:proper}
The map $h_K^{\an}\colon\MB(X,r)_K^{\an}\to\A(X,r)$ is continuous and proper.
\end{proposition}

\begin{proof}
By Poineau's theorem~\cite[Th\'eor\`eme~5.3]{Poi} it suffices for continuity to consider a sequence $z_i\to z$. Write $b_i=h_K^{\an}(z_i)$ and $N_i=N(b_i)$. As in Definition~\ref{def:hitchin}, represent $z_i$ by a semisimple representation $\rho_i$ over an extension $F_i$ of $\cH(z_i)$ satisfying the hypotheses of~\S\ref{sec:metrics}. Choose a harmonic metric on each $\rho_i$.

Suppose first that $N_i$ is unbounded. Passing to a subsequence, assume $N_i\to\infty$. Divide distances by $N_i$. By Lemmas~\ref{lem:root-bound} and~\ref{lem:compact} the limiting harmonic metric has coefficients $b$ with $N(b)=1$.

For each $\gamma\in\pi_1(X)$ the coefficients of the characteristic polynomial of $\rho(\gamma)$ are regular functions of $[\rho]$ on the character variety. For any such function $f$, the values $|f(z_i)|$ are bounded, so $\limsup_i |f(z_i)|^{1/N_i}\le1$. In the limit representation the matrix of $\gamma$ therefore has integral characteristic polynomial. Applying this also to $\gamma^{-1}$ shows that all its eigenvalues have absolute value one. Lemma~\ref{lem:unit-spectrum} gives $b=0$, a contradiction.

Now $N_i$ is bounded. Apply Lemma~\ref{lem:compact} to any convergent subsequence of the $b_i$ with $T_i=1$. Each regular function on the character variety has the same absolute value at the limit representation as at $z$. Hence $F_\omega$ contains an isometric copy of $\cH(z)$. By Lemmas~\ref{lem:ss} and~\ref{lem:independence} the limiting coefficients are $h_K^{\an}(z)$. This identifies every cluster point of the bounded sequence $(b_i)$.

Let $Q\subset\A(X,r)$ be compact. By Lemma~\ref{lem:root-bound} the harmonic maps with coefficients in $Q$ have uniformly bounded Lipschitz constants. Integration along fixed loops bounds the displacements of a finite set of generators. In an orthonormal basis at the base point the entries of their matrices and inverses are therefore uniformly bounded.

Intersect the analytified representation scheme with a closed Berkovich polydisc given by these bounds on the entries of the generators and their inverses. This intersection is compact, so its image under the quotient map to $\MB(X,r)_K^{\an}$ is compact. By construction the image contains $(h_K^{\an})^{-1}(Q)$, which is closed by continuity.
\end{proof}

\subsection{Dilation on each component}\label{sec:componentimage}
\begin{proposition}\label{prop:component-image}
Let $Z$ be a geometrically irreducible component of $\MB(X,r)_K$ or of a fiber of the determinant over a character of finite order. Then $h_K^{\an}(Z^{\an})$ is stable under $D_s$ for every $s>0$.
\end{proposition}

\begin{proof}
Lift a point of $Z^{\an}$ to a point $z\in Z(F)$ by extending its completed residue field as in~\S\ref{sec:harmonic}. Suppose first that $z$ belongs to no other component. Apply Proposition~\ref{prop:dilation} to a semisimple representative of $z$ to obtain representations $\rho_s$ for $s>0$. The image in the character variety of the irreducible component of the representation scheme containing all the $\rho_s$ is irreducible and contains $z$. In the case of fixed determinant take the component in the corresponding fiber. It lies in $Z_F$, and $h_F([\rho_s])=D_s h_F(z)$.

By Lemma~\ref{lem:valueddensity} the points of $Z(F)$ lying on no other component are dense in $Z(F)$, since $F$ is nontrivially valued. Proposition~\ref{prop:proper} gives continuity of $h_F^{\an}$ and closedness of $h_F^{\an}(Z_F^{\an})$. The assertion follows for every $z$ by density and then over $K$ by restriction of seminorms.
\end{proof}

\subsection{Comparison with the complex Hitchin image}
Fix a prime $p$. With the trivial absolute value on $\Q$ and $|p|=p^{-1}$ on $\Q_p$, put
\begin{equation*}
 B_0=\operatorname{im}h_\Q^{\an},\qquad
 B_p=\operatorname{im}h_{\Q_p}^{\an},\qquad
 B_\infty=\operatorname{im}h_{\Dol}.
\end{equation*}

\begin{proposition}\label{prop:places}
For every prime $p$ we have
\begin{equation}\label{eq:limits}
                         B_p=B_0=B_\infty\,.
\end{equation}
\end{proposition}

The image $B_p$ is closed by Proposition~\ref{prop:proper}. To see that it is stable under $D_s$ for $s>0$, lift an analytic point to a semisimple representation over a field $F$ as in~\S\ref{sec:metrics}, apply Proposition~\ref{prop:dilation} and restrict the resulting seminorm to the coordinate ring over $\Q_p$.

Recall that a \emph{harmonic bundle} is a Higgs bundle $(E,\phi)$ with a Hermitian metric $h$ for which $\nabla_h+\phi+\phi^{*h}$ is flat. Here $\nabla_h$ is the Chern connection and $\phi^{*h}$ is the adjoint of $\phi$.

The image $B_\infty$ is stable under $D_s$ by scaling the Higgs field. To prove closedness, let $b_i\in B_\infty$ converge to $b$. By the non-abelian Hodge correspondence for compact K\"ahler manifolds~\cite[Theorem~1 and Corollary~1.3]{Sim92}, choose harmonic bundles with Higgs fields $\phi_i$ such that $\det(T-\phi_i)$ has coefficients $b_i$. By Simpson's compactness theorem~\cite[Lemma~2.8]{Sim92}, after passage to a subsequence and unitary identifications, the $\phi_i$ converge in $L^r$ to the Higgs field of a harmonic bundle. By H\"older's inequality the characteristic coefficients converge in $L^1$ to those of the limit. Thus $b\in B_\infty$.

We specify the normalization for complex local systems. A decomposition of $\C^r$ into lines defines a flat in the symmetric space of Hermitian norms, consisting of norms making these lines orthogonal. Give this flat the Euclidean metric in the coordinates $-\log\|e_j\|$, for a fixed generator $e_j$ of each line. These metrics agree on intersections and give the invariant metric we use.

In a flat trivialization of a harmonic bundle on $\widetilde X$, the metric $h$ gives an equivariant map to this symmetric space. In the above coordinates its differential is represented by the Hermitian endomorphism-valued form $\phi+\phi^{*h}$. Indeed, for a nonzero flat section $s$,
\begin{equation*}
 \mathrm d(-\log\|s\|_h)=
 \frac{\langle(\phi+\phi^{*h})s,s\rangle_h}{\|s\|_h^2}.
\end{equation*}
Thus twice the $(1,0)$ part of the differential is $2\phi$. In comparing with~\eqref{eq:apartment}, the characteristic coefficients of the harmonic metric will mean those of $\det(T-2\phi)$.

\subsection{Limits of Hermitian metrics}
To compare $B_\infty$ with $B_0$ we need the analogue of Lemma~\ref{lem:compact} for maps to the symmetric space of Hermitian norms.

\begin{lemma}\label{lem:archlimit}
Let $u_n$ be the equivariant maps from $\widetilde X$ to the symmetric space of Hermitian norms associated to rank $r$ harmonic bundles on $X$ with Higgs fields $\phi_n$. Suppose the $u_n$ are locally uniformly Lipschitz after division of distances by $n$. Take $u_n(x_0)$ as base points for a fixed $x_0\in\widetilde X$. The pointed ultralimit of the rescaled symmetric spaces is the enlarged building of $\GL_r(F_\omega)$ for $F_\omega$ as in Definition~\ref{def:limitfield} with $F_n=\C$ and $T_n=n$. This field is trivially valued on $\Q$. The limit map is equivariant and harmonic with spectral polynomial
\begin{equation*}
                      \lim_\omega\det(T-2\phi_n/n)\,,
\end{equation*}
where the limit is taken coefficientwise.
\end{lemma}

\begin{proof}
All limits in this proof are taken along $\omega$. Write $\rho_n$ for the monodromy representation in a basis orthonormal at $u_n(x_0)$. As in Lemma~\ref{lem:compact}, the rescaled displacement bound for each $\gamma\in\pi_1(X)$ gives a limit representation $\gamma\mapsto[\rho_n(\gamma)]$ over $F_\omega$.

Every nonzero rational number has limiting absolute value one. In a basis orthogonal for two Hermitian norms, the decreasingly ordered differences of their negative logarithms define the vector distance as in Definition~\ref{def:vector-distance}. The partial sums are again given by~\eqref{eq:exterior}. On each exterior power the operator norm differs from the largest absolute value of a minor by factors bounded in terms of $r$ alone. After dividing logarithms by $n$, the difference tends to zero. By Lemma~\ref{lem:limitfield} every norm on $F_\omega^r$ admits an orthonormal basis. The change of basis argument of Lemma~\ref{lem:compact} identifies the pointed limit with the enlarged building of $\GL_r(F_\omega)$, preserving vector distances. The compactness argument of that lemma applies to the rescaled symmetric spaces as well, since they are complete $\mathrm{CAT}(0)$ spaces. Thus the limit map is harmonic.

Let $u$ be the limit map. Take a ball $B\subset\widetilde X$ projecting injectively to $X$, with closure in a regular chart for $u$. Lift a basis of its apartment to bases defining flats in the symmetric spaces. In each rescaled flat take the map $w_n$ with the same coordinates as $u$ and interpolate near the boundary as in Lemma~\ref{lem:compact}. In the rescaled metrics this gives
\begin{equation*}
                         \lim_\omega E_B(u_n)\le E_B(u)\,.
\end{equation*}

Order the lines $L_{n,1},\ldots,L_{n,r}$ of each lifted flat and put $V_{n,j}=\bigoplus_{k\le j}L_{n,k}$. Given any Hermitian norm, equip $L_{n,j}\simeq V_{n,j}/V_{n,j-1}$ with the quotient norm and take the orthogonal sum of these norms. This defines the Iwasawa projection $\pr_n$ to the flat. In an orthonormal basis adapted to the flag its differential takes a Hermitian endomorphism to its diagonal. Indeed, for a tangent vector represented by the Hermitian matrix $(a_{ij})$, the derivative of the negative logarithm of the norm on the determinant of the $j$-dimensional subspace is $\sum_{i=1}^j a_{ii}$. Taking successive differences gives the formula. In particular $\pr_n$ is $1$-Lipschitz.

By equicontinuity, the rescaled distance from $u_n$ to $w_n$ tends to zero uniformly on $\overline B$ along $\omega$. As $\pr_n$ fixes that flat, the projections converge uniformly to $u$ in flat coordinates. Lower semicontinuity now gives
\begin{equation*}
                 E_B(u)\leq\lim_\omega E_B(\pr_n u_n)
                 \leq\lim_\omega E_B(u_n)\leq E_B(u)\,.
\end{equation*}
In rescaled flat coordinates $d(\pr_n u_n)$ therefore converges strongly in $L^2$ to $du$, since it converges weakly and the norms converge. In orthonormal frames adapted to the flags we have
\begin{equation*}
 E_B(u_n)-E_B(\pr_n u_n)
   =\int_{T^1B}\sum_{i\ne j}\big|n^{-1}du_n(w)_{ij}\big|^2\,dw\,,
\end{equation*}
where $du_n$ on the right is computed in the original metric. The average of $|\eta(w)|^2$ over the unit sphere is $|\eta|^2/\dim_\R X$ for any one-form $\eta$. Hence the off-diagonal entries of $n^{-1}du_n$ tend to zero in $L^2(B)$.

Taking twice the $(1,0)$ part, we obtain $L^2(B)$ convergence of $2\phi_n/n$ in these frames to the diagonal matrix of the forms~\eqref{eq:apartment} for $u$. Since the rescaled derivatives are uniformly bounded, the coefficients of $\det(T-2\phi_n/n)$ converge in $L^2(B)$ to those of $u$. By analytic continuation the $L^2(B)$ norm is a norm on each finite-dimensional space $H^0(X,\Sym^j\Omega_X^1)$. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:to-trivial}
We have $B_p\cup B_\infty\subseteq B_0$.
\end{lemma}

\begin{proof}
Given $b\in B_p$, use stability under dilation to choose harmonic metrics with coefficient vectors $D_n b$ over extensions $F_n/\Q_p$ as in~\S\ref{sec:metrics}. After dividing distances by $n$ we have a common Lipschitz bound by Lemma~\ref{lem:root-bound}, since $N(D_n b)=nN(b)$. With $T_n=n$ the field of Definition~\ref{def:limitfield} is trivially valued on $\Q$, and Lemma~\ref{lem:compact} gives a harmonic metric with coefficients $b$. Semisimplifying by Lemma~\ref{lem:ss} gives $b\in B_0$.

Given $b\in B_\infty$, choose a polystable Higgs bundle $(E,\phi)$ with coefficients $b$ and vanishing rational Chern classes. Let $u_n$ be the equivariant harmonic map associated to $(E,n\phi/2)$. We claim that $|du_n|=O(n)$.

Cover $X$ by finitely many coordinate polydisks relatively compact in larger ones. For each point of a smaller polydisk, take coordinate disks of fixed radius centered at that point and contained in the larger polydisk. The harmonic bundle equations pull back to each disk. Write the restriction of $n\phi/2$ as $A_n\,dz$. Since $\phi$ is fixed, the eigenvalues of $A_n$ are uniformly $O(n)$ on the disk. Mochizuki's estimate~\cite[Proposition~2.1]{Moc} gives the same bound for the norm of $A_n$ in the harmonic metric at the center. This bounds $du_n$ in every coordinate direction.

Lemma~\ref{lem:archlimit} gives a harmonic map with spectral polynomial $\det(T-\phi)$ over a field trivially valued on $\Q$. Semisimplifying by Lemma~\ref{lem:ss} gives $b\in B_0$.
\end{proof}

\subsection{Approximation over the trivial valuation}
For the reverse inclusions we approximate a valuation trivial on $\Q$ by rescalings of a fixed absolute value.

\begin{lemma}\label{lem:transfer}
Let $L$ be a finitely generated field over $\Q$ with a real valuation $v$ trivial on $\Q^\times$. Let $A\subset L$ be a finitely generated $\Q$-subalgebra and $E\subset A\setminus\{0\}$ finite. For $K'=\C$ or $\overline{\Q}_p$ there exist $\Q$-algebra homomorphisms $s_n\colon A\to K'$ such that for every $f\in E$ the numbers $f_n=s_n(f)$ are nonzero and satisfy
\[
                              -\frac1n\log|f_n|\longrightarrow v(f).
\]
\end{lemma}

\begin{proof}
Enlarge $E$ to include a finite set of nonzero generators of $A$ over $\Q$. Choose a smooth proper model of $L$ over $\Q$ on which the zeros and poles of all $f\in E$ are supported on a simple normal crossings divisor~\cite{BM}. By properness $v$ has a center on the model. Near the center write
\begin{equation*}
                    f=u_f\prod_D t_D^{\operatorname{ord}_D(f)}\,,
\end{equation*}
where $u_f$ is a unit and $t_D$ is a local equation for a component $D$ through the center. Thus $v(u_f)=0$ and $v(t_D)>0$. In this neighborhood choose a closed point lying on precisely the components through the center. After a finite extension of $\Q$ the point is rational and the $t_D$ extend to a system of \'etale parameters there.

Embed this number field in $\C$ or a finite extension of $\Q_p$. Fix the remaining parameters and approach the chosen point with $-n^{-1}\log|t_D|\to v(t_D)$ for all $D$, using suitable powers of a uniformizer at the finite place. The inverse function theorem lifts the parameters to points of the model for all large $n$. The log absolute values of the units stay bounded. Every generator of $A$ is regular at the resulting points. Evaluation there gives the desired homomorphisms for all large $n$, and we may repeat the first such homomorphism for the remaining indices.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:places}]
By Lemma~\ref{lem:to-trivial} it remains to show $B_0\subseteq B_p\cap B_\infty$. Let $b\in B_0$. Choose a semisimple representation $\rho\colon\pi_1(X)\to\GL_r(F)$ with $h_F([\rho])=b$ over a field $F$ as in~\S\ref{sec:metrics} extending trivially valued $\Q$. Write $A\subset F$ for the $\Q$-algebra generated by the entries of the matrices of a finite set of generators of $\pi_1(X)$ and their inverses, and $L$ for its fraction field. Fix $K'=\C$ or $\overline{\Q}_p$.

Each homomorphism $s_n\colon A\to K'$ gives a representation $\rho_n=s_n\circ\rho$ by applying $s_n$ to matrix entries. In the complex case put $F_n=\C$. In the $p$-adic case take a valued extension $F_n$ of $\overline{\Q}_p$ as in~\S\ref{sec:metrics}. In both cases take $T_n=n$ in Definition~\ref{def:limitfield}.

We may arrange that $f\mapsto[s_n(f)]$ induces an isometric embedding $L\hookrightarrow F_\omega$. Indeed, enumerate the nonzero elements of $A$. For each of the first $m$ elements $f$ require $s_n(f)\ne0$ and
\begin{equation*}
       \left|-\frac1n\log|s_n(f)|-v(f)\right|<\frac1m.
\end{equation*}

For each $m$ this is possible for all sufficiently large $n$ by Lemma~\ref{lem:transfer}. Letting $m$ tend to infinity sufficiently slowly with $n$ gives the assertion on $A$, hence also on $L$.

For each $n$ choose an equivariant map $u_n$ of minimum energy on $\widetilde X$ for the semisimplification of $\rho_n$, by Lemma~\ref{lem:harmonic} at the finite place and Corlette's theorem~\cite{Cor} at the complex place. Let $b_n$ be its spectral coefficients in the former case, and the coefficients of $\det(T-2\phi_n)$ for the corresponding Higgs field $\phi_n$ in the latter.

We claim that the $u_n$ are locally uniformly Lipschitz when we divide distances by $n$. In the original bases the generators and their inverses have operator norms at most $\exp(O(n))$, by the choice of $s_n$. On semisimplifying, take the orthogonal sum of the induced norms on the successive subquotients of a composition series. The same bound holds for this norm. Thus each fixed generator moves the corresponding point $o_n$ of the symmetric space or building a distance $O(n)$.

Choose a finite smooth triangulation of $X$, order its vertices and lift the ordered simplices to $\widetilde X$. Map one representative of each vertex orbit to $o_n$ and extend equivariantly. The endpoints of every edge then map to points at distance $O(n)$, since there are only finitely many edge orbits. Extend over each simplex by geodesic coning from its first vertex to the opposite face. The ordering makes these extensions agree on common faces. Convexity of distance gives a Lipschitz bound of $O(n)$ by induction on the dimension of the simplex.

This competitor has energy $O(n^2)$ on a fundamental domain. By minimality the same holds for $u_n$, so the claim follows from the interior estimate of Korevaar and Schoen~\cite[1993, Theorem~2.4.6]{KS}.

Fix $x_0\in\widetilde X$. By Lemma~\ref{lem:compact} or Lemma~\ref{lem:archlimit}, the pointed ultralimit at $u_n(x_0)$ gives a harmonic map equivariant for a representation $\rho_\omega\colon\pi_1(X)\to\GL_r(F_\omega)$. For every $\gamma\in\pi_1(X)$ we have
\begin{equation*}
 \tr\rho_\omega(\gamma)=[s_n(\tr\rho(\gamma))]\in F_\omega,
\end{equation*}
since neither semisimplification nor changing bases at the base points affects the trace.

Pass to a common valued extension of $F_\omega$ and $F$ over $L$~\cite[Lemma~5.2]{Gub}. By Brauer--Nesbitt in characteristic zero, $\rho_\omega$ and $\rho$ have isomorphic semisimplifications after algebraic closure. By Lemmas~\ref{lem:ss} and~\ref{lem:independence}, the limit map therefore has the same spectral coefficients as $\rho$. Thus
\begin{equation*}
                       \lim_\omega D_{1/n}b_n=b\,.
\end{equation*}
At the finite place, $b_n$ belongs to $B_p$ by restriction of seminorms to $\Q_p$. At the complex place, $b_n$ belongs to $B_\infty$ by scaling $\phi_n$ by two. In either case the same holds for $D_{1/n}b_n$ by dilation. Both images are closed, proving~\eqref{eq:limits}.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:hitchin}]
Propositions~\ref{prop:proper} and~\ref{prop:component-image} give continuity, properness and stability under dilation on each component. It remains to deduce the assertion in characteristic zero from Proposition~\ref{prop:places}.

For a complete valued extension $K'/K$ we have $\operatorname{im}h_{K'}^{\an}=\operatorname{im}h_K^{\an}$. One inclusion follows by restriction of seminorms. For the reverse inclusion take $z\in\MB(X,r)_K^{\an}$ and embed $K'$ and $\cH(z)$ in a common valued extension of $K$~\cite[Lemma~5.2]{Gub}. The resulting point of $\MB(X,r)_{K'}^{\an}$ has image $h_K^{\an}(z)$ by Lemma~\ref{lem:independence}.

If $\operatorname{char}K=0$, the absolute value on $\Q$ is trivial or a positive power of a $p$-adic absolute value. Raising an absolute value to a positive power dilates the roots by that power, by~\eqref{eq:apartment}. The assertion follows from stability under $D_s$.
\end{proof}

\end{document}